\documentclass[11pt,letterpaper,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in,includefoot,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[protrusion=false,expansion=false]{microtype}
\usepackage{booktabs,array,enumitem}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\DeclareMathSizes{11.05}{11.05}{8}{6}
\let\bodyfont\normalsize
\renewcommand{\normalsize}{\bodyfont\fontsize{11.05pt}{13.6pt}\selectfont}
\normalsize
\usepackage[unicode,hidelinks,bookmarksnumbered,breaklinks]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Chengzong Zhang},
  pdftitle={The Signal Accuracy Needed for Unanimous Correction by Repeated Majority Voting}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Expct}{\mathbb{E}}
\newcommand{\Even}{\mathrm{E}}
\newcommand{\Odd}{\mathrm{O}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\diff}{\,\mathrm{d}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem*{obstruction}{Remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\title{The Signal Accuracy Needed for Unanimous Correction by Repeated Majority Voting}
\author{Chengzong Zhang\\\normalsize Nanjing University, Nanjing, China}
\date{}
\begin{document}
\maketitle

\begin{abstract}\normalsize
For each fixed odd $d\ge5$, the threshold for eventual unanimity on a uniform simple $d$-regular graph equals the threshold $p_c(d)$ for pointwise convergence to plus on the infinite regular tree. Start with independent plus votes of probability $p_n\to p$ and update synchronously on the same graph at every round. If $p<p_c(d)$, the probability of ever reaching all plus is at most $\exp(-cn)$ for all large $n$. If $p>p_c(d)$, it tends to one. The finite-graph behavior at equality remains open.

The proof transfers persistent tree minorities through a deletion argument and rules out small surviving minorities above the threshold by sparsity. 

Finite tests give algebraic upper bounds decreasing to the critical mean spin $\varepsilon_c=2p_c-1$. We certify strict intervals for every odd degree from 5 through 21, including $0.525<p_c(5)<0.5385$. For all sufficiently large odd $d$, we prove $\varepsilon_c(d)\le\exp\{-c(\log d)^{6/5}(\log\log d)^{3/5}\}$ for an absolute $c>0$.
\end{abstract}

\medskip
\noindent\textbf{Guide to the proofs.} Theorems~\ref{main:threshold}--\ref{main:degree} state the four main results. Appendices A--E and Sections S1--S12 give the proofs and certificate details. The final part, \hyperref[part:tree]{Auxiliary tree and graph estimates}, includes the arguments from~\cite{A} used here. Its local numbering follows that manuscript, so that, for example, Lemma B.3 of~\cite{A} appears as Lemma T-B.3 here.
\clearpage
\section{Introduction}
Suppose that on the infinite regular tree every voter eventually votes plus forever. The time of the last change may depend on the voter. Why should this tell us whether, on a large random regular graph, there will ever be a round in which \emph{every} vote is plus? A local calculation can miss even a permanent pocket of errors. For instance, four mutually adjacent voters of degree five can hold out forever if they all start negative.

Take five neighbors. On any simple five-regular graph the first update is correct with probability
\[
 B^{\mathrm{iid}}_5(p)=10p^3-15p^4+6p^5.
\]
At $p=0.525$ this gives nearly $0.547$. Iterating the same map would predict convergence to one. In the second round all five neighbors have already read the central bit, so those inputs share information even on a tree. In fact, conditional on the central bit, the five first-round votes on the tree are independent with two different success probabilities. Their pairwise covariance is the variance of that conditional probability, strictly positive for $0<p<1$. A second application of the binomial map discards this dependence. On a random five-regular graph the distinction changes the prediction. At $p=0.525$ the probability of ever correcting all errors tends to zero. At $p=0.5385$ it tends to one.

\subsection{Model and threshold}
Fix $d=2k+1\ge5$, set $b=d-1$ and $r=k+1$, and let $n>d$ tend to infinity through even integers. Choose a uniform simple $d$-regular graph $G_n$ on $[n]$. Independently assign iid spins $\sigma_v(0)\in\{-1,+1\}$ and update synchronously by
\[
 \Prob(\sigma_v(0)=+1)=p_n=\frac{1+\varepsilon_n}{2},\qquad
 \sigma_v(t+1)=\operatorname{sign}\sum_{w\sim_{G_n}v}\sigma_w(t).
\]
Every round uses this single graph. Write $\tau_+=\inf\{t\ge0:\sigma(t)\equiv+1\}$ with $\inf\varnothing=\infty$. Write $\mathcal T=\inf\{t\ge0:\sigma(t+2)=\sigma(t)\}$ for the time of entry into the final orbit. Determinism makes equality of these two configurations sufficient. Finite-graph probabilities include both graph and initial votes. Logarithms are natural. We write $p$ for a fixed initial probability and $\varepsilon=2p-1$ for the mean spin. Thus the excess probability above one half is $\varepsilon/2$.

Run the same update on $\mathbb{T}_d$, the infinite regular tree rooted at $o$. The finite process eventually repeats with period dividing two \cite{GO}. On the tree each time parity stabilizes almost surely by \cite[Theorem 1]{BC}, since the tree is unimodular and the initial law is invariant. Write $Y_o^{\Even},Y_o^{\Odd}$ for the eventual even and odd votes. For an iid tree initialization with plus probability $p$, write $\Prob_p$ for the tree law. Following \cite[Sec.~1]{KM}, define
\[
 \begin{aligned}
 \mathcal C_+&=\bigl\{\forall v\in\mathbb{T}_d\,\exists T_v<\infty\,
                  \forall t\ge T_v:\ \sigma_v(t)=+1\bigr\},\\
 p_c(d)&=\inf\bigl\{p\in[0,1]:\Prob_p(\mathcal C_+)=1\bigr\}.
 \end{aligned}
\]
By countability and transitivity the probability-one condition is equivalent to eventual permanent plus almost surely at the root. It cannot require one common finite time. For $p<1$ and each fixed $t$, infinitely many disjoint radius-$t$ balls start entirely minus almost surely, so their centers are minus at $t$. Intersect over the countably many times. On the finite graph a single all-plus round suffices by absorption.

For $s\in\{\Even,\Odd\}$, denoting even and odd observation times respectively, write
\[
 \begin{aligned}
 W_s(p)&=\Prob_p(Y_o^s=-1),\\
 p_c(d)&=\sup\{p\in[1/2,1]:W_{\Even}(p)>0\},&
 \varepsilon_c(d)&=2p_c(d)-1.
 \end{aligned}
\]
The two parities have the same extinction threshold, since a terminal minus needs $r$ neighboring minus votes on the opposite parity. When $W_{\Even}=W_{\Odd}=0$, almost surely every vertex eventually stays positive, with the settling time allowed to depend on the vertex. Monotone coupling makes $W_s$ nonincreasing, and symmetry gives $W_s(1/2)=1/2$. This proves the supremum formula even without deciding membership at its endpoint.

\subsection{Relation to previous results}
Kanoria and Montanari \cite[Theorems 2.3 and 2.9, Sec.~2.4]{KM} developed the dynamic cavity method for this problem. Their degree $k$ is our $d$ and their bias $\theta$ is our $\varepsilon$. They proved $\theta_*(d)=o(d^{-M})$ for each fixed $M$, gave alternating-core lower tests and conjectured a common limiting threshold for finite random regular graphs across fixed success quantiles. Theorem~\ref{main:threshold} identifies that limit with $(1+\theta_*(d))/2$ in probability units. A fixed-time tree approximation alone cannot do so.

Their recursion at depth parameter three reports lower values $0.052$ and $0.0080$ for degrees five and seven \cite[Sec.~2.3 and Table~1]{KM}. Our replayable lower certificates give $0.050$ and $0.008$ on the same scale. The first is weaker and the second ties the reported value. We also certify positivity at each odd degree from nine to twenty-one. The simulation column of their table estimates a different quantity from the recursive lower bounds.

Behrens, Hudcov\'a and Zdeborov\'a \cite[Fig.~7 and Table~IV]{BehrensBDCM} extrapolate the location of a peak in mean transient length at degree five to initial magnetization about $0.0528$, or plus fraction $0.5264$. See also their broader study of cellular automata \cite{BehrensGCA}. Fixing the magnetization fixes the initial count. Under our iid law the count is binomial, with a uniform subset conditional on that count. Neither extrapolation nor a simulation supplies a strict endpoint. Searching for exceptional initializations \cite{JankolaRare} likewise asks a different question from estimating their iid probability.

Arkhipov \cite[Conjecture 2.1]{Ark} predicts an oscillating fraction of one half at odd degree for random initial configurations. Our coexistence conclusion gives positive densities without assigning equal weights. For a related stability method, Cooley, Lee and Ravelomanana \cite[Theorem 1.3]{CooleyWarning} control late message changes under a stable Warning Propagation limit and graph hypotheses. Here the two copies of each vertex carry correlated histories. We prove the transfer for these snapshots with exponentially small failure at fixed tolerance.

G\"artner and Zehmakan \cite{GZ} prove rapid consensus with high probability when the blue probability is at most $1/2-\delta$ and $d\ge C/\delta^2$ for fixed small $\delta>0$ (Theorem 2). Here $\delta$ corresponds to $\varepsilon/2$ at equality. Results for binomial random graphs include \cite{FKM,CKLT}. Here we fix the degree first and vary the advantage. The independent-input calculation above also illustrates why information aggregation \cite{MNT} and unanimous output impose different demands.

The earlier preprint \cite{Prior} rules out all plus by any fixed multiple of $\log n$ at polynomially small bias. Its expanded version \cite{A} studies stabilization and the terminal orbit. We use the sparsity, branch control and deletion estimates stated in Appendix~\ref{sec:limit}. The present paper establishes the threshold transfer, the two families of finite tests and the large-degree estimate. It uses neither the time lower bound nor the three-degree terminal frequencies as premises.

\section{Main results}
\subsection{From pointwise convergence to unanimity}
\begin{theorem}[Consensus threshold]\label{main:threshold}
For every fixed odd $d\ge5$ and every sequence $p_n\to p$,
\[
 \begin{aligned}
 p<p_c(d)&\ \Longrightarrow\ \Prob(\tau_+<\infty)\le e^{-cn}
       &&\text{for all sufficiently large }n,\\
 p>p_c(d)&\ \Longrightarrow\ \Prob(\tau_+<\infty)\to1 ,
 \end{aligned}
\]
where $c>0$ may depend on $p,d$. For $1-p_c(d)<p<p_c(d)$, all four terminal even--odd pairs each occupy at least $\delta n$ vertices for some $\delta=\delta(p,d)>0$ with probability at least $1-e^{-cn}$ for large $n$.
\end{theorem}
By sign symmetry all minus prevails with probability tending to one below $1-p_c(d)$. In the open middle interval the final period is exactly two. This interval could be empty at degrees for which positivity has not been established. We make no assertion about the finite-graph consensus probability at the boundary. The asymmetry of the two error estimates is necessary for fixed $p<1$: an initially negative clique on $r+1$ vertices can sustain itself. Appendix~\ref{sec:limit} gives the probability estimate and a stronger local limit.

\subsection{Approximating the threshold from above}
For the test, $u$ denotes a trial initial mean, so the plus probability is $(1+u)/2$. The index $t$ is a time horizon. In the large-degree argument, $\epsilon$ denotes a local error or cutoff, and $\epsilon_l$ denotes a sign in the vector construction. We reserve $\varepsilon$ for the initial mean. Give a root $b$ children and an additional parent that always votes minus. Each descendant has $b$ children and one parent. Write $B_t(u)$ for the negative probability at the root at time $t$ under initial mean $u$. Let $z_d$ be the unique interior fixed point of
\[
 H(z)=\Prob\{\operatorname{Bin}(b,z)\ge k\}.
\]
\begin{theorem}[Complete upper tests]\label{main:hierarchy}
The equation $B_t(u_t)=z_d$ has a unique solution $u_t\in(0,1)$ for each $t\ge0$. The $u_t$ are algebraic and satisfy
\[
 \varepsilon_c(d)\le u_{t+1}\le u_t,\qquad
 \lim_{t\to\infty}u_t=\varepsilon_c(d).
\]
\end{theorem}
Theorem~\ref{th:horizon} proves this assertion. Every strictly supercritical bias eventually passes a finite test. The result does not give a uniform error bar on the distance from a particular $u_t$ to its limit. Lower bounds require a second construction. We have no stopping rule guaranteeing a prescribed two-sided accuracy.

\subsection{Quantitative bounds}
\begin{theorem}[Certified intervals]\label{main:bound}
At each degree in Table~\ref{tab:brackets}, the indicated bounds satisfy \mbox{$L<\varepsilon_c(d)<U$}.
\end{theorem}

\begin{table}[htbp]
\centering
\caption{Certified brackets $L<\varepsilon_c(d)<U$. The last two columns convert the bounds to initial plus probabilities. All entries are exact. The increase in $L$ at degree 21 reflects different certificate bounds (Section~\ref{sec:lowercert}), with no implied ordering of the thresholds.}\label{tab:brackets}

\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
$d$ & $L$ & $U$ & $(1+L)/2$ & $(1+U)/2$\\
\midrule
5 & 0.050 & 0.077 & 0.525 & 0.5385\\
7 & 0.008 & 0.0205 & 0.504 & 0.51025\\
9 & 0.001 & 0.0079 & 0.5005 & 0.50395\\
11 & $10^{-5}$ & 0.0032 & $0.5+5\times 10^{-6}$ & 0.5016\\
13 & $10^{-6}$ & 0.00144 & $0.5+5\times 10^{-7}$ & 0.50072\\
15 & $10^{-7}$ & 0.00099 & $0.5+5\times 10^{-8}$ & 0.500495\\
17 & $10^{-9}$ & 0.000545 & $0.5+5\times 10^{-10}$ & 0.5002725\\
19 & $10^{-15}$ & 0.000315 & $0.5+5\times 10^{-16}$ & 0.5001575\\
21 & $8.8\times 10^{-15}$ & 0.000191 & $0.5+4.4\times 10^{-15}$ & 0.5000955\\
\bottomrule
\end{tabular*}
\end{table}

For degree five the table gives $0.525<p_c(5)<0.5385$. In particular, at $p=0.525$ the expected initial excess is $0.05n$ against fluctuations of order $\sqrt n$. A positive density of negative votes persists even in this regime. The table leaves $p=0.53$ undecided.
\begin{theorem}[Large degree]\label{main:degree}
For some absolute $c>0$ and all sufficiently large odd $d$,
\[
 \varepsilon_c(d)\le
 \exp\{-c(\log d)^{6/5}(\log\log d)^{3/5}\}.
\]
\end{theorem}
This estimates a function of the degree defined on the infinite tree. When applied to $G_n$, the degree is still fixed before the graph size tends to infinity. The statement gives no uniform estimate for $d=d(n)$.

\section{Methods}
Think of the synchronous update as a deterministic circuit that reuses the same wiring. Its input consists of one random bit per vertex. Unrolling it for a fixed number of layers gives a local statistic. A global stopping condition such as $\tau_+<\infty$ can depend on many more layers. We bridge this gap by finding sets whose current votes constrain every subsequent layer. Appendix~\ref{sec:limit} proves the transfer. Appendices~\ref{sec:horizon}--\ref{sec:numeric} turn tree calculations into bounds, and Section~\ref{sec:route} gives the route through the large-degree argument.
\subsection{Why the finite graph has the tree threshold}
The order of the two limits matters. A fixed number of rounds can be read off a fixed-radius ball, but the event of never reaching unanimity refers to every future round. The two directions call for different witnesses.

\paragraph{Above the threshold.}
Choose a fixed time when negative votes on the tree are sufficiently rare. Local concentration gives a small set of negative vertices on the graph. Enlarge the set by admitting any vertex with at least $r$ neighbors already present. This closure contains every future negative vote. Sparse sets cannot have enough internal edges to grow to a prescribed small linear size. They also cannot sustain a nonempty terminal minority on the double cover.

\paragraph{Below the threshold.}
Replace each vertex by its even and odd copies. A monochromatic set of minimum internal degree $r$ protects its votes at all later observations of the corresponding parity. On the tree we first allow a small independent probability of deletion. Varying the retention rate gives a differentiability point of the branch survival probabilities. The derivative provides weights for a contraction. We use it to bound the length of chains that have no spare supporting vote. The resulting witnesses can be tested locally and repaired by further erasures on the finite cover. The reason is a counting argument. A vertex with one spare vote can fail only after losing two neighbors. Each such failure therefore contributes an extra edge to the erased set. Bounded components of vertices without a spare vote force many such failures in a large cascade. Sparsity at just one linear size rules out that cascade with exponentially small failure probability. Bracketing by nearby regular parameters removes the differentiability restriction on the initial bias. Appendix~\ref{sec:limit} carries out this argument without assuming independence of the two copies.

\subsection{Two finite calculations}
A child receiving a proposed parent history is an independent branch before the parent checks its majority constraints. We enumerate child histories for that imposed input, multiply their probabilities, and retain only outputs consistent at every update. Chronology selects a unique history for each realization. Resampling branches at every time would change the model.

For an upper test the parent always opposes plus. A strict inequality $B_t(u)<z_d$ then puts the branch in the basin of extinction of minus. Completeness follows by reversing the argument: survival under that parent would allow compatible branches to support a negative vertex in the free tree. For a lower test we mark a portion of each word's probability mass as able to supply continuing support. Strict improvement of these masses under the support recursion yields an infinite support. Conditioning the marking rule on the word lets us transfer a fair witness to a small positive bias. Appendices~\ref{sec:support-comparison} and~\ref{sec:numeric} give the change of measure and directed integer checks.

\subsection{How small an advantage can be amplified?}
For large degree we compare the vector of normalized neighbor sums with a Gaussian vector that retains the feedback from earlier votes. At a given step the relevant quantity is the density of the last field at zero jointly with the prescribed earlier signs. A lower bound on this density measures the response of a majority gate to a small shift.

Two problems arise when the observation window grows. Neighboring times can become highly correlated, and a comparison error incurred at one step can be amplified at later steps. We form the Gaussian comparison anew from the finite tree's own covariance and response data. A regularized representation controls the feedback even when some directions have small variance. To find histories with sufficiently large response, we choose separate margins for the earlier gates. Replacing one Gaussian residual bounds the simultaneous occurrence of a near tie and a large change between two highly correlated fields.

These estimates yield a window of length
\[
 T=\left\lfloor c_0\big(\log b\,(\log\log b)^3\big)^{1/5}\right\rfloor .
\]
Replacing a child's entire causal response map at a time gives $u_T\le b^{-0.49T}$. The exponent in Theorem~\ref{main:degree} comes from $T\log b$. Section~\ref{sec:route} assembles the proof and identifies which estimates are needed from the intermediate constructions. The final argument is in Theorem~\ref{th:final-rate}.

\begin{table}[htbp]
\centering
\caption{Where to check each implication. The appendix letters in the middle column refer to this paper.}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.21\linewidth}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}p{.49\linewidth}@{}}
\toprule
Target & Read first & Required input and conclusion\\
\midrule
Strict upper side & Appendix~\ref{sec:limit}, Theorem~\ref{th:limit} & A fixed-time estimate and sparsity at all small sizes exclude every terminal minus copy.\\
Strict lower side & Appendix~\ref{sec:limit}, Lemma~\ref{lem:robust} & Independent deletion on the tree from \cite[Lemma B.3]{A}, then contraction, local tests and repair at one linear size.\\
Upper tests & Appendix~\ref{sec:horizon} & Constant-drive stabilization and a coupling back to the free tree give completeness.\\
Nine intervals & Appendices~\ref{sec:support-comparison} and \ref{sec:numeric} & Compare marked kernels for the lower side and round word masses down for the upper side. Appendix~\ref{sec:path} is optional.\\
Large degree & Section~\ref{sec:route} & Follow the dependency table there for the growing window, then apply Appendix~\ref{sec:horizon}. No numerical table is needed.\\
\bottomrule
\end{tabular}
\end{table}

\section{Limitations and reproducibility}
The main unresolved question is whether $\varepsilon_c(d)>0$ for arbitrarily large odd degrees. We have no matching lower bound. The upper bound allows eventual zero as well as rapid decay through positive values. Appendix~\ref{sec:path} gives a sufficient lower test involving one spatial path and unrestricted observation times. Failure of that test would not imply a zero threshold.

The ancillary directory \texttt{anc/} contains the integer tables and checking scripts. Run \texttt{python anc/verify.py} with Python 3.11 or later to check the stored data, including the independent endpoint inequalities. These checks do not regenerate the GPU convolutions. The intervals in Table~\ref{tab:brackets} use rigorous inequalities. The computations do not fit a curve to simulated data. The threshold theorems here have not been fully formalized in Lean 4. AI-assisted programming and verification included scripts to compare the stored tables and recompute endpoint inequalities. The upper tests use directed integer arithmetic, and the lower tests require strict residuals. The AI methodology statement at the end describes the broader role of these tools. This manuscript has not undergone independent peer review.

\clearpage
\appendix

\section{What the finite graph inherits at infinite time}\label{sec:limit}
\paragraph{Inputs from the companion paper.}
We list exactly the tree and graph facts used below. In a phase of the bipartite tree, one class is observed at even times and the other at odd times. A vertex is tight if exactly $r$ neighbors agree with its terminal vote. Let $\mathcal R$ consist of the coexistence parameters at which the expected root component size among tight vertices of either sign is finite, averaged over the two roles.
\begin{enumerate}
\item By \cite[Lemma A.1]{A}, for small fixed $\xi>0$ all sets of size at most $cn$ span at most $1+\xi$ edges per vertex with high probability in the graph and its double cover. For a prescribed sufficiently small positive density the failure probability is exponentially small. Bounded local averages concentrate exponentially at fixed tolerance.
\item By \cite[Propositions A.2 and A.3]{A}, a sufficiently small one-time negative probability implies extinction on the tree, $p_c<1$, and $W_s(p_c)>0$ for both roles. Each root parity stabilizes under a constant imposed parent. The latter fact is used in Appendix~\ref{sec:horizon}.
\item By \cite[Lemmas A.4 and B.3]{A}, almost every coexistence parameter belongs to $\mathcal R$. There the probability of losing the tree root to the deletion process described below can be made arbitrarily small, for either role. These conclusions concern the infinite tree. The exponential-confidence transfer after deletion is proved here.
\end{enumerate}

We give the transfer with exponential confidence for fixed tolerances. The double cover has vertices $(v,\Even),(v,\Odd)$ and edges $(v,\Even)(w,\Odd)$ for each ordered adjacent pair $v,w$. In a tree neighborhood each component of the lifted ball follows one of the two phase assignments. In the finite graph the two lifts share initial labels. We apply concentration to averages indexed by the original vertices, separately for each role. In a snapshot at even $S$ put the actual $S,S+1$ votes on $\Even,\Odd$. A monochromatic subgraph with minimum degree $r$ is protected in that phase. A robust snapshot means that on the tree, after independently retaining each site with some fixed probability $\lambda_0<1$, a specified sign has a positive probability of such support at the root. Indeed the $O$ votes force the next $E$ votes, which force the next $O$ votes, and induction continues forever. Thinning affects only the support test, never the dynamics.

All pairing-model probability estimates below pass to the uniform simple graph. Conditional on simplicity, every labeled simple graph has the same number $(d!)^n$ of port realizations and the independent initial labels keep their law. By \cite[Theorem 1.1]{Janson} simplicity has probability at least $s_d>0$ for large admissible $n$. Thus an exceptional probability $q_n$ costs at most $q_n/s_d$. A finite sum of such exponential errors remains exponential with a smaller constant. A bound merely tending to zero stays of that order.

\begin{lemma}\label{lem:robust}
If, at some fixed $p,S,\lambda_0$ with $0<\lambda_0<1$, the two tree probabilities of retained support of a given sign are $a_{\Even},a_{\Odd}$, then for any fixed $\eta>0$ the two finite graph densities of protected copies of that sign at $p$ exceed $a_s-\eta$ except with probability at most $e^{-\Omega(n)}$. For $p\in\mathcal R$ one can choose a common even snapshot and retention strictly below one so these probabilities for each sign approximate its two terminal probabilities arbitrarily closely.
\end{lemma}

\begin{proof}
The last assertion is the independent-deletion lemma of \cite[Lemma B.3]{A}. A surviving copy agrees with its limiting sign, so each of the two sign probabilities loses at most the probability of erasure.

\par\smallskip\noindent\textit{Conditional branch laws.} For the first assertion fix the color. Condition a branch on its specified parent word and the branch root's own word through the snapshot, including the role. Discard impossible types. The parent word is an imposed input, not an extra observation from a free branch. For an input $y$ and output $x$ the normalizer is $\Prob_y(X=x)>0$. Given the words at a vertex and its parent, sample its children under the imposed vertex word, checking every majority and the initial vote and dividing by the probability of the vertex word. This gives the correct tuple law by induction in time. Given the children's words their interiors are independent with the specified drives and outputs. This remains true for infinite-depth tests by limits of finite tests.

Let $z_i$ denote the conditional probability of support from this branch with its parent counted. On ineligible types put it zero. With child success probabilities $z$ as above, independently conditional on their words, let $\Phi_i(z)$ be the conditional probability that the vertex qualifies and at least $k$ children succeed. For the free root use $r$ successes and denote this probability by $\Psi_s(z)$. These are monotone polynomials. For retention $\lambda$ the largest fixed point $z(\lambda)=\lambda\Phi(z(\lambda))$ is obtained by iterating from all ones by finite branching, and the root mass is $\lambda\Psi_s(z(\lambda))$.

\par\smallskip\noindent\textit{A contracting direction.} Choose $\lambda\in(\lambda_0,1)$ where all finitely many monotone coordinates are differentiable. Write $z=z(\lambda), h=z'(\lambda), J=D\Phi(z)$. Then $h=\Phi(z)+\lambda Jh$. Zero coordinates have zero derivative, and the others have $h_i>0$. On these choose $\lambda'\in(\lambda,1)$ so $\lambda'Jh\le\gamma h$ for some $\gamma<1$. Also $e=\lambda'\Phi(z)-z$ is strictly positive there. Indeed $\lambda Jh=h-\Phi(z)$ has a strict coordinatewise gap on this finite support. We differentiate only with respect to retention at the fixed snapshot and fixed initial law. The all-zero case is vacuous.

For $w\le z$, use nested child marks with probabilities $w,z$. Let $H(z,w)$ require eligibility and either $k+1$ broad marks or $k$ narrow ones. Then
\[
 0\le\Phi(z)-H(z,w)\le J(z-w).
\]
Indeed, loss requires exactly $k$ broad marks and one of those missing its narrow mark. Union bound over that child gives the corresponding partial derivative. Start at $w_{-1}=0$ and iterate $w_i=\min(z,\lambda'H(z,w_{i-1}))$. The deficits satisfy $z-w_i\le[\lambda'J(z-w_{i-1})-e]_+$. In the weighted maximum norm with weights $h$ on the positive coordinates they first contract geometrically and then vanish at some finite $K$.

\par\smallskip\noindent\textit{Bounding tight components.} This produces a support witness in the original unthinned tree with bounded runs of tight sites. Start a branch with budget $K$. At budget $i$ one may choose $k+1$ children resetting their budgets to $K$, or when $i\ge1$ choose $k$ with budgets $i-1$. Induction on finite depth gives success probabilities at least $w_i$ for every budget simultaneously, since successes are nested and the high budget has lower bound $z$. Use compactness and at the root choose $r$ children with budget $K$. The resulting probabilities are at least $\Psi_s(z)\ge a_s$. Every connected component of vertices of degree exactly $r$ in a witness has diameter at most $2K+4$ and hence size at most a fixed $K_0$.

On the tree take the union of all eligible witnesses with minimum degree $r$ and these components of size at most $K_0$. The union has the same property: any witness containing a tight vertex of the union must contain all its neighbors in the union, hence its entire tight component. Approximate membership from above by existence in a radius-$L$ ball with all fully testable constraints imposed, including exclusion of connected sets of $K_0+1$ tight sites. These local tests decrease to membership by compactness. In the induced set passing the tests declare as seeds all deficient vertices and all vertices of oversized tight components. Seed membership is local and its probability tends to zero because a fixed finite neighborhood eventually agrees with the union.

\par\smallskip\noindent\textit{Transfer to the finite cover.} On the finite cover use the same tests. Erase seeds, then erase vertices of remaining degree less than $r$ one by one. In any deletion prefix $D$ containing the $s_0$ seeds, if $j$ nonseeds originally of degree at least $r+1$ have been erased, then
\[
 e(D)\ge |D|-s_0+j,\qquad |D|\le g_0(s_0+j),\quad g_0=1+dK_0 .
\]
Each nonseed lost at least one earlier edge, and those $j$ lost at least two. Each affected small tight component is adjacent to a seed or such an erased strong site. At one sufficiently small linear size $\lfloor\alpha n\rfloor$, $\alpha<\eta/2$, use the cover estimate of \cite[Lemma A.1]{A} with $\eta'=1/(2g_0)$ to get $|D|\le4g_0 s_0$. Fix $L$ so large that by exponential local concentration the seed count is smaller than $\alpha n/(8g_0)$ and the selected densities exceed $a_s-\eta/2$, outside an exponentially unlikely event. Thus the deletions never reach that size. Here $K_0,g_0$ precede $\alpha$, and $L$ is fixed after $\alpha$ but before $n$. The two local counts in each role depend on a bounded neighborhood even after including the snapshot. Their exceptional events and the single-size sparsity failure together cost $O(e^{-c n})$ with constants depending on these choices. Losing fewer than $\alpha n$ copies in total loses less than $\eta/2$ in either density normalized by $n$. The remainder proves the claim.
\end{proof}

\begin{theorem}[Joint all-time limit and the critical bias]\label{th:limit}
For fixed odd $d\ge5$ the following statements hold.
\begin{enumerate}
\item At each common continuity point $p\in(0,1)$ of $W_{\Even},W_{\Odd}$ and every $p_n\to p$, the empirical law of rooted balls of any fixed radius decorated by the \emph{complete infinite histories} converges in total variation to the free tree law at $p$. The failure probability for each fixed tolerance is at most $e^{-c n}$ for large $n$. This holds jointly for finitely many such parameters using common independent uniform initial labels.
\item At any $p\in(0,1)$ and $p_n\to p$, the density of terminal pairs $(a,b')$ is at least
\[
 \ell_{\Even}(a)\ell_{\Odd}(b')-\eta,\qquad
 \ell_s(-)=W_s(p+),\qquad \ell_s(+)=1-W_s(p-),
\]
for any fixed $\eta>0$ with the same exponential confidence. In the open interval $(1-p_c,p_c)$ all four lower bounds before subtracting $\eta$ are positive. There are even positive densities of sites following each prescribed pair from time zero, alternating when the signs differ.
\item For $p_n\to p<p_c$ the probability of ever reaching all-plus is at most $e^{-c n}$ for large $n$. For $p_n\to p>p_c$ it tends to one. Thus every fixed quantile in $(0,1)$ of the random threshold for all-plus under the common labels converges to $p_c$. The threshold itself converges in probability. In particular, if $p_c>1/2$, every vanishing bias yields coexistence and a genuine two-cycle with high probability.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The strict lower side directly.}
Take $p<p_c$ and choose $q$ strictly between them. If $p_c>1/2$, choose $q>\max(p,1/2)$ in $\mathcal R$ by \cite[Lemma A.4]{A}. Both $W_s(q)$ are positive. With $\eta<\min_s W_s(q)/4$, first apply \cite[Lemma B.3]{A} at $q$, then Lemma~\ref{lem:robust} at the resulting fixed snapshot. The first loss is at most $\eta$ in tree mass, the second at most $\eta$ in finite density except on an exponentially small event. Since $p_n<q$ eventually, coupling by a single uniform label per vertex preserves these negative votes for all the protected times. Even one such copy precludes all plus.

If $p_c=1/2$, take $p<q<1/2$. At $q$ the tree goes pointwise to minus by symmetry. Fix a small linear size $m=\lfloor\alpha n\rfloor$ covered by the single-size bound of \cite[Lemma A.1]{A}. At a sufficiently late fixed time the plus count is at most $m/4$ except with exponentially small probability by local concentration. Its closure under addition of vertices with $r$ neighbors already present cannot reach $m$, since this would yield at least $3rm/4$ internal edges. The sparsity failure at size $m$ is exponentially unlikely. This excludes all plus at $q$ and hence at $p_n$, even if $p=0$.

\emph{Joint convergence and coexistence.}
At a continuity point inside coexistence choose nearby parameters $p_-<p<p_+$ belonging to $\mathcal R$ by \cite[Lemma A.4]{A}. Use the same labels $U_v$ and start positive at parameter $q$ iff $U_v\le q$. Lemma~\ref{lem:robust} protects negative sites at $p_+$ and positive ones at $p_-$. By monotonicity these protections persist at $p_n$ for large $n$ and are disjoint on each side. Choose the two parameters close enough and the deletion tolerances small enough, then take the larger of the two even snapshot times as a common cutoff. Earlier protections persist until and beyond this cutoff. Thus the two protected fractions sum to arbitrarily close to one with exponential confidence. If the tree is in consensus, take a fixed time with arbitrarily small minority probability. Local concentration gives few seeds on the graph. As in the tree closure argument, no future minority lies outside the bootstrap closure of these seeds. Reaching any chosen small linear size $m$ from $s_0$ seeds would require $r(m-s_0)$ internal edges, violating sparsity at that size if $s_0/m$ is sufficiently small. The endpoints of coexistence are discontinuities by the small-density test.

Consequently, extending the histories periodically from a sufficiently late fixed pair of times incurs arbitrarily small error in the empirical law, since each changed vertex affects only boundedly many balls. The tree has the same approximation by almost sure stabilization. The truncated test uses finitely many types, so fixed-radius concentration and continuity of finite label tests give the first assertion. For several parameters take a common cutoff and a union bound on exceptional sites.

At a jump bracket $p$ by continuity points. Negative observations at the upper parameter and positive ones at the lower imply the respective observations at $p_n$. The two parity histories of a tree root are independent even with several thresholds coupled, since the underlying sets of labels are disjoint. Apply the joint result and then let the brackets approach $p$. For histories starting at zero use instead the event of the corresponding constant phase history at each bracket. It has positive probability by association as follows. If the terminal sign has positive probability, then for some fixed cutoff the event of that sign throughout the remaining parity tail has positive probability. Each earlier occurrence has positive probability by prescribing a finite initial ball. All these events are monotone in the same direction, so positive association of independent labels gives a positive intersection (truncate the tail and take a decreasing limit). Independence across phases still applies. For mixed pairs the two brackets can differ because their root histories use disjoint parity classes of initial labels. Fix the brackets before taking $n$ large, with one-sided errors below the prescribed tolerance. A finite union bound covers both roles and all four pairs. For $p<p_c$ the two negative factors are positive. 
\emph{The strict upper side.}
Take $p_c<q<p$ and work at $q$, using $p_n\ge q$ eventually. Fix $0<\xi<1/4$ sufficiently small in \cite[Lemma A.1]{A}. Choose $m=\lfloor\alpha n\rfloor$ so that $2m$ is below the all-sizes sparsity cutoff for both graph and cover. Choose a fixed time with tree minus probability below $\alpha/8$. The finite minus count is at most $m/4$ outside an exponentially unlikely event. Its closure cannot reach $m$ by the same edge count, with exponentially small failure at this one size. All future negative copies thus lie over fewer than $m$ vertices. On the final orbit each such copy that is negative has at least $r$ negative neighbors on the opposite role. A nonempty set of these copies would span at least $r/2>1+\xi$ edges per copy. Here we need sparsity simultaneously down to size one, which costs $o(1)$ in failure probability. This proves the upper assertion, including $p=1$.

Under common labels the event is increasing and is determined by finitely many initial comparisons, giving the quantile assertion.
\end{proof}

\begin{obstruction}[A polynomial obstruction to unanimity]
For fixed $p_c<p<1$ one cannot in general replace the second conclusion by exponentially small failure. In the pairing model prescribe the $\binom{r+1}{2}$ port pairs of a clique on $r+1$ specified vertices. This costs probability $\Theta(n^{-\binom{r+1}{2}})$. The remaining bounded degree sequence has simplicity probability bounded away from zero by \cite[Theorem 1.1]{Janson}, and the probability of any extra edge between clique vertices is $O(1/n)$. Conditioning on simplicity therefore preserves a polynomial lower bound. With independent probability $(1-p)^{r+1}$ the clique starts entirely negative and sustains itself forever.
\end{obstruction}

\section{An algebraic upper hierarchy at every fixed degree}\label{sec:horizon}
Let $u=2p-1$ and $q=(1-u)/2$. Use a rooted half-tree of forward
degree $b$ with one extra parent always voting minus. Denote the
probability of a negative root at time $t$ by $B_t(u)$. Set
\[
 H(z)=\Prob\{\operatorname{Bin}(b,z)\ge k\},\qquad
 G(z)=\Prob\{\operatorname{Bin}(b,z)\ge k+1\}.
\]
There is a unique $z_d\in(0,1)$ satisfying $H(z_d)=z_d$, and $z_d<1/2$.
Indeed $H(0)=0,H(1)=1$ and
\[
 H'(z)=k\binom{b}{k}z^{k-1}(1-z)^k
\]
is strictly unimodal, vanishing at both ends. Thus $H(z)-z$ can
have at most one interior zero by Rolle's theorem. Near zero it
is negative and at $1/2$ it equals $\xi_b/2$, where
$\xi_b=2^{-b}\binom b k$. For fixed $a>0$, on $[1/2-a/b,1/2]$
the derivative is $b\xi_b(1+O_a(1/b))$ and
$\xi_b\sim\sqrt{2/(\pi b)}$. Taking $a$ on either side of $1/2$ yields
\begin{equation}\label{eq:z-fixed}
                    1-2 z_d\sim 1/b .
\end{equation}

\begin{theorem}\label{th:horizon}
For every $d$ in the model and $t\ge0$, let $u_t$ be the unique
solution in $(0,1)$ of~$B_t(u_t)=z_d$. These algebraic numbers obey
\[
  \varepsilon_c(d)\le u_{t+1}\le u_t,\qquad
  \lim_{t\to\infty}u_t=\varepsilon_c(d),\qquad
  u_0=u_1=1-2z_d .
\]
In particular, $u>u_t$ is a strict, finite, sufficient test for the
consensus region. For $0<u<1$, any rational $y\ge B_t(u)$
with $0<y<1/2$ and $H(y)<y$ certifies $\varepsilon_c(d)<u$.
For example
\[
 B_2(u)= q H(H(q))+(1-q)H(G(q)).
\]
\end{theorem}

\begin{proof}
For each $t$, the vote is an increasing nonconstant Boolean function
of the initial spins in a finite ball. The all-plus initialization
beats the single negative parent. Monotonicity, sign reversal on a
free tree and a coupling at the deleted edge give $B_t(0)\ge1/2$.
The probability is a polynomial strictly decreasing in $u$ on
$(0,1)$, by the existence of a pivotal configuration of positive
probability, and $B_t(1)=0$. The coefficients are rational by summing over initial configurations, and $z_d$ solves a nonzero integer polynomial. Hence each unique root is algebraic. To get the displayed $B_2$, condition on the root's
initial vote. At time one its children then have independent
negative votes with parameter $H(q)$ or $G(q)$, respectively.

Replaying every child of the half-tree root with a constant negative
parent can only increase the chance of a negative vote and yields
independent trials. Consequently
\begin{equation}\label{eq:forced-binomial}
        B_{t+1}(u)\le H(B_t(u)),\qquad B_0=q,\quad B_1=H(q).
\end{equation}
At $u=u_t$ the right side is $z_d$, giving $u_{t+1}\le u_t$ by strict decrease. Equality holds at the first step. Strict passage below $z_d$ implies
$B_{t+j}(u)\le H^{\circ j}(B_t(u))\to0$, and the free negative
probabilities are smaller still. The strict test persists on an
open interval. This proves $\varepsilon_c(d)<u$ for a strict test
at positive $u<1$.

For completeness of the tests we use the constant-drive stabilization
input of \cite[Proposition A.3]{A}.
It holds for every $p\in(0,1)$, including above $p_c$. In that proof
finite capacities bound the total work supplied to the half-tree root
from its children under arbitrary drives. The missing parent supplies
at most one unit per phase by telescoping for this constant drive.
Thus both parity sequences at the root stabilize almost surely.
If one limiting negative probability is positive, a sufficiently
late tail of that parity is negative throughout with positive probability.
Intersecting with finitely many earlier negative votes retains positive
probability by Harris's inequality, since all events are decreasing.
Infinite intersections used here follow by continuity from above.
Now take $r$ independent branches with this full parity history
under the negative drive. In the free tree require the new root
to start negative as well. If the branch history is even, the root
then votes minus at every odd time. If the history is odd, the
root votes minus at every even time. Both assertions follow by
induction because the actual input to each branch agrees on all
times used by that parity. Either forces positive terminal negative
probability on the free tree. Hence $u>\varepsilon_c(d)$ implies
$B_t(u)\to0$ and some strict passage. This proves the limit.
\end{proof}

The convergence assertion uses a previous infinite-time result.
The hierarchy alone supplies no lower bound on its limit.
At fixed $d$ one can compute a term by finite tree enumeration
and univariate polynomial root isolation. Section~\ref{sec:numeric}
uses simultaneous word checks to perform the same test with certified
one-sided errors at larger horizons.

\section{Testing persistence with a finite list of histories}\label{sec:support-comparison}
For a lower bound on $p_c$, a single phase with persistent minus votes suffices. Fix $T$. On one side of the tree require a negative vote at time $T$ and leave the opposite side unrestricted. A subgraph of minimum degree $r$ satisfying this test forces all its opposite-side vertices to vote minus at $T+1$, and the protection then repeats by induction. We now describe how a finite set of inequalities can certify such an infinite subgraph.

In a half-tree reserve one neighbor for the parent. A type specifies a role, an imposed parent word and an output word. Use the two parity lists ending at times $T$ and $T-1$. In computing an ordinary word mass $P_i$, prescribe the center word as the input to every child, sample the $b$ child words independently, and check the center's initial bit if present and every update against its prescribed parent. Inputs later than an update are ignored. This computes the correct mass since on each realization chronology gives a unique consistent output. In particular, independence applies under the imposed inputs, before checking the center.

For $0\le z\le P$, split each child word into a marked part of mass $z_i$ and a remaining part of mass $P_i-z_i$. Let $\Phi_P(z)$ denote the same sum at the center with two additional tests: eligibility and at least $k$ marked children. The free-root sum uses $d$ children and requires $r$ marks. Coupling by uniform labels conditional on each word proves monotonicity in $z$. Starting from $P$ gives decreasing finite-depth success masses. Finite branching and continuity from above identify their limit with infinite support. A table with $z\le\Phi_P(z)$ is bounded by every iterate. Thus it suffices that the free test at $z$ be positive. Strict inequalities on the positive rows persist in a neighborhood of the parameter whenever feasibility is strict there.

\subsection{Changing the bias while retaining the conditional marking rule}
Let $T\ge1$ and use the recursion $\Phi_P$ just defined,
where $P_i$ is the fair mass of an output word with its prescribed
parent input. The protected color is minus. The qualified side $\Even$
has last observation $h_{\Even}=T$, and $\Odd$ has $h_{\Odd}=T-1$ and no qualification.
Here $\bar s$ denotes the other role, so $\overline{\Even}=\Odd$ and $\overline{\Odd}=\Even$. The initial vote is present exactly on the side with even $h_s$.
Set
\[
 m_s=\sum_{\substack{0\le j\le h_s\\j\equiv h_s\bmod 2}} b^j,
 \qquad n_s=b m_{\bar s}+\ind_{\{h_s\ {\mathrm{even}}\}}.
\]
Thus $n_{\Even}=m_{\Even}$ and $n_{\Odd}=m_{\Odd}+b^{T+1}$. These counts follow from
the initial layer of a single bipartite phase in a half-tree.

\begin{theorem}\label{th:conditional-mark-shift}
Suppose $0\le z\le P$ is a fair joint candidate supported on eligible
words, with positive free-root polynomial. On each positive row $i$
of side $s$ suppose that
\[
       \Phi_P(z)_i\ge r_i z_i,\qquad
       r_i>1,\qquad P_i\le \overline P_i\le 1 .
\]
Choose upper bounds $L_i\ge\log(1/z_i)$ and
$K_i\ge\log(\overline P_i/z_i)$, and set
\[
 \begin{split}
 W_i&=\sqrt{2m_sL_i}+
     \min\big\{\sqrt{2n_sL_i},
              \sqrt{2m_sL_i}+\sqrt{2(n_s-m_s)K_i}\big\},\\
 D_i(u)&=u W_i+(n_s+m_s/2)u^2 .
 \end{split}
\]
If $0<u<1/2$ and $\log r_i>D_i(u)$ on every such row, then
$\varepsilon_c(d)>u$. One can always take $\overline P_i=1$.
\end{theorem}

\begin{proof}
For each fixed output word and parent input, mark with probability
$q_i=z_i/P_i$ using an independent auxiliary uniform, setting $q_i=0$
at zero ordinary mass. Keep these probabilities fixed when replacing
the fair initial law by the law of mean $u$. Denote the latter
ordinary masses by $P_i^u$ and set $z_i^u=q_iP_i^u$.

Fix a row $i$ with $z_i>0$. Force the proposed central output
into $b$ independent child experiments. Let $C$ be the event that
the central initial vote, if present, and all majority checks for that
word pass. Let $A$ be $C$ with at least $k$ child marks. The event
$C$ has mass $P_i$ at fairness and $P_i^u$ at the new law. The event
$A$ has mass $\Phi_P(z)_i$ and $\Phi_{P^u}(z^u)_i$, respectively.
This is the forced-word identity before any conditioning on $C$.
In particular $A$ is a fixed event of $n_s$ initial signs and the
uniforms, while $C$ only uses $m_s$ of those signs. For $s=\Odd$ the
remaining initial signs are at distance $T+1$. They are independent
of $C$, even though they can affect $A$ via the child words.

For a sum $S$ of $a$ independent fair signs and an event $B$ of
probability $p>0$, Jensen's inequality applied to $\exp(-tS)$ gives
\[
       -\Expct[S\mid B]\le \sqrt{2a\log(1/p)} .
\]
Indeed $\Expct\exp(-t S)\le\exp(a t^2/2)$ and one minimizes over
$t>0$. The claim also holds when extra randomness enters $B$.
For the likelihood $L=\prod_{j=1}^a(1+u X_j)$ on these signs we have
$uS-au^2\le\log L\le u S$. Consequently
\[
 -u\sqrt{2a\log(1/p)}-au^2
 \le\log\Expct[L\mid B]
 \le u\sqrt{2a\log(1/p)}+au^2/2 .
\]
The lower bound again uses Jensen. For the upper bound apply
H\"older with exponent $t\ge1$, giving
$at u^2/2+\log(1/p)/t$. Take
$t=1+\sqrt{2\log(1/p)/(au^2)}$ for $a>0$.
The empty sum costs zero.

Apply the upper bound to $C$, using $\log(1/P_i)\le L_i$.
For the lower bound on $A$, the estimate with all $n_s$ signs
gives the first alternative in the minimum. To obtain the second,
split their sum into the $m_s$ inner signs and the remaining signs.
The inner sum still has conditional negative mean at most
$\sqrt{2m_sL_i}$ on $A$. For the outer sum apply the same inequality
in the fair law conditioned on $C$, where those signs remain
independent and fair. Now $\Prob(A\mid C)\ge z_i/\overline P_i$.
This gives the other term and hence
\[
   \log\frac{\Phi_{P^u}(z^u)_i}{z_i^u}
       \ge\log r_i-D_i(u).
\]
All zero rows already satisfy the weak inequality. A successful
free-root tuple retains positive probability because the finitely
many initial signs have full support and the auxiliary mark
probabilities were fixed. Iterating from above and using finite
branching gives infinite support with positive probability. Since
the finitely many inequalities are strict and continuous in $u$,
the same argument applies at some strictly larger mean. The
minimum-degree condition protects minus on that phase forever.
\end{proof}

The condition can be evaluated directly on archived finite rows
without recomputing a biased trajectory table. It depends on
individual positive word masses and does not by itself provide
certificates for unbounded degrees.

\section{Certified intervals at nine fixed degrees}\label{sec:numeric}
We prove Theorem~\ref{main:bound}. All endpoints below are exact decimal rationals. A lower endpoint
tests a genuine infinite support by a finite subsolution.
An upper endpoint $U$ tests disappearance through a single
inequality at time $t$. Both endpoints refer to the initial
\emph{mean}. Section D.1 codes plus as one, whereas Section D.2 codes minus as one to track support. The last two columns of Table~\ref{tab:upper} check the high-precision
upper calculation at a rational $y$ rounded upward.

\begin{table}[htbp]\centering
\caption{Upper certificates. The positive final column checks $H(y)<y$ at the upward rounding of the computed upper bound on $B_t(U)$.}\label{tab:upper}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
$d$& $L$&$U$&$t$&$10^{12} y$&$\lfloor10^{12}(y-H(y))\rfloor$\\
\midrule
5 & 0.050 & 0.077&18&$230\,562\,594\,118$&$1\,182\,280\,477$\\
7 & 0.008 & 0.0205&16&$346\,452\,940\,901$&$683\,526\,436$\\
9 & 0.001 & 0.0079&14&$393\,390\,715\,355$&$2\,781\,202\,917$\\
11 & $10^{-5}$ & 0.0032&14&$417\,817\,549\,323$&$5\,653\,230\,944$\\
13 & $10^{-6}$ & 0.00144&14&$435\,270\,880\,236$&$3\,781\,853\,933$\\
15 & $10^{-7}$ & 0.00099&12&$447\,567\,394\,816$&$1\,070\,347\,421$\\
17 & $10^{-9}$ & 0.000545&12&$454\,746\,665\,484$&$2\,321\,434\,447$\\
19 & $10^{-15}$ & 0.000315&12&$461\,124\,415\,240$&$1\,033\,398\,608$\\
21 & $8.8\times 10^{-15}$ & 0.000191&12&$465\,083\,724\,074$&$2\,452\,042\,681$\\
\bottomrule
\end{tabular*}
\end{table}
\begin{proof}[Proof of the brackets in Table~\ref{tab:brackets}]
We first verify $B_t(U)\le y$ and the strict upper test. We then construct a strictly feasible lower witness for each $L$.

\subsection{Integer upper calculations}
\noindent\textbf{Encoding.} One means plus. The latest observation is the least significant bit.\par
Take $Q_{\mathrm{up}}=2^{96}$. At horizon $h$ record the root times of parity
$h$ through $h$ and the other parity's times through $h-1$ as
the input. For each fixed input $y$ the word masses are
underestimates in units $1/Q_{\mathrm{up}}$. The initial column consists of
$\lfloor(1-p)Q_{\mathrm{up}}\rfloor,\lfloor pQ_{\mathrm{up}}\rfloor$ with $p=(1+U)/2$.
To compute any proposed output $x$, force it into $b$ independent
children. The previously calculated table is read at input
$x$ without its last bit. For each child word count mismatches
against the requested output at each of the
$m=\lceil h/2\rceil$ updates. The polynomial on $m$ variables
whose coefficient for a mismatch vector is its integer mass
has degree at most one in each variable. Its $b$-th power
counts all ordered child tuples. Accept at a gate exactly when
the mismatch count is $\le k$ if the parent agrees and $\le k-1$
otherwise. Multiply by the probability of the initial bit when
present. Divide by $Q_{\mathrm{up}}^{b-1}$ and round down to the next integer,
including the exact initial probability in that same operation.
Induction in time proves the word verification, and positivity
of the counting polynomial proves the lower rounding direction.

The power and the simultaneous coefficient sums are evaluated
modulo distinct primes, interpolating one variable at a time.
The production transform tests its weight vectors on every
monomial up to the required degree. For every forced input the
integer masses sum to at most $Q_{\mathrm{up}}$, so the accepted numerator
before the initial factor is at most $Q_{\mathrm{up}}^b$. The product of CRT
primes strictly exceeds this bound. A further prime checks the
reconstruction. For the omitted mass the backward recursion
sums the two possible output continuations and minimizes over
each possible preceding input, alternating backwards through
the table. This computes the minimum retained mass over
deterministic causal rules by induction on the remaining
decisions. If the preceding maximum adaptive deficit was $e$
in integer units, the next is at most
\[
                    b e+2^{1+\lfloor h/2\rfloor}.
\]
Indeed telescope the replacement of the true child kernels by
their subprobability tables. Fixing the other child labels and
the exterior tester gives a deterministic causal rule on the
remaining child. Equivalently, dominate the other child tables
by the true ones in each nonnegative term of this telescoping
difference. The final rounding loses less than one unit per
proposed word. The same induction works for the initial column
with at most two missing units. This bound is independently
checked on the stored tables. At the last stages the largest
observed adaptive deficit across the nine degrees is
$4\,322\,469\,443\,451\,185/Q_{\mathrm{up}}<5.46\times 10^{-14}$.

The negative probability under the constant negative drive is
bounded above by one minus the lower masses of all positive-ending
words. Round this value up to the next multiple of $10^{-12}$,
obtaining $y$ in the table. The binomial comparison is then
performed with integers at this \emph{rounded} $y$. Every row
has $B_t(U)\le y<1/2$ and $H(y)<y$, proving the strict upper
inequality by Theorem~\ref{th:horizon}.

For independent verification a separate implementation uses
a different word ordering, precisions, finite-field transform
and arithmetic. Its own rational endpoints pass all nine tests,
with smallest reported rounded gap $0.000677373811$.
The two probability intervals overlap in all nine cases.
All $786414$ entries before the last stage also satisfy the
expected ordering of the directed approximations. The checks
include small direct integer convolutions and an enumeration
of $2^{17}$ relevant initial assignments in the $d=5,t=2$
test case. The numerical search that selected candidate biases
is unnecessary for verification.

\subsection{Lower certificates and their change of measure}\label{sec:lowercert}
Use the integer witnesses in the accompanying archive.

\noindent\textbf{Four-round encoding.} One means minus. The earlier observation is the least significant bit.\par Keep the left vertices with bit one at
time four and all right vertices, now without thinning. Use two-bit
words on both sides, with the earlier bit in the low position.
The left word consists of times zero and two; the right word of
times one and three. Their respective half-tree laws $A_{xy}, B_{xy}$
are the masses of word $x$ given a prescribed parent word $y$.
There are sixteen entries on each side. A marked mass is the joint
probability of the word and a support message for this snapshot.

We specify the entire polynomial computation.
For role $s=0$ (left) or $s=1$ (right) and forced center word $x$,
each of the $b=d-1$ child branches gives a word $w$ and a mark
of value one or zero with respective masses $Q_{wx}$ and
$P_{wx}-Q_{wx}$, where $P$ and $Q$ are the ordinary and marked
child matrices. Multiply these independent factors. Let $m_1,m_2$
be the two column majorities including the prescribed parent word.
On the left $m_1$ and $m_2$ are votes at times two and four. Only the former is stored in $x$, while the latter tests eligibility. On the right require $x=m_1+2m_2$. On the left require
$\lfloor x/2\rfloor=m_1$ and multiply by the initial probability
of the low bit. Sum the accepted products for the ordinary output.
For the marked output $F_s(P,Q)$ additionally require at least
$r-1$ marked children, and on the left $m_2=1$.
With no parent use $d$ children, require $r$ marks, and sum over
$x$ for the root bound. The child law is evaluated under forced
input, then checked for consistency by the stated conditions;
causal induction therefore gives the actual word probabilities.
No conditioning on an observed trajectory is used to assert
independence.

The support recursion starts with all words marked. For fixed
ordinary masses it is increasing in the marks, by coupling the
marks conditional on each word. For fixed marked masses it is
also increasing in the ordinary masses, since extra mass adds
only unmarked outcomes. Thus it suffices to certify
\[
 0<Z\le A,\qquad Z<F_0(B,F_1(A,Z))
\]
entrywise. The downward limit from fully marked boundary messages
then witnesses an infinite minimum-degree-$r$ support. The two
root tests use $(B,F_1(A,Z))$ on the left and $(A,Z)$ on the right.

For $d=5,7,9$, the integer test gives the following minimum lower residuals in units of the $2^{80}$ grid.
\[
 \begin{array}{@{}rr@{}}
 \toprule
 d & \text{Minimum lower residual}\\
 \midrule
 5 & 3\,882\,497\,864\,809\\
 7 & 56\,076\,107\,698\,207\\
 9 & 183\,516\,589\,448\,150\\
 \bottomrule
 \end{array}
\]
Every incoming word is split into marked and unmarked parts
before checking all the majorities. Direct integer convolution
counts the two mismatch totals and the mark count.
The ordinary kernels are obtained by four pairs of local
updates, enough to remove the arbitrary starting boundary by
finite propagation. Local sums are rounded down. Adding ordinary
mass with fixed marked mass adds only unmarked terms.
Increasing the marked part at fixed ordinary mass is monotone
by the conditional Bernoulli construction. Thus the downward
rounding gives valid lower tests. The positive composed residual
also implies strict feasibility at the true masses.

The remaining inputs give the following bounds for the ratio
of the unthinned update to the candidate on positive coordinates.
The first side is observed at $H_0$ and must be negative there.
The other side is observed through $H_0-1$. Its next vote is
then forced by a successful support. In this table $\eta$ is a
lower bound on the ratio minus one.
\begin{table}[htbp]\centering
\caption{Lower witnesses before the change of measure. The last two rows start at zero bias and are shifted below.}\label{tab:lower}
\(\begin{array}{@{}rrrrrr@{}}
 \toprule
 d&H_0&u&\text{positive entries}&\eta&
     \text{both free tests exceed}\\
 \midrule
 11&5 &10^{-5}&96&9\times 10^{-6}&0.475\\
 13&7 &10^{-6}&384&4\times 10^{-6}&0.486\\
 15&8 &10^{-7}&768&3\times 10^{-7}&0.485\\
 17&10&10^{-9}&3072&3\times 10^{-6}&0.490\\
 19&11&0&5826&1.7\times 10^{-7}&0.488\\
 21&13&0&17829&4.9\times 10^{-5}&0.492
\\
 \bottomrule
\end{array}\)
\end{table}
The archived integer checks through degree 17 use lower
ordinary masses, column deficits for upper masses, and
downward convolution on a $2^{120}$ grid. In the two highest
degrees the integer verification uses the marked version of the
mismatch polynomial. With $s$ successful children the indicator
of at least $j$ successes is
$\sum_{i=j}^s(-1)^{i-j}\binom{i-1}{j-1}\binom si$
by binomial inversion. After evaluation the accepted count
is nonnegative and bounded by the power of the ordinary
denominator, as above. The archived integer replays check each positive row. In particular the degree-19 ratios used below come from the full integer table, independently of any floating-point ranking of candidate rows.
For each strict subsolution with positive free probability,
monotone iteration from the top gives a genuine infinite
support. A positive row is strictly below the ordinary
mass because its update cannot exceed that mass. Thus all
strict inequalities, including feasibility on positive rows,
persist at a slightly larger mean by finite-dimensional
continuity. Zero coordinates need no slack.

For the stronger lower entries in the first table use
Theorem~\ref{th:conditional-mark-shift}. The $z_i$ are the
archived integers on grids $2^{48}$ and $2^{55}$ for degrees
$19$ and $21$. The $r_i$ are truncated downward in units
$10^{-12}$. Use $\overline P_i=1$ at degree 19. At degree 21
use one minus the sum of all other lower probabilities in the
same pinned column, at the relevant horizon $13$ or $12$.
There are respectively 1890 and 3936 positive rows on the
two sides in degree 19, and 5569 and 12260 in degree 21.
For the displayed values of $L$, minimize the computed lower bound on $\log r_i-D_i(L)$ over both sides, multiply by $10^{22}$ and take the floor. Both minima occur on the second side. Row indices start at zero.
\[
 \begin{array}{@{}rrr@{}}
 \toprule
 d & \text{Minimizing row} & \text{Scaled lower bound, floored}\\
 \midrule
 19 & (4,12) & 8\,877\,809\,874\,401\\
 21 & (126,26) & 5\,479\,991\,765\,839\,209\\
 \bottomrule
 \end{array}
\]

For clarity, the first verifier removes a power of two from
each positive ratio $x\ge1$ in a logarithm. It bounds
$\log 2$ from above by $0.693148$ and, for $1\le y<2$, uses
$t=(y-1)/(y+1)$ and
\[
 \log y\le 2(t+t^3/3+t^5/5+t^7/7)+
            \frac{2t^9}{9(1-t^2)} .
\]
The bound at $2$ follows by summing through power 17 and
bounding the remaining geometric series. Square roots are
rounded upward by integer comparison, and
$\log r_i\ge2(r_i-1)/(r_i+1)$.
A second verifier decodes the fair witnesses separately and
checks upper candidates for the logarithms using a lower
Taylor polynomial for the exponential, with eight subsequent
squarings rounded down. Even the weaker lower bound
$\log r_i\ge (r_i-1)/r_i$ leaves positive slack in all 23655
tests. This proves the last two lower bounds.
\end{proof}

\paragraph{Scope of the calculation.}
The ratio $U/L$ ranges from $1.54$ in degree five to more
than $10^{11}$ in degree 19. These ratios quantify the
slack of the available tests. They cannot be treated as a sample
of the dependence of the true threshold on degree. The ancillary files include the inputs for the shift calculation and the logs for the upper tests.

\section{How far can a changed vote travel?}\label{sec:path}
Table~\ref{tab:brackets} leaves open whether $\varepsilon_c(d)>0$ for arbitrarily large odd $d$. A spatial test could answer this question without computing a complete table of long histories. The following sufficient condition for positive bias tolerance uses a fair run only. It also explains why a finite panel of simulations cannot establish positivity.

Work in one bipartite phase. Keep a segment of $a$ vertices and its $d-2$ independent side branches at each vertex. The two missing edges at the ends carry external inputs. For $a=1$ both missing edges meet that vertex. In two experiments use the same fair initial bits on the segment and all its side branches. Allow a separate pair of input sequences in each experiment. Let $g_a$ be the larger, over the two possible starting roles, of the probabilities that \emph{some} such inputs produce finite, strictly increasing first disagreement times along the segment. The inputs may depend on the bits. This is measurable by taking the countable union over finite witness times. Set $g_0=1$ and $h_a=b^a g_a$.

\begin{proposition}[A single path test]\label{th:path}
For every $m\ge1$ such that $h_m<1$,
\[
  \varepsilon_c(d)\ \ge\
 \frac{(1-h_m)^2}
 {4\big(1-h_m+d\sum_{i=0}^{m-1}h_i\big)^2}.
\]
\end{proposition}
\begin{proof}
Cutting any witness at an interior edge supplies compatible external inputs for both pieces. Each existence test uses its own independent region of the tree, so $h_{i+j}\le h_i h_j$. Thus $H_{\mathrm{path}}=\sum_{a\ge0}h_a\le \sum_{i<m}h_i/(1-h_m)$. Put $D=1+dH_{\mathrm{path}}$.

Independently mark each vertex of the initial role with probability $q$ and set its bit to plus if marked. This produces mean $q$. A root change at a finite observation time has a finite witness, by finite propagation speed. Choose an inclusion-minimal set of marks that produces that change, and write $j$ for its size. Removing any of these marks changes the root vote in the reduced experiment. For each mark compare the minimal experiment with the one omitting just that mark. From the mark to the root every vertex must first disagree strictly later than its predecessor. Indeed the first disagreement at an unmodified vertex requires an earlier one at a neighbor, and the unique simple route back to the only differing input is forced.

Join the marked sites to the root by their minimal subtree. Inside each segment between branch points, sources and the root, select one source on the far side. The preceding comparison supplies the required ordered witness. No side branch of an interior site contains a selected source. The necessary segment tests use disjoint initial bits and are independent of the prescribed marks. We use these implications for each deterministic embedding before summing, so selection of a minimal witness entails no independence assumption.

Represent the subtree by a plane full binary tree with $j$ leaves, together with an extra stem at its root. Split multiple branch points with edges of length zero and attach a zero-length leaf for a source that has descendants. There are at most $\mathrm{Cat}_{j-1}$ shapes and $2j-1$ links. A link of length $l\ge1$ has at most $db^{l-1}$ placements and costs $g_{l-1}$ for its internal vertices. A zero link has one choice. Dropping intersection restrictions only after bounding each legitimate embedding, the sum per link is at most $D$. The source positions are determined by the embedding. There is no ordering factor for the marks.

A union bound over these witnesses, valid simultaneously over all finite times, is
\[
 \sum_{j\ge1}\mathrm{Cat}_{j-1}q^jD^{2j-1}
   =\frac{1-\sqrt{1-4qD^2}}{2D}\le\frac{1}{2D}
   \qquad(0\le q\le 1/(4D^2)).
\]
Here $\mathrm{Cat}_i=\binom{2i}{i}/(i+1)$. The fair terminal minus probability is $1/2$. Since $D>1$, a positive mass survives at the right endpoint. Substitute the upper bound on $H_{\mathrm{path}}$.
\end{proof}

The inequality tests a finite \emph{spatial} length, but permits arbitrary times. A bound obtained by stopping the two experiments at a preset round would underestimate $g_m$. The estimate thus isolates a remaining difficulty for unbounded degrees.

\clearpage
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{large.\arabic{section}}
\setcounter{section}{0}

\section{From a one-step estimate to the critical bias}\label{sec:route}
We use the dynamic cavity framework of Kanoria and Montanari \cite{KM}. Throughout the large-degree appendices, $b=d-1=2k$, $u=2p-1$, and $X_i$ is the fair free-tree root vote at time $i$. In estimates for histories, $n$ denotes a length parameter. We do not take any finite-graph limits here.

\paragraph{Finite test.}
Throughout these appendices $B_t(u)$, $z_d$ and $u_t$ are as in Appendix~\ref{sec:horizon}. We use the upper implication of Theorem~\ref{th:horizon} and the estimate \eqref{eq:z-fixed}.

\paragraph{Proof of the final rate from two estimates.}
Put $p^b_{ij}=\Prob(X_i\ne X_j)$ and $m_h=\min_{i<j\le h}p^b_{ij}$, with $m_0=1/2$. Let $\rho_j^b$ denote the sum of the nonnegative Gaussian face weights in \eqref{eq:cav-finite-face}. This is the direct response of the last vote to a shift of the last field. Here $n=h+2$ is a local dimension, unrelated to graph size. The window is chosen to keep the geometric cost $C n^5/(\log n)^3$ within a small fraction of $\log b$. In the final face construction the displacement error $2b^{-0.045}$ must fit inside a thickness $e^{-CM}\sqrt{m_h}/4$ (with $M$ as in Section~\ref{sec:ext}). The comparison then costs $b^{-0.12}$ in probability. We choose the absolute constants in these estimates first, then $c_0$ sufficiently small, then $b$ sufficiently large. We need only the following two steps.
\begin{enumerate}
\item For $h+1\le T=\lfloor c_0(\log b\,(\log\log b)^3)^{1/5}\rfloor$ and $n=h+2$ sufficiently large, the construction in Section~\ref{sec:ext} gives, assuming $m_h\ge b^{-1/1000}$,
\[
 \rho_{h+1}^b\ge e^{-A_n},\qquad
 \min_{i\le h}p^b_{i,h+1}\ge\sqrt{m_h}e^{-A_n}-b^{-0.12},
 \qquad A_n=C n^5/(\log n)^3.
\]
For bounded $h$ use the fixed-horizon case of Theorem~\ref{th:cav-finite-surrogate}. For growing $n$, $A_n$ is eventually increasing and $A_{T+1}/\log b\to125 Cc_0^5$. Thus choose $c_0$ so that $A_n\le(\log b)/20000$. The new disagreements exceed $b^{-1/1000}$ since $1/2000+1/20000<1/1000$. This closes the induction. Agreement has probability at least $1/2$ by association.
\item Theorem~\ref{th:step-amplification} now gives $u_T\le b^{-0.49T}$, since $T=o(\log b)$ and every response exceeds $b^{-1/1000}$. Theorem~\ref{th:horizon} gives the upper bound in Theorem~\ref{main:degree}, on multiplying $T$ by $0.49\log b$.
\end{enumerate}

\begin{table}[htbp]\centering
\caption{Dependencies of the final bound, in the order in which to check them. Section numbers refer to the large-degree appendices.}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}p{.71\linewidth}@{}}
\toprule
Step & Estimates used\\
\midrule
Local comparison & Section S2 through S2.1 gives the spectral and change bounds. Sections S3.3--S3.4 give the one-face estimates \eqref{eq:path-compare}--\eqref{eq:response-compare} and smoothing bound \eqref{eq:smooth-bound}.\\
Finite-tree data & Section S9.1 and the start of S9.2 through \eqref{eq:cav-finite-forward} use the conditioning argument in Section S4, the sphere construction in S5.2, the block argument of Lemma~\ref{lem:cav-response-metrics} and the interval estimates in S6.1.\\
Geometry & Sections S12.2--S12.4 control margins and mixed balls. For the packing argument see S7.1, S8.1 and S11.2. Section S12.5 uses the separating vectors of S6.2--S6.3 and ordered words of S7.2, the weighted construction of S8.2 and the affine correction of S11.3.\\
Transfer & Sections S9.2--S9.3 transfer the tangent vector to a face and two neighboring regions. Section S12.5 substitutes the improved cost. Theorem~\ref{th:cav-finite-surrogate} suffices unchanged only for bounded horizons.\\
Amplification & Section S10 replaces whole response maps, using the extreme-drive estimate of Section S2 and the conditioning and smoothing arguments of Sections S3--S4. Its first two conclusions suffice.\\
\bottomrule
\end{tabular}
\end{table}

The shorter-window conclusions of Sections S2--S8 and S11 can be skipped on a first reading. Their supporting estimates are used separately as indicated above. In particular the conditional estimate of Section S5.6 is not a hypothesis of the final result.

\section{An explicit large-degree upper bound by forced trajectories}
\label{sec:cavity-upper}
Here $d=b+1$ is odd, $b$ even, and all logarithms are natural.
Write $m_t(u)=\Expct_u\sigma_o(t)$ for the free tree magnetization
with initial spin mean $u$. In this section $\Prob_u$ and $\Expct_u$ are indexed by the mean $u$, corresponding to plus probability $(1+u)/2$ in Section~1.
All the intermediate spin probabilities below are at $u=0$ unless
an argument is specified. We use only finite histories, even when
their lengths depend on $d$.

\begin{theorem}\label{thm:cavity-upper}
For every $c<1/2592$, for all sufficiently large odd $d$,
\[
 \varepsilon_c(d)\le
 \exp\{-c\log d\,(\log\log d)^2\}.
\]
The following more flexible estimate holds. Put
$a=\exp(-36\sqrt T)$ for an integer $T\ge1$.
If $b a^2/(T+1)$ is sufficiently large, $T\le\sqrt b/24$, then
\[
 m'_T(0)\ge b^{T/2}\exp\{-C T(T+1)/a\}
\]
with an absolute constant $C$.
\end{theorem}

The argument is quantitative at finite $d$. In particular, it does not
substitute a growing time into a fixed-dimensional local limit theorem.
We use two elementary consequences of the regular-tree spectral estimate.
For adjacent vertices, the two finite-radius equivariant observables
$F,G$ of independent labels satisfy
\begin{equation}\label{eq:cav-spec}
 d|\Cov(F_o,G_{o'})|
       \le 2\sqrt b\,\sqrt{\Var F_o\Var G_o}.
\end{equation}
One direct proof labels the edges of the tree as the Cayley graph of the
free product of $d$ groups of order two. On the product spin space take
the orthonormal basis formed by products over finite sets of standardized
spins. On the mean-zero space the sum of the $d$ shifts acts on each
nonempty-set orbit as adjacency on a quotient by a finite stabilizer.
The stabilizer is finite since the image of one fixed member of the
set determines a group element. Functions on the orbit embed
isometrically as functions on the group that are constant on the
corresponding cosets, dividing values by the square root of the
stabilizer size. This intertwines all left shifts.
The adjacency norm on the group is at most $2\sqrt b$, by orienting
the tree toward a fixed end and applying
$2|f(x)f(y)|\le b^{-1/2}|f(x)|^2+\sqrt b|f(y)|^2$
on each edge from a parent $x$ to a child $y$.
Summing the equivariant covariances proves \eqref{eq:cav-spec}.

First, the energy $H_t=\Expct[\sigma_o(t+1)\sum_{z\sim o}\sigma_z(t)]$
is at most $2\sqrt b$ by symmetry and \eqref{eq:cav-spec}.
Second, crossing $m_t(u)>3/\sqrt b$ suffices for eventual pointwise
plus consensus when $b$ is large. Indeed, put $r=(d+1)/2$,
$x=\Prob_u(\sigma_o(t)=-1)$ and $y=\Prob_u(\sigma_o(t+1)=-1)$.
Then
\[
 (r-dx)y\le2\sqrt b\sqrt{x(1-x)y(1-y)}.
\]
At $m_t(u)>3/\sqrt b$, we have $r-dx>2\sqrt b(1-x)$
for large $b$. Thus the odds $y/(1-y)$ are at most the previous
odds times $4b(1-x)^2/(r-dx)^2<1$. This factor decreases as $x$
decreases. The probabilities are summable, proving the claim by
Borel--Cantelli and countability.

\subsection{Anti-concentration without enumerating the past}
At the root of a half-tree with $b$ children, an external parent
supplies a prescribed binary word. Couple all such drives using
the same initial labels. At time $i$ call a branch robust if its
root vote is identical for the two constant extreme drives. Let
$u_i$ denote the probability of nonrobustness. By monotonicity
the robust sign works for every drive, including an adaptive one.

For $i\le T$, $u_i\le3i/\sqrt b$. Also at time $i$ the sum of the
child votes has every atom bounded by $3/\sqrt b$, both in a
driven half-tree and in the free tree.
To prove both claims, start at $u_0=0$ and assume $u_i\le1/4$.
In the $b$ (or $d$) independent child branches, select those robust
at time $i$. With probability at least $1-e^{-b/8}$ their number
$M$ is at least $b/2$, by Hoeffding. The events defining robust
positive and robust negative are respectively increasing and
decreasing in the labels of each branch, with equal probability.
The conditional label law given robust positive stochastically
dominates that given robust negative by Harris's inequality.
They admit an ordered coupling on the finite relevant ball.
For completeness, in the bipartite transport network allowing
only ordered pairs, the demand of any subset of lower states is
bounded by the upper law of its upward closure, since the latter
dominates the lower law of that closure. Max-flow min-cut gives
the coupling.

Sample these ordered pairs independently, and select each endpoint
by a fresh fair coin. Conditional on robust membership, all pairs,
and all other branch labels and the root label, any change of
one coin from its lower to its upper endpoint raises the actual
sum by at least two. The selected branch changes sign regardless
of the feedback, and all other contributions are nondecreasing.
Every level set is an antichain, of fair mass at most
$2^{-M}\binom M{\lfloor M/2\rfloor}\le2/\sqrt b$ by Sperner's
theorem. Including the exceptional event gives the atom bound.
A first disagreement between two extreme root drives at time
$i+1$ needs the child sum under the positive drive to be zero
at time $i$, since all earlier root votes agree. Union over
the first disagreement gives $u_{i+1}\le3(i+1)/\sqrt b$ and
completes the induction.

Let $q_i=\Prob(\sigma_o(i+2)\ne \sigma_o(i))$ in the free tree.
Edge reversal gives the exact energy identity
\[
 H_{i+1}-H_i
  =2\Expct\left[\left|\sum_{z\sim o}\sigma_z(i+1)\right|;
           \ \sigma_o(i+2)\ne\sigma_o(i)\right].
\]
The interval of absolute values at most $\ell=\sqrt b\,q_i/6$
contains at most $\ell+1$ points of the sum lattice. Hence
$H_{i+1}-H_i\ge\sqrt b\,q_i^2/6-q_i$.
It follows that $\sum_{i=0}^{T-2}q_i^2\le13$.
In each parity list through time $T$, divide the list greedily
into consecutive blocks with internal sum of $q_i$ at most $1/4$.
Every cut can be charged more than $1/4$ using that block and its
outgoing edge. There are at most $2+4\sqrt{13T}$ blocks altogether.
In any block the free trajectory is all of a specified sign with
probability at least $1/4$. The whole driven trajectory can be
coupled to the free one with mismatch probability at most
$3T/\sqrt b\le1/8$, by the first-disagreement argument. Thus
each block has probability at least $1/8$ under any fixed drive.
By Harris association across blocks, separately for either sign,
\begin{equation}\label{eq:cav-reservoir}
 \Prob(\text{the driven word is constant with a specified sign})
     \ge 8^{-2-4\sqrt{13T}}\ge a.
\end{equation}
The same bound holds on prefixes and sublists.

\subsection{A one-count comparison of whole driven words}
For a word $Y$ through time $h\le T$ at the root of a half-tree
with constant positive parent, write $P(x)=\Prob(Y=x)$,
$Q(x)=P(-x)$, $M=(P+Q)/2$ and
$\beta(x)=(P(x)-Q(x))/(P(x)+Q(x))$ on the support of $M$.
Thus $Q$ is the negative-drive law. The following two estimates hold
with numerical constants $C,c_0>0$:
\begin{equation}\label{eq:cav-tilt}
 \Expct_M\beta^2\le C(T+1)/(ba),\qquad
 M\{|\beta|>1/2\}\le C\exp(C T-c_0ba).
\end{equation}

For $h=0$ this is immediate. Otherwise propose a root history $x$.
Force it into each child branch and draw their words independently
through time $h-1$. Then check the prescribed initial root spin and
every majority. The resulting success probability is $P(x)$ or
$Q(x)$ according to the external drive. Indeed, acceptance is
equivalent by induction in time to generating $x$ in the actual
dynamics. This step does not assume conditional independence given
the observed root word.

Let $N_\pm$ count the children with constant words of each sign.
Their cell probabilities $p_\pm$ are at least $a$ by
\eqref{eq:cav-reservoir}. In this multinomial experiment, keep all
nonconstant cell counts unchanged and replace
$(N_+,N_-)$ by $(N_++1,N_--1)$. This map takes a successful
count vector for the positive drive to one for the negative drive,
whenever $N_-\ge1$. It preserves every total field, since the
external input decreases by two. The ratio of new mass to old is
\[
 \frac{N_-}{bp_-}\frac{bp_+}{N_++1}.
\]
When both relative count errors are at most $v$, where
$1/(ba)\le v\le1/4$, this ratio is at least $1-3v$.
The reverse move yields the reverse comparison. By binomial
Chernoff bounds the mass of bad counts in either experiment is
at most $4\exp(-bav^2/3)$. Therefore
\[
 |P(x)-Q(x)|\le 3v(P(x)+Q(x))+4\exp(-bav^2/3).
\]
Using $v=z/6$ and summing over at most $2^{T+1}$ words gives
\[
 M\{|\beta|>z\}\le C 2^{T+1} z^{-1}\exp(-ba z^2/108)
\]
for
$6/(ba)\le z\le1$. This direct tail bound suffices at $z=1/2$.
For the second moment we need to avoid a spurious $\log b$.

To that end, keep the exact additive loss on the bad-count event.
In the positive experiment the lost fraction of a successful
configuration is at most
\[
 D=\left(1-\frac{N_-}{bp_-}\frac{bp_+}{N_++1}\right)_+.
\]
This is also valid at $N_-=0$. In the reverse experiment interchange
the signs. Under either experiment, even before testing success,
$\Prob(D>z)\le4\exp(-ba z^2/48)$ for $4/(ba)\le z\le1$, using
relative tolerance $z/4$. Hence, for either direction,
the loss beyond $z/2$ in expectation is bounded by
$C(ba)^{-1/2}\exp(-c_0ba z^2)$ for $z\ge8/(ba)$.
On words with $P(x)>Q(x)$ use
\[
 P(x)-Q(x)\le (z/2)P(x)+
 C(ba)^{-1/2}\exp(-c_0ba z^2),
\]
and reverse the argument on the other words.
Summation now gives
\[
 M\{|\beta|>z\}\le C2^{T+1}(z\sqrt{ba})^{-1}\exp(-c_0ba z^2).
\]
Integrating the minimum of one and this bound against $2z\diff z$
gives \eqref{eq:cav-tilt}, by splitting at a sufficiently large
constant times $\sqrt{(T+1)/(ba)}$.

\subsection{Simultaneous one-sided histories and an exact terminal tie}
Take $N=b-1$ or $b$ independent words of the positive-drive law $P$,
and let $V_s$ be their spin sum at time $s$. Put $j=-1$ when
$N=b-1$, $j=0$ when $N=b$. Then
\begin{equation}\label{eq:cav-balance}
 \Prob\{V_h=j,\ V_s\ge j\text{ for every }s<h\}
 \ge b^{-1/2}\exp\{-C(T+1)/a\}.
\end{equation}
Group the words into unoriented pairs $\{x,-x\}$, using the
representative with $x_h=-1$. Under $P$ and $M$ the group law
is identical. Conditional on the groups the orientation signs
are independent, with means $\beta(x)$ under $P$ and zero under $M$.
Let $m$ count the constant groups and let $\rho$ be their probability.
We have $\rho\ge2a$. With probability at least $1/2$ over all the
groups,
\[
   N\rho/2\le m\le 2N\rho,\qquad
   \max_i|\beta_i|\le1/2,\qquad
   \sum_i\beta_i^2\le C(T+1)/a .
\]
This follows from Chernoff, \eqref{eq:cav-tilt}, a union bound,
and Markov. The hypothesis $ba^2/(T+1)$ sufficiently large
ensures the exponentially small errors survive the union over $b$
groups.

Hold such a choice fixed. The differences $V_s-V_h$ come entirely
from the nonconstant groups. Each is a sum of the independent
orientation signs weighted by $x_s-x_h\ge0$. With fair orientations,
symmetry and Harris give simultaneous nonnegativity with probability
at least $2^{-h}$. Also the absolute terminal sum of the nonconstant
groups is at most $4\sqrt{(T+1)b}$ outside an event of probability
at most $2e^{-8(T+1)}$. Thus both requirements hold with fair
probability at least $2^{-h-1}$. On going to the true orientation law
this becomes at least $\exp(-C(T+1)/a)$ by Cauchy--Schwarz,
since the second moment of the fair-to-true likelihood ratio is
$\prod_{i\text{ nonconstant}}(1-\beta_i^2)^{-1}\le\exp(2\sum_i\beta_i^2)$.

It remains to bring the terminal sum to $j$ by the constant groups.
The required number of positive constant words is an integer by
parity and is within $3\sqrt{(T+1)b}$ of $m/2$. This is at most
$m/4$ by hypothesis. For the common conditional probability
$p\in[1/4,3/4]$ of a positive constant word we have
$m(2p-1)^2\le\sum_i\beta_i^2$. The binomial atom at $l$, with
$l/m\in[1/4,3/4]$, is at least
$c_1m^{-1/2}\exp(-m\,\mathrm{KL}(l/m\Vert p))$ by Stirling's
inequalities. The divergence is at most $(l/m-p)^2/(p(1-p))$.
The cost in the exponent is therefore at most $C(T+1)/a$.
This proves \eqref{eq:cav-balance}.

\subsection{Transmission and a finite change of the initial law}
Fix a path $v_0,\dots,v_T=o$ from a boundary input to the root.
At vertex $v_j$ for $1\le j\le T$ prescribe positive initial vote
and positive history up to time $j-1$. Feed this history to the
$N=b-1$ side branches ($N=b$ at the root). Require the event
of \eqref{eq:cav-balance} with $h=j-1$. These experiments at
different vertices use disjoint initial labels. They force the
prescribed past simultaneously for both choices at $v_0$.
Indeed, for every earlier update of a nonterminal path vertex,
both adjacent path votes are positive and the side sum is at
least $-1$. At the root the sole path vote is positive and the
side sum at least zero. Induction proves compatibility.
At time $j$ the nonterminal side sum is $-1$ and the successor
vote positive, so $v_j$ copies the incoming vote. At the root
the side sum is zero. Consequently the distance-$T$ input is
pivotal with probability at least
$b^{-T/2}\exp(-CT(T+1)/a)$, absorbing the prescribed initial votes.
The product derivative for increasing binary rules gives the
claimed lower bound on $m'_T(0)$ by summing only the
$db^{T-1}$ outer inputs.

For $D\le2b^T$ input spins in the relevant ball, the density
$L=\prod_{i=1}^{D}(1+u X_i)$ relative to the fair product law obeys
\[
 \|L-1-u\textstyle\sum_i X_i\|_2^2
  =(1+u^2)^D-1-Du^2\le 4D^2u^4\qquad(Du^2\le1).
\]
Choose $T=\lfloor\alpha(\log\log b)^2\rfloor$ with
$0<\alpha<1/1296$. Then $B=CT(T+1)/a=o(\log b)$.
At $u=5b^{-(T+1)/2}e^B$ the linear term in $m_T(u)$ is at least
$5/\sqrt b$ and its error at most $4b^T u^2=b^{-1+o(1)}$.
The spectral test yields consensus. Since $\alpha$ may approach
$1/1296$, the theorem follows.

\section{A uniform comparison with the memory process}
\label{sec:uniform-time}
We now remove every fixed multiplicative constant in the exponent
of Theorem~\ref{thm:cavity-upper}. The comparison involves neither
an inverse of the full history covariance nor a lower bound on
the probability of every history. Its derivatives need only
two- and three-coordinate marginal densities.

\subsection{The time window and the result}
For the free fair tree write $C^b_{ij}=\Expct X_iX_j$,
$q^b_i=\Prob(X_{i+2}\ne X_i)$ and
$S^b_t=\sum_{0\le i\le t-2}q^b_i$ (an empty sum is zero).
Write $F_i^b(x)=\sqrt b\,\Expct Y_i$ for a half-tree vote $Y_i$
with external word $x$. In particular $F^b_0=0$ and $F_i^b(x)$
uses only the first $i$ symbols of $x$.

Here is the comparison process, in the normalization of
Kanoria and Montanari. Let $\tau_0$ be a fair sign independent
of a centered Gaussian vector $Z$. Set
\[\begin{gathered}
  \tau_{i+1}(h)=\operatorname{sign}
       \big(Z_i+F_i(\tau(h))+h_i\big),\quad
  F_i(x)=\sum_{j<i}R_{ij}x_j,\\
  R_{ij}=\left.\partial_{h_j}\Expct\tau_i(h)\right|_{h=0},
 \qquad
  C_{ij}=\Expct Z_i Z_j=\Expct\tau_i(0)\tau_j(0).
\end{gathered}\]
The covariance and response are computed successively, without
recomputing them as the external $h$ is varied. Indeed, given
$C$ on times $0,\ldots,t-1$ and the earlier rows of $R$, the next
sign and derivatives through time $t$ determine the new row of
each matrix. All finite covariances are positive definite by
induction: a nonsingular Gaussian gives positive probability to
every one of the finitely many history orthants with its prescribed
finite offsets. The sign histories thus span the entire space.
Put $q_i=(1-C_{i,i+2})/2$, $S_t=\sum_{0\le i\le t-2}q_i$.
Below, $L=\log b$ and all logarithms are natural unless indicated.

\begin{theorem}\label{th:uniform-time}
For all sufficiently large $b$ and every integer $t\ge1$ with
\begin{equation}\label{eq:time-window}
     t\le L^{1/5},\qquad S_t\le (\log L)/100 ,
\end{equation}
we have the following bounds simultaneously:
\begin{align}
 \max_{i,j\le t}|C^b_{ij}-C_{ij}|
    +\max_{i\le t,x}|F^b_i(x)-F_i(x)|&\le b^{-1/10},
       \label{eq:uniform-comparison}\\
 \varepsilon_c(b+1)&\le
  5 b^{-(t+1)/2}\exp\{A t(t+1)\,8^{\,4 S_t}\}.
       \label{eq:uniform-upper}
\end{align}
Here $A$ is absolute. The comparison also gives total variation
error at most $b^{-1/10}$ for the free history through $t$.
In particular, for \emph{every} fixed $K>0$, all sufficiently
large odd $d$ satisfy
\begin{equation}\label{eq:omega-upper}
  \varepsilon_c(d)
    \le \exp\{-K\log d\,(\log\log d)^2\}.
\end{equation}
No positivity of $\varepsilon_c(d)$ is assumed.
\end{theorem}

For an explicit function independent of the tree dynamics take
any fixed deterministic algorithm computing $S_t$ from the
Gaussian recursion with an upper enclosure $\overline S_t$
of error at most $1/4$. For example, enclose the finite Gaussian
rectangles and their single-face integrals by rational boxes
and Gaussian tail bounds, refining the offsets and covariances
recursively. Each covariance can first be certified positive
definite by refinement, since it is strictly so. In the definition
below one can likewise replace $(\log L)/100$ by a rational lower
enclosure with error at most $1/4$. Use the largest integer $t$
satisfying the resulting tests, or zero if none. Call it $t_b$.
For evaluating the first test one can decrease $L^{1/5}$ by
rounding it down with error at most two. We will prove that
\[
 t_b/(\log L)^2\longrightarrow\infty,\qquad
 \varepsilon_c(b+1)\le b^{-t_b/2}
 \quad\text{for all sufficiently large even }b.
\]
Thus one may use a finite, deterministic Gaussian recursion
to specify a faster rate. No numerical evaluation of $t_b$ is
used for the theorem.

\subsection{Bounds using the observed total change probability}
In Section~\ref{sec:cavity-upper} the greedy blocking of the two
parities actually gives at most $2+4S^b_t$ blocks. Consequently
all its subsequent bounds hold with the reservoir
\[
                     a_b(t)=8^{-2-4S^b_t}
\]
provided $t\le\sqrt b/24$ and $b a_b(t)^2/(t+1)$ is sufficiently
large. In particular, with $D_j$ the sum of the initial spins
on the sphere at distance $j$, the path construction gives
\[
 \Expct X_jD_j\ \ge\
 b^{j/2}\exp[-A_0t(t+1)8^{4S^b_t}],\qquad 1\le j\le t,
\]
with absolute $A_0$. For $i<j$, $X_i$ is independent of $D_j$
and $\Expct D_j^2=d b^{j-1}$. Cauchy--Schwarz gives
\begin{equation}\label{eq:pair-separation}
 \Prob(X_j\ne X_i)
     \ge \tfrac18\exp[-2A_0t(t+1)8^{4S^b_t}].
\end{equation}
For fixed $t$ passage to the large-degree limit will give this
same bound with $S_t$ and $\tau$ in place of $S^b_t$ and $X$.
We prove the fixed-time convergence first, without using this
lower bound to establish it.

\subsection{Why only three signs matter}
For a positive definite correlation matrix $K$ on $t$ coordinates,
a vector $u$, and a word $w\in\{-1,1\}^{t+1}$, let
\[
  B_w(K,u)=\Prob\{w_{i+1}(Z_i+u_i)>0,\ 0\le i<t\},\qquad Z\sim\mathcal{N}(0,K).
\]
Write $B_{w,j}'$ for the partial derivative in $u_j$.
It is $w_{j+1}\phi(u_j)$ times the probability of the remaining
tests given $Z_j=-u_j$, with $\phi$ the standard Gaussian density.
The conditional means of $Z_i+u_i$ are $u_i-K_{ij}u_j$ and
the conditional covariance is $K_{-j,-j}-K_{-j,j}K_{j,-j}$.

Suppose $K$ is the second moment matrix of signs such that both
agreement and disagreement have probability at least $m\in(0,1/2]$
for every distinct pair. Each principal matrix of size at most
three has smallest eigenvalue at least $m/12$. For a triple,
identify opposite sign vectors and consider the four remaining
possibilities with first entry one. Any two possibilities force
one pair to be identical up to a fixed sign. Hence the third
largest weight is at least $m/2$. Any three distinct such vectors
as rows make a matrix of determinant of absolute value four
and operator norm at most three. Its smallest singular value is
at least $4/9$. This proves the assertion, including the easier
one- and two-coordinate cases. A Schur complement conditioning
on one of the three coordinates still has lower bound $m/12$ on
the remaining pair, by minimizing the original quadratic form
in the removed coordinate. The conclusions hold on segments
between two eligible moment matrices.

If $K,K'$ are two such matrices, $\|u\|_\infty,\|u'\|_\infty\le 4t$,
and $e$ is the maximum entrywise difference of the matrices and
of the offsets, we obtain
\begin{equation}\label{eq:face-lipschitz}
  |B_w(K,u)-B_w(K',u')|+
  \max_j|B'_{w,j}(K,u)-B'_{w,j}(K',u')|
        \le A_1(t+1)^4 m^{-3}e .
\end{equation}
To verify this without a bound on the full inverse, standardize
the coordinates of each rectangle, both in the original comparison
and after conditioning. The marginal variances before standardizing
lie in $[m/12,1]$ and change by at most $3e$ on the segment.
The means change by at most $(4t+2)e$ and are at most $8t$ in
absolute value. The standardized thresholds therefore change by
at most $A(t+1)m^{-3/2}e$ and the correlations by at most
$A m^{-2} e$, by differentiation, with the same bounds on their
speeds along the segment. Every two-dimensional standardized
covariance has minimum eigenvalue at least $m/12$. A derivative
with respect to a threshold is bounded by the standard density
maximum. A derivative with respect to one off-diagonal correlation
is bounded in absolute value by the corresponding bivariate density
maximum, at most $A/m$. Indeed the derivative of a Gaussian
density with respect to the symmetric off-diagonal entry is its
mixed spatial derivative, as follows by Fourier transformation.
Integrate in those two coordinates over the half-lines and bound
the remaining conditional probability by one. This argument uses
positive definiteness only for differentiation, with no quantitative
cost for the other eigenvalues. Integrating along the segment,
including the scalar density factor in $B'_{w,j}$, proves
\eqref{eq:face-lipschitz}.

\subsection{An elementary local comparison on a single face}
For a prefix of $t$ updates let $K=C^b_{<t,<t}$, and for a proposed
root history $w$ set $u_i=F_i^b(w)$, $0\le i<t$. The uniform
extreme-drive coupling gives $|u_i|\le3t$ when $t\le\sqrt b/24$
(the difference in the two extreme means is twice the nonrobust
probability). Suppose the preceding pair bound holds with
$m\ge b^{-1/32}$ for $K$. With $t\le L^{1/5}$, the following
estimates hold uniformly:
\begin{align}
 \left|\Prob\big((X_i)_{i\le t}=w\big)
           -\tfrac12 B_w(K,u)\right|
    &\le A_2(t+1)^6 m^{-1}b^{-1/8},
       \label{eq:path-compare}\\
 \left|F^b_t(x)-
   \tfrac12\sum_w w_t\sum_{j<t} x_j B'_{w,j}(K,F^b_{<t}(w))\right|
    &\le A_2 2^{t+1}(t+1)^7 m^{-1} b^{-1/8}.
       \label{eq:response-compare}
\end{align}
The underlying Gaussian in the two formulas is formed from
finite-degree data. We give details, since a fixed-time central
limit theorem alone would not give the needed uniformity.

Force $w$ into $b$ child branches, generating independent histories
$Y^a$ through time $t-1$. Put $V_i=\sum_aY^a_i$. A half-tree with
any parent word $x$ realizes $w$ with probability $1/2$ times the
chance that $w_{i+1}(V_i+x_i)>0$ for all $i$. These are simultaneous
checks on independent branches. The covariance of a single child
differs entrywise from $K$ by at most $A(t+1)^2/\sqrt b$ by the
extreme-drive coupling and centering. We recall an elementary
rectangle comparison. For a normalized sum of $b$ independent
centered vectors with bounded coordinates before normalization,
suppose its covariance differs entrywise by $e_0$ from a specified
Gaussian covariance with marginal variances in $[m/12,1]$.
For the applications here the summands before normalization
have coordinates bounded by two. With $\delta=b^{-1/8}$ and a
threshold error at most $e_1$, its rectangle error is at most
\begin{equation}\label{eq:smooth-bound}
 A\left(t^3 b^{-1/2}\delta^{-3}
     +t^2 e_0\delta^{-2}+t(\delta+e_1)m^{-1/2}\right).
\end{equation}
For the first term replace one summand at a time by a centered
Gaussian with the same covariance, Taylor expanding the product
of one-dimensional smooth cutoffs through degree two. Each third
partial derivative is bounded by $A\delta^{-3}$, and joint third
absolute moments by an absolute constant before normalization.
The cutoffs can be obtained by integrating $z^4(1-z)^4$ on $[0,1]$
and normalizing. For the second term interpolate the covariance of
the smooth Gaussian expectation and integrate by parts twice.
Singular endpoints follow by adding vanishing independent noise.
For the last term bound the boundary strips by the marginal
densities, using upper and lower smooth rectangles. This proves
\eqref{eq:smooth-bound} also for independent nonidentical summands.
Apply it to the forced experiment and compare the driven root to
a free root at cost $3t/\sqrt b$, giving \eqref{eq:path-compare}.

For this first-order formula, $\Prob_x(w)$ denotes the output word probability under the imposed word $x$. Use the sign reversal
\[
 F^b_t(x)=\frac{\sqrt b}{2}\sum_w w_t
           \big(\Prob_x(w)-\Prob_{-x}(w)\big).
\]
In each forced experiment telescope the tests by changing one
coordinate of $-x$ to $x$ at a time. At coordinate $j$ the
difference of the acceptance indicators is $x_j w_{j+1}$
times the indicator $V_j=0$, times all other tests with the
appropriate signs in the external word. Since $b$ is even,
Stirling's inequalities give
\[
 \sqrt b\,\Prob(V_j=0)=
 \sqrt b\,2^{-b}\binom b{b/2}(1-u_j^2/b)^{b/2}
       =2\phi(u_j)+O((t+1)^4/b).
\]
Given this tie we may take the first $b/2$ children conditioned
on $Y_j=1$, the others on $Y_j=-1$, for the purpose of the
remaining sums. All are independent after this ordering.
For $\gamma_i=\Cov(Y_i,Y_j)/\Var Y_j$
the conditional normalized sum has mean $u_i-\gamma_i u_j$.
Its covariance is the equally weighted average of the two
within-sign covariances. The signed conditional expectation is
affine in the binary variable $Y_j$, so weighting those covariances
by the actual sign probabilities gives exactly the Schur
complement of the child covariance. Replacing these weights by
halves costs $O(t/\sqrt b)$ entrywise. Also
$\gamma_i=K_{ij}+O((t+1)^2/\sqrt b)$, since the denominator
is bounded away from zero. The two errors $e_0,e_1$ in
\eqref{eq:smooth-bound}, including the external votes, are both
at most $A(t+1)^3/\sqrt b$. The Gaussian target is exactly the
one conditioned on $Z_j=-u_j$ in $B'_{w,j}$.
Combining the atom and rectangle estimates and the initial
factor $1/2$ proves \eqref{eq:response-compare}.

\subsection{Closing the time-dependent induction}
Let $E_t$ be the maximum entry error of $C^b,F^b$ through $t$.
The exact Gaussian formulas for the free word and response are
the main terms in \eqref{eq:path-compare} and
\eqref{eq:response-compare} with $C,F$ replacing $C^b,F^b$.
They follow by conditioning on the proposed word and differentiating
a finite sum of rectangles. Whenever the previous pair separation
for both processes is at least $m\ge b^{-1/32}$ and their offsets
are bounded by $4t$, the two comparisons and
\eqref{eq:face-lipschitz} give
\begin{equation}\label{eq:recur-compare}
 E_t\le A_3\,2^{t+1}(t+1)^9 m^{-3}(E_{t-1}+b^{-1/8}).
\end{equation}
This same right side bounds total variation of the free history.
At fixed $t$ we first have convergence by induction: $E_0=0$,
the limiting pair gaps are positive by full support, and the
offsets at earlier times have bounds $3i$ by the preceding
inductive convergence and the finite-tree estimate. This proves
the fixed-time limit in the only form needed here, also proving
$|F_i(x)|\le 3i$. By Harris and passage to the limit,
$0\le C_{ij}\le1$.

Pass now to the fixed-time limit in \eqref{eq:pair-separation}
and in the bound $\sum_{i=0}^{t-2}(q^b_i)^2\le13$ from
Section~\ref{sec:cavity-upper}. We obtain
\[
  \sum_{i\ge0}q_i^2\le13,\qquad
  m_t:=\tfrac18\exp[-2 A_0 t(t+1)8^{4 S_t}]
   \le \min_{0\le i<j\le t}\Prob(\tau_i\ne\tau_j).
\]
These are inequalities about a single infinite sequence of
Gaussian recursion data. No interchange of infinite time and
degree was used. In particular $S_t=o(\sqrt t)$ by discarding
a fixed prefix and applying Cauchy--Schwarz to the tail.

For $t$ in \eqref{eq:time-window},
$\log(1/m_t)=O(L^{2/5+(4\log 8)/100})=O(L^{0.484})$.
Use $m=m_t/2$ in every step up to $t$. As long as the input
errors are at most $m_t$, this is permitted since the pair
probabilities differ by at most half the entry errors. The
cumulative logarithm of the factors in \eqref{eq:recur-compare}
is at most
\[
  O\big(t^2+t\log(t+1)+t\log(1/m_t)\big)=o(L).
\]
Iteration therefore gives $E_j\le b^{-1/8+o(1)}<m_t$
for all $j\le t$, closing the induction. This proves
\eqref{eq:uniform-comparison}, including the total variation
claim. In particular $S^b_t=S_t+o(1)$ uniformly there.
Use the variable reservoir at the start of this section in the
outer-sphere path bound. The exponent in its loss is at most
$A t(t+1)8^{4S_t}=o(L)$. The final finite change of product
measure and spectral contraction from
Section~\ref{sec:cavity-upper} give \eqref{eq:uniform-upper}.
This bound is at most $b^{-t/2}$ for sufficiently large $b$.
Every fixed multiple of $(\log L)^2$ is eventually admitted,
even with the stated rounding, since $S_t=o(\sqrt t)$.
This proves all assertions of Theorem~\ref{th:uniform-time}.

\subsection{How often the window must be larger}
The same proof gives a distributional restriction on slow
improvement, with no assumed decay law for the Gaussian process.
Let $t(A)$ be the largest integer $j\le e^{20 A}$
with $S_j\le A$, $A\ge1$. Then
\begin{equation}\label{eq:series-growth}
                \sum_{n\ge1}\frac{4^n}{t(2^n)}<\infty.
\end{equation}
Indeed, writing $a_l=2^{-l/2} S_{2^l}$ gives
$\sum_l a_l^2<\infty$ by splitting the $q_i$ into dyadic blocks,
applying Cauchy--Schwarz within each block and convolving the
block $\ell^2$ norms with the summable kernel $2^{-l/2}$, $l\ge0$
(with the first indices handled separately).
Terms at the exponential cap are summable. Group the other
indices by $2^l\le t(2^n)<2^{l+1}$. In each group
$2^n<S_{2^{l+1}}$, so the sum of $4^n/2^l$ is at most an
absolute constant times $a_{l+1}^2$. This proves
\eqref{eq:series-growth}. Taking $A=(\log L)/100$ recovers the
unrounded window in \eqref{eq:time-window}. In particular
$t(2^n)/(4^n n)$ is unbounded, also on the corresponding
integer-degree ranges by using the lower endpoint rounded upward.
This last assertion concerns a subsequence and is separate from
the bound valid for all sufficiently large odd degrees.

\section{Asymptotic location of the finite tests}\label{sec:product}
Define, from the Gaussian recursion of Section~\ref{sec:uniform-time},
\[
  \rho_j=R_{j,j-1},\qquad
  P_t=\prod_{j=1}^t \rho_j,\qquad
  A_t^+=\sum_{j=0}^{t-1}R_{tj}.
\]
The superscript refers to a positive parent drive. In particular
$P_t$ is a product of responses at consecutive times, while $A_t^+$
uses the entire last row of the response matrix.

\begin{theorem}\label{th:product}
Uniformly over $t\ge1$ satisfying \eqref{eq:time-window}, as $b\to\infty$,
\begin{align}
  m'_t(0)&=(1+o(1))b^{t/2}P_t,\qquad
  -2 B'_t(0)=(1+o(1))b^{t/2}P_t,\label{eq:product-derivative}\\
  u_t&=(1+o(1)) b^{-(t+1)/2}\,\frac{A_t^+}{P_t}
          =b^{-(t+1)/2+o(1)}.\label{eq:product-upper}
\end{align}
In particular $u_2\sim\sqrt{\pi/2}\,b^{-3/2}$.
The asymptotic equivalent is for the finite test. We obtain no relative control of the gap between this test and
$\varepsilon_c(d)$.
\end{theorem}

\begin{proof}
We first compute the pivotal probability for one input at the outermost
sphere in the free tree or in the half-tree with its prescribed negative
parent. Orient the path from this input to the root, $v_0,\ldots,v_t$.
A signal must travel one edge in every round. The two runs differing
only at $v_0$ agree at $v_j$ up to and including time $j-1$.
For $1\le j\le t$ propose a common word $w^j$ of length $j$ at
$v_j$ through that time. The incoming vote $v_{j-1}$ in the last
update of $v_j$ must be decisive. This means the sum of all other
votes in that update is zero. At an interior path vertex the number
of off-path branches is $N=b-1$. There is one further vote, from
$v_{j+1}$ at time $j-1$, already proposed. At the final vertex the
number is $N=b$ in the free tree or $N=b-1$ with a prescribed negative
parent in the half-tree.

Force $w^j$ into the $N$ side branches of $v_j$ through the necessary
times. Denote the side sums at times $i<j$ by $V_i$. For a fixed
tuple of words the tests at $v_j$ are the initial bit $w^j_0$ and
\begin{equation}\label{eq:local-piv}
 w^j_{i+1}(V_i+\eta_i)>0\quad(0\le i<j-1),\qquad
                V_{j-1}=s.
\end{equation}
Here $|\eta_i|\le2$ is the sum of the path and prescribed inputs,
and $s=0$ for $N=b$ or $s=\pm1$ for $N=b-1$, the negative of the
other input. These numbers are fixed by the tuple and the prescribed
parent. For $j=1$ the earlier checks are empty. All these vertex
experiments use disjoint labels. Together they are equivalent to the
tuple and pivotality. Indeed the earlier checks verify each proposed
word by induction on time, and the equalities then copy the input
along every edge at its first possible arrival. Conversely if at
any such step copying fails, no influence from $v_0$ can reach
the root by time $t$. Distinct successful tuples are disjoint.

Let $D_j(w)$ be the following Gaussian face weight for a length-$j$
word $w$. Set $a_i=F_i(w)$ for $0\le i<j$ and let $Z$ have the
limiting covariance on those indices. Put
\[
 D_j(w)=\phi(a_{j-1})\,\Prob\big\{
      w_{i+1}(Z_i+a_i)>0,\ 0\le i<j-1
              \ \big|\ Z_{j-1}=-a_{j-1}\big\}.
\]
The initial mass $1/2$ and the lattice span two are already combined.
If $L_j$ is the full local probability in \eqref{eq:local-piv}
including the initial bit, we claim, uniformly over all the tuples,
\begin{equation}\label{eq:local-piv-est}
                 \sqrt b\,L_j=D_j(w^j)+O(b^{-1/8+o(1)}).
\end{equation}
For $N=b$ this is the single-face comparison in
Section~\ref{sec:uniform-time}, with bounded lattice offsets in the
remaining comparisons. For $N=b-1$ the same comparison follows
as follows. Write $a_i^b=F_i^b(w^j)$, so the individual means are
$a_i^b/\sqrt b$ and $|a_i^b|\le3t$. The atom is
\[
 2^{-N}\binom N{(N+s)/2}
 (1-(a_{j-1}^b)^2/b)^{(N-|s|)/2}
 (1+s a_{j-1}^b/\sqrt b)^{|s|}.
\]
After multiplication by $\sqrt b$ this is
$2\phi(a_{j-1}^b)+O((t+1)^4/\sqrt b)$ by Stirling's bounds.
Conditional on the sum, order the branches in the two groups of
sizes $(N\pm s)/2$. For the other normalized sums the conditional
means are
\[
  (N/b)(a_i^b-\gamma_i a_{j-1}^b)+\gamma_i s/\sqrt b,\qquad
  \gamma_i=\Cov(Y_i,Y_{j-1})/
                   \Var Y_{j-1}.
\]
The covariance calculation in the same comparison changes by
$O(1/b)$ entrywise from the group sizes and the factor $N/b$.
Equivalently append one zero centered summand in
\eqref{eq:smooth-bound}. Thus the same error there holds,
since the minimum pair separation is $b^{-o(1)}$ or larger.
Switching to $C,F$ uses \eqref{eq:face-lipschitz} and the stronger
$b^{-1/8+o(1)}$ error proved during the induction for
Theorem~\ref{th:uniform-time}. This proves \eqref{eq:local-piv-est}.

Varying only $h_{j-1}$ in the last Gaussian update gives
$\sum_w D_j(w)=\rho_j$, by the initial probability $1/2$ and
the jump of size two. In particular $0<\rho_j\le 2^j$, since every $D_j(w)$ lies in $(0,1)$ for
the nonsingular finite Gaussian.
Multiplying \eqref{eq:local-piv-est} over $j$, the leading terms
are now independent of the neighboring words. Summation over the
$2^{t(t+1)/2}$ proposals gives
\[
   b^{t/2}\Prob(\text{one specified outer input is pivotal})
                         =P_t+O(b^{-1/8+o(1)}).
\]
Here the telescoping product errors cost at most
$t\,2^t\,2^{t(t+1)/2}$ times the largest single error,
which is admissible by $t\le(\log b)^{1/5}$.

There are $d b^{t-1}$ such inputs in the free tree and $b^t$
in the half-tree. At fairness each contributes its pivotal probability
to the derivative of the spin mean in $u$, by the elementary
product derivative. The free outer contribution lower bound of
Section~\ref{sec:uniform-time} now gives $P_t\ge b^{-o(1)}$,
uniformly. The inside contribution is at most $O(b^{(t-1)/2})$
by Cauchy--Schwarz applied to the sum of the inner initial spins.
This proves \eqref{eq:product-derivative}.

The entries $R_{ij}$ are nonnegative by inductive monotonicity in
$h_j$ with the other inputs fixed, since all earlier feedback
coefficients are nonnegative. In fact $\rho_j\le2\phi(0)$.
Condition on all residuals $Z_i-C_{i,j-1}Z_{j-1}$, $i<j-1$.
These are independent of $Z_{j-1}$, and the previous signs are
nondecreasing in $Z_{j-1}$ since $C$ is entrywise nonnegative.
The last field as a function of $Z_{j-1}$ increases by at least
the increase of its argument. Thus the preimage of a field
interval of length $h$ has length at most $h$. Multiplying its
probability bound by two and differentiating yields the claim.
Hence $A_t^+\ge \rho_t$, and
$P_{t-1}\le\exp(O(t^2))$ (put $P_0=1$), so that
$A_t^+\ge b^{-o(1)}$. Also $A_t^+\le3t$ by the uniform comparison
proof. For the negative drive the fair half-tree mean is
$-b^{-1/2}(A_t^++O(b^{-1/10}))$. For $u$ equal to any fixed
positive multiple $a$ of $b^{-(t+1)/2} A_t^+/P_t$, the product
likelihood expansion therefore yields
\[
      1-2 B_t(u)= b^{-1/2} A_t^+\big(a-1+o(1)\big).
\]
Indeed $b^t u^2=b^{-1+o(1)}$ bounds the error up to an absolute
constant. Comparing with \eqref{eq:z-fixed} and taking fixed
$a$ on both sides of one proves \eqref{eq:product-upper}.
Finally $\rho_1=2\phi(0)$ and $R_{20}=0$, since $\tau_2$ uses
$\tau_0,Z_1$ and $h_1$ but not $h_0$. This gives the stated $u_2$.
\end{proof}

\section{A window controlled by consecutive responses}
\label{sec:cav-response-window}
We sharpen the window by controlling the propagation of errors in
coordinates normalized by the successive Gaussian prediction errors.
Only the response product of the comparison process is needed.
Write $\ell_T=-\log P_T$, where
$P_T=\prod_{j=1}^T R_{j,j-1}$.
Recall $0<\rho_j=R_{j,j-1}\le\sqrt{2/\pi}<1$.

\begin{theorem}\label{th:cav-response-window}
For all sufficiently large $b$ the uniform comparison
\eqref{eq:uniform-comparison}, including the free-history total
variation estimate, holds throughout
\begin{equation}\label{eq:cav-response-window}
               \ell_T\le 10^{-4}\log b,\qquad T\ge1 .
\end{equation}
In this window, uniformly,
\[
 m'_T(0),\ -2B'_T(0)=(1+o(1))b^{T/2}P_T,\qquad
 u_T=(1+o(1)) b^{-(T+1)/2}\,\frac{A_T^+}{P_T},\qquad
 \varepsilon_c(d)\le u_T\le b^{-T/2}.
\]
The two derivatives have the same displayed equivalent.
The exponent simplification $u_T=b^{-(T+1)/2+o(1)}$ follows
on the smaller windows with $\ell_T=o(\log b)$.
\end{theorem}

\subsection{The cost of all successive prediction errors}
Let $C$ be the Gaussian recursion covariance on $0,\ldots,T$ and
$C=LL^{\mathsf T}$ its Cholesky factorization, with positive
diagonal entries. Here $L$ is a matrix, and we write $N=\log b$
for the logarithm. Set
$v_j=L_{jj}^2=\Var(Z_j\mid Z_{<j})$, with $v_0=1$.
This number is also the squared error of the best linear prediction
of $\tau_j$ from $\tau_{<j}$.
In the following bounds a matrix norm without a subscript is the
Euclidean operator norm, and $\|\cdot\|_{\mathrm{F}}$ denotes Frobenius norm.

\begin{lemma}\label{lem:cav-innovation-budget}
For every $T\ge1$,
\[
 T\le5\ell_T,\qquad
 \sum_{j=1}^T\log(1/v_j)\le53\ell_T,\qquad
 \|L^{-1}\|\le\exp\big((1+53\ell_T)/2\big).
\]
\end{lemma}
\begin{proof}
The first bound follows from $\rho_j\le\sqrt{2/\pi}$.
Conditional on $\tau_0,Z_{<j-1}$, the last field for $\tau_j$
is normal with some mean $a\sqrt{v_{j-1}}$ and variance $v_{j-1}$.
As $h_{j-1}$ varies, the earlier signs remain fixed. Thus
\[
  \rho_j\sqrt{v_{j-1}}=\Expct[2\phi(a)],\qquad
  v_j\ge\Expct[4\Phi(a)\Phi(-a)].
\]
The inequality follows by enlarging the conditioning information
for prediction and allowing arbitrary predictors.
Here $\phi,\Phi$ are the standard normal density and distribution
function. For $x\ge0$, $\Phi(-x)\ge\phi(x+1)$ by integration over
$[x,x+1]$, and $x\le1+x^2/4$. Consequently
$4\Phi(a)\Phi(-a)\ge (2\phi(a))^{3/2}/10$.
By Jensen,
\[
   v_j\ge \tfrac1{10}(\rho_j\sqrt{v_{j-1}})^{3/2}.
\]
Taking negative logarithms and summing gives an upper bound
$4T\log10+6\ell_T\le53\ell_T$ for the sum in the lemma.
Finally the determinant of $C$ is $\prod_j v_j$ and its trace
is $T+1$. The product of its $T$ largest eigenvalues is at most
$((T+1)/T)^T\le e$, proving the last claim.
\end{proof}

Fix $j$ first. On the free tree the outer-input asymptotic in the proof of Theorem~\ref{th:product} gives
\[
 b^{-j/2}\Expct X_jD_j\to P_j.
\]
Passing to this fixed-time limit in the sphere argument of \eqref{eq:pair-separation} gives
\begin{equation}\label{eq:cav-product-gap}
  p_{ij}:=\Prob(\tau_i\ne\tau_j)\ge P_j^2/4
          \qquad (0\le i<j).
\end{equation}
This holds for the entire Gaussian recursion without assuming any
growing-time comparison. Throughout \eqref{eq:cav-response-window},
for all sufficiently large $b$,
\begin{equation}\label{eq:cav-window-constants}
 T\le0.0005 N,\qquad m=P_T^2/8\ge b^{-0.00021},\qquad
                    \|L^{-1}\|\le b^{0.0027}.
\end{equation}
The same inverse bound holds on prefixes by triangularity.

\subsection{A Gaussian law using the finite-tree data}
Define a comparison law $\widehat{\Prob}$ using a fair initial
sign $\widehat\tau_0$, an independent centered Gaussian $\widehat Z$
of covariance $C^b$, and
\[
 \widehat\tau_{i+1}
  =\operatorname{sign}(\widehat Z_i+F_i^b(\widehat\tau)).
\]
Write $\widehat R_{ji}$ for the derivative of
$\widehat{\Expct}\widehat\tau_j$ when an external real field
is added at index $i$, holding $C^b,F^b$ fixed.
The covariance $C^b$ is positive definite: assigning every initial
spin on sphere $s$ the desired root sign at time $s$ realizes
any prescribed finite root word, because the children outvote
their parent at every inward step.

Whenever the actual pair probabilities through $j-1$ have lower
bound $m$ for both agreement and disagreement, the single-face
comparison gives
\begin{align}
 &d_{\mathrm{TV}}\big(\mathcal L(X_{\le j}),
             \mathcal L(\widehat\tau_{\le j})\big)\le b^{-0.124},
 \notag\\
 &\max_{r,s\le j}|C^b_{rs}
       -\widehat{\Expct}[\widehat\tau_r\widehat\tau_s]|
                \le b^{-0.124},\label{eq:cav-datum-noise}\\
 &\max_x |F^b_j(x)-\widehat R_j x|\le b^{-0.124}.
                    \label{eq:cav-datum-response}
\end{align}
Here $\widehat R_j$ is row $j$, with zero entries from $j$ onward.
Indeed the derivations of \eqref{eq:path-compare} and
\eqref{eq:response-compare} remain valid at $T\le0.0005N$.
The time bounds there use $T\le\sqrt b/24$ and $T^4/b=o(1)$,
and all dimension factors displayed in those estimates are retained.
The second main term is precisely $\widehat R_j x$ by differentiating
a finite sum over words. After summation the error bound is
$O(2^{T+1}(T+1)^7m^{-1}b^{-1/8})$, which satisfies the stated
bounds by \eqref{eq:cav-window-constants}. The full word sum will
enter as an additive error only.

\subsection{Stability in the normalized coordinates}
At any prefix define the matrices
\[
  D=L^{-1}(C^b-C)L^{-\mathsf T},\qquad
  B=L^{-1}(\widehat R-R)L,\qquad
                 \eta=\|D\|_{\mathrm{F}}+\|B\|_{\mathrm{F}}.
\]
Throughout the next argument all these matrices are restricted to
indices $0,\ldots,j-1$, with $j\ge1$. Write
$\delta=b^{-0.118}$ and assume $\eta\le b^{-0.110}$.
Since each row of $L$ has norm one, $C^b-C$ has every entry
bounded by $\eta$ on this prefix. By
\eqref{eq:cav-product-gap} and \eqref{eq:cav-window-constants}
the required pair bounds hold for the estimates
\eqref{eq:cav-datum-noise}--\eqref{eq:cav-datum-response}
through $j$. All polynomial factors in $T$ multiplying
$b^{-0.124}\|L^{-1}\|^2$ below are bounded within $\delta$,
for large $b$.

We compare two laws on the same space consisting of a fair initial
sign and a real vector $H=(H_0,\ldots,H_{j-1})$ of total fields.
Write $x$ for the sign word starting with this initial sign and
continuing with $x_{i+1}=\operatorname{sign}H_i$.
The Gaussian recursion law $\Prob$ and the law
$\widehat{\Prob}$ have densities, conditional on the initial sign,
\[
    \phi_C(H-Rx_{<j}),\qquad
    \phi_{C^b}(H-F^b_{<j}(x)),
\]
where the subscripts on $\phi$ specify Gaussian covariance.
In each case this follows by translation on each sign cell.
All shifts are triangular, so the real fields and Gaussian inputs
determine each other away from the zero-probability boundaries.
Put
\[
 z=L^{-1}(H-Rx_{<j}),\quad W=L^{-1}x_{<j},\quad
 d(x)=L^{-1}(F^b_{<j}(x)-R x_{<j}),\quad
 \widehat z=z-d(x).
\]
Under $\Prob$, $z$ is standard normal and
$\Expct WW^{\mathsf T}=I$. Under $\widehat{\Prob}$,
$\widehat z$ has covariance $I+D$ and is centered Gaussian.
From \eqref{eq:cav-datum-response},
$d(x)=BW+\epsilon(x)$ with $\sup_x\|\epsilon(x)\|\le\delta$.
Thus $(\Expct\|d(x)\|^2)^{1/2}\le\eta+\delta$.
Also $\Expct z^{\mathsf T}d(x)=0$, since coordinate $i$ of
$d$ depends only on the initial sign and $z_{<i}$.

The relative entropy from $\Prob$ to $\widehat{\Prob}$
is
\[
 \tfrac12\left(\log\det(I+D)
     +\Expct\big[(z-d)^{\mathsf T}(I+D)^{-1}(z-d)
                           -z^{\mathsf T}z\big]\right)
 \le 4(\eta+\delta)^2 .
\]
Indeed $\log\det(I+D)+\operatorname{tr}((I+D)^{-1}-I)
\le 2\|D\|_{\mathrm{F}}^2$ for $\|D\|\le1/2$ by the scalar inequality
on each eigenvalue. In the cross term subtract the identity by the
preceding orthogonality and use
$(\Expct\|((I+D)^{-1}-I)z\|^2)^{1/2}\le2\eta$.
The quadratic term in $d$ is at most $2(\eta+\delta)^2$.
Writing $a=\eta+\delta$, the Hellinger inequality therefore gives
\begin{equation}\label{eq:cav-hellinger}
  |\Expct f-\widehat{\Expct}f|
       \le \sqrt{8}\,a
         \big(\Expct f^2+\widehat{\Expct} f^2\big)^{1/2}.
\end{equation}
This follows by factoring a difference of densities into the
difference and sum of their square roots, using
$\int(\sqrt p-\sqrt q)^2\le D_{\mathrm{KL}}(p\Vert q)$.

We extend the two matrices by one row, and in the symmetric
case one column. Let $l=L_{j,<j}^{\mathsf T}$ from the extended
factor, so $\|l\|\le1$ and $\Expct W x_j=l$.
By \eqref{eq:cav-datum-noise},
$\widehat{\Expct} WW^{\mathsf T}$ differs from $I+D$
by operator norm at most $\delta$. Hence it has norm at most two.
Applying \eqref{eq:cav-hellinger} to $f=x_j u^{\mathsf T}W$ for
each unit vector $u$, then using \eqref{eq:cav-datum-noise}
for the actual tree, gives
\[
  e=L^{-1} C^b_{<j,j}-l,\qquad \|e\|\le 8a .
\]
The new column of $D$ above the diagonal is $(e-Dl)/\sqrt{v_j}$
and its new diagonal entry is
$(-2l^{\mathsf T}e+l^{\mathsf T}Dl)/v_j$.
This follows by substituting the new normalized sign
$(x_j-l^{\mathsf T}W)/\sqrt{v_j}$ in the second moments, using
$x_j^2=1$.

For the response row, Gaussian differentiation of the same
translated densities gives
\[
    R_{j,<j} L =\Expct[x_j z^{\mathsf T}],
 \qquad
    \widehat R_{j,<j} L =
      \widehat{\Expct}[x_j\widehat z^{\mathsf T}](I+D)^{-1}.
\]
Here $L$ on the right of a row denotes the old prefix factor.
Apply \eqref{eq:cav-hellinger} to $f=x_j u^{\mathsf T}\widehat z$.
Its two second moments are bounded by $(1+a)^2$ and $1+\eta$.
Replacing $\widehat z$ by $z$ under $\Prob$ costs at most $a$
in the vector norm, and removing $(I+D)^{-1}$ on the other side
costs at most $2\eta\sqrt{1+\eta}$. Consequently
$\|(\widehat R_{j,<j}-R_{j,<j})L\|\le13a$.
The new row of $B$ has zero diagonal and earlier part
$((\widehat R_{j,<j}-R_{j,<j})L-l^{\mathsf T}B)/\sqrt{v_j}$.
We conclude
\[
                         \eta_{\mathrm{new}}
                  \le \frac{100}{v_j}(\eta+\delta).
\]
The estimates for vector rows used arbitrary unit projections.
In particular no power of $T$ multiplies the preceding error
in this recursion.

The initial errors are zero. Since $v_j\le1$, the bound at every
prefix is at most
\[
     T\delta\,100^T \exp(53\ell_T)
           \le b^{-0.118+0.0005\log 100+0.0053+o(1)}
           < b^{-0.110}.
\]
Since $\log 100<4.61$, the constant exponent is at most $-0.110395$. For sufficiently large $b$ the $o(1)$ term has absolute value below $0.0003$. This closes the induction. Undoing the normalization costs at
most $\sqrt{T+1}\|L^{-1}\|$ for the response on a prescribed
sign word because each row of $L$ has norm one. The uniform
entry errors of $C^b,F^b$ are therefore at most $b^{-0.107}$.
The free-history total variation assertion follows from
\eqref{eq:cav-hellinger} and \eqref{eq:cav-datum-noise}.

\subsection{Summing path tuples without a quadratic time exponent}
The face calculation in \eqref{eq:local-piv-est} gives in the
present window
\[
             \big|\sqrt b\,L_j-D_j(w^j)\big|\le b^{-0.106}.
\]
Indeed the bounded lattice offsets have the same local error
as in that calculation and the switch to limiting Gaussian
data costs $O((T+1)^4m^{-3} b^{-0.107})$.
Write $\epsilon=b^{-0.106}$. For a fixed tuple, the product error
is bounded by
$\prod_j(D_j(w^j)+\epsilon)-\prod_jD_j(w^j)$, by expanding
the product and taking absolute values. This bound is valid even
though the exact local probabilities depend on adjacent words.
The sum of these errors over all tuples is
\[
    \prod_{j=1}^T(\rho_j+2^j\epsilon)-P_T
          \le \exp(T2^T\epsilon)-1\le b^{-0.105},
\]
using $\rho_j\le1$ in each nonempty error term.
Since $P_T\ge b^{-0.0001}$, this is $o(P_T)$.
All remaining steps of Theorem~\ref{th:product} apply. In detail,
the inner derivative contribution relative to the outer one is
$O(b^{-1/2}/P_T)=o(1)$. The half-tree mean at fairness equals
$-b^{-1/2}(A_T^++O(b^{-0.107}))$ and
$P_T\le A_T^+\le 3T$. At a fixed positive multiple of
$b^{-(T+1)/2}A_T^+/P_T$, the likelihood error is at most
$O(b^{-1}(3T)^2 b^{0.0002})=o(b^{-1/2}A_T^+)$.
The target $1-2 z_d\sim b^{-1}$ is also negligible on this scale,
proving all assertions of Theorem~\ref{th:cav-response-window}.

\subsection{How return to an earlier vote restricts intermediate changes}
Let
\[
  Z_i+F_i(\tau)=V_i,\qquad
  e_i=\Expct|V_i|,\qquad
  A_i=A_i^+=F_i(\mathbf{1}),\qquad A_0=0.
\]
In this subsection all signs are the fair Gaussian recursion signs.
For any finite $T$, $C$ denotes their second moment matrix through
$T$ and $R$ the corresponding response matrix with zero entries
on and above the diagonal.

\begin{lemma}\label{lem:cav-response-metrics}
There is an absolute $C_0$ such that, writing $s=1+S_{T+1}$,
\begin{align}
 &R C R^{\mathsf T}\preceq C,\qquad
      A_i\le C_0\sqrt{s}\quad(i\le T),\label{eq:cav-cone-row}\\
 &\|R_t-R_i\|_C
        \le C_0 p_{it}\sqrt{\log(2/p_{it})}
             \quad (i<t\le T).\label{eq:cav-rare-row}
\end{align}
Here $R_t$ denotes a row and $\|a\|_C^2=a C a^{\mathsf T}$.
For $0\le i<t\le T$ of the same parity,
\begin{equation}\label{eq:cav-close-return}
   \sum_{j=i}^{t-1} q_j
      \le C_0\sqrt{T p_{it}}\,s^{1/4}.
\end{equation}
\end{lemma}
\begin{proof}
The Gaussian score formula gives $\Expct\tau Z^{\mathsf T}=RC$.
The first inequality is orthogonal projection onto the linear
Gaussian space. The projection of a sign has norm at most
$\kappa=\sqrt{2/\pi}$ by testing against one standard normal
variable and bounding its mean absolute value. The projection of
a sign difference is bounded by the supremum of
$2\Expct[|G|;\mathcal D]$ for $G$ standard normal and
$\Prob(\mathcal D)=p_{it}$. Integration of the normal tail gives
\eqref{eq:cav-rare-row}.
Partition the two parity lists into $O(s)$ intervals of change
sum at most $1/4$, as in Section~\ref{sec:cavity-upper}.
Correlations inside each interval are at least $1/2$ by a union
bound and all other correlations are nonnegative. Nonnegativity
of response coefficients therefore gives
$\frac12\sum_B(\sum_{j\in B}R_{ij})^2\le\kappa^2$.
Cauchy--Schwarz gives the bound on $A_i$. In particular
$|F_i(\tau)|\le C_0\sqrt s$.
By bipartiteness, $C$ has zero cross-parity entries and $R_{ij}=0$
when $i,j$ have the same parity. This follows also from the
finite-tree limits of $C^b$ and $F^b$ since $F_i^b$ uses only
opposite-parity drive bits.

The edge-reversal identity and the sign maximization give
\begin{align*}
 e_{j+1}-e_j
    &=\Expct[(\tau_{j+2}-\tau_j)V_{j+1}]\ge c q_j^2,\\
 e_t-e_i&\le\Expct[(\tau_t-\tau_i)V_{t+1}].
\end{align*}
Indeed $\Expct[\tau_a V_b]= (RC+CR^{\mathsf T})_{ab}$
is symmetric, and $\tau_{j+1}=\operatorname{sign}V_j$.
For the lower bound on increments, any interval of length $u$ has
$V_{j+1}$-probability at most $\phi(0)u$ by the residual conditioning
from Theorem~\ref{th:product}, and we integrate over the smallest fields.
Moreover $\Expct[(V_a-V_b)^2]\le 16 p_{ab}$ by
\eqref{eq:cav-cone-row} and $(x+y)^2\le2x^2+2y^2$.
Thus $p_{i+1,t+1}\le C_0 p_{it}^{1/3}$ by splitting at
$|V_i|\le p_{it}^{1/3}$ and applying Markov's inequality.

The key cancellation is
\[
 e_t-e_{i+1}
 \le\Expct[(\tau_t-\tau_i)(V_{t+1}-V_{i+1})].
\]
Indeed $\Expct[(\tau_t-\tau_i)V_{i+1}]
\le\Expct[(\tau_{i+2}-\tau_i)V_{i+1}]=e_{i+1}-e_i$.
The Gaussian part of the last difference of fields has variance
$4p_{i+1,t+1}$. On an event of mass $p=p_{it}$ its absolute
first moment is at most
$C p^{1+1/6}\sqrt{\log(2/p)}\le C p$.
The memory terms cost at most $C p\sqrt{s}$ by the row bound,
applied through $T+1$. Consequently
$\sum_{j=i+1}^{t-1} q_j^2\le C p\sqrt{s}$.
The excluded first change satisfies
$q_i\le p+\sum_{j=i+2}^{t-1}q_j$ by traversing the parity list.
Cauchy--Schwarz completes \eqref{eq:cav-close-return}.
\end{proof}

\subsection{A one-sided response condition}
Put
\[
 B_T=\max_{0\le i<h\le T}
             \frac{(A_h-A_i)_+}{\sqrt{p_{ih}}}.
\]
\begin{lemma}\label{lem:cav-drift-product}
For every $T\ge1$,
\begin{equation}\label{eq:cav-drift-product}
     \ell_T\le C_1 T^3(B_T^2+\log(2T)).
\end{equation}
In particular, if $B_T=O(T^\beta)$ for some fixed $\beta\ge0$,
then for every $0<\alpha<1/(3+2\beta)$ one has
\[
 \varepsilon_c(d)\le
   \exp\{-(1/2+o(1))(\log d)^{1+\alpha}\}.
\]
This last implication is conditional.
\end{lemma}
\begin{proof}
Fix $0\le h<T$ and let $U$ be the Gaussian recursion sign vector
through $h$. On its finite probability space take $u_i=U_i$ as unit
vectors of Gram matrix $C$. For each $i<h$ couple the law of $U$
given $U_i=-1$ to the law given $U_i=+1$ in increasing order,
using association from the fixed-time limit. Restrict the pair to
the event that the lower endpoint has $U_h=+1$. Both endpoints
then have $U_h=+1$, and the restricted mass is $p_{ih}$ by reversal.
Each marginal submeasure is dominated by twice the free law.
Let $f_i$ be the density of the upper marginal minus that of the
lower marginal, divided by $\sqrt{p_{ih}}$.
Then $\|f_i\|_2\le2$, $\langle f_i,u_h\rangle=0$,
$\langle f_i,u_j\rangle\ge0$ for every $j$ and
$\langle f_i,u_i\rangle=2\sqrt{p_{ih}}$.
The case $h=0$ needs no such vectors.

For the all-positive word in the last face weight $D_{h+1}$,
condition on $Z_h=-A_h$. The remaining fields have means
$A_i-C_{ih}A_h\ge -B_T\sqrt{p_{ih}}$, variances
$1-C_{ih}^2\le4p_{ih}$ and centered Gaussian parts represented
by $u_i-C_{ih}u_h$. Shift the underlying standard Gaussian vector
by $(B_T+3\sqrt{\log(2T)})\sum_{i<h} f_i$.
The marginal inequalities and a Gaussian union bound give positive
fields simultaneously with probability at least $1/2$.
The squared shift norm is at most
$C T^2(B_T^2+\log(2T))$. Cauchy--Schwarz for the Gaussian shift
therefore bounds the original conditional probability below by
$\frac14\exp\{-C T^2(B_T^2+\log(2T))\}$.
The remaining factor $\phi(A_h)$ is bounded below by
$\exp(-C T)$ from \eqref{eq:cav-cone-row}.
Thus $\rho_{h+1}\ge D_{h+1}(\mathbf{1})$ gives
\eqref{eq:cav-drift-product} on summing logarithms.
The conditional implication follows from
\eqref{eq:cav-response-window} at $T=\lfloor(\log b)^\alpha\rfloor$.
\end{proof}

There are two ways to narrow the unproved hypothesis in this lemma.
First, suppose that for some $K_T\ge1$ and all $j\le T-2$,
\begin{equation}\label{eq:cav-old-growth}
 \sum_{k<j}(R_{j+2,k}-R_{j,k})(1-C_{k,j+1})
                  \le K_T q_j .
\end{equation}
This holds if each old response column is nonincreasing from one
row to the next of its parity, but such monotonicity is not assumed
or proved here. Adding the missing projection gives
\begin{align*}
 A_{j+2}-A_j
 &\le K_T q_j+\Expct[(\tau_{j+2}-\tau_j)Z_{j+1}]\\
 &\le (K_T+C\sqrt{s})q_j+e_{j+1}-e_j .
\end{align*}
In the first line the only new nonzero column is $j+1$ and
$C_{j+1,j+1}=1$. Summing over the same parity and using
\eqref{eq:cav-close-return} bounds $B_T$ by
$C\sqrt T s^{1/4}(K_T+\sqrt{s})$.
Indeed each energy increment in this sum is nonnegative, and
$e_h-e_i\le C p_{ih}(\sqrt{s}+\sqrt{\log(2/p_{ih})})$
by the field bound and the normal tail. Opposite parities have
$p_{ih}=1/2$.

Second, old positive increments alone admit a finite-data test.
For $i<h$ of the same parity let
$J_{ih}=\{k<i:R_{hk}>R_{ik}\}$, and for an ordered subset $J$
write $s(J)$ for the sum of mismatch probabilities between
successive elements, zero for fewer than two elements.
Let $M_T$ be the maximum of $s(J_{ih})$ over pairs with
$p_{ih}\le1/(T\sqrt s)$, with the empty maximum interpreted as zero.
Then unconditionally
\[
             B_T\le C\big(\sqrt T\,s^{3/4}+\exp(C M_T)\big).
\]
For a close pair, let $J$ be the entire positive support of
$R_h-R_i$. The new columns lie in $[i,h)$, in a single parity
list, and by \eqref{eq:cav-close-return} their mismatch sum is
$O(1)$. The one connecting gap costs at most one. Hence
$s(J)\le M_T+O(1)$. By greedy blocking and association the event
$\{U_k=+1:\ k\in J\}$ for a free recursion word $U$ has probability
at least $\exp(-C(1+M_T))$. On that event
$(R_h-R_i)U\ge A_h-A_i$. Apply \eqref{eq:cav-rare-row} and
$p\sqrt{\log(2/p)}\le C\sqrt p$.
For other pairs the row bound alone suffices.
This confines one possible obstruction to gains on old columns
spread over many temporally separated indices, for pairs whose
output signs almost coincide. No bound $M_T=O(\log T)$ is claimed.

\section{A polynomial bound on the logarithm of the response product}
\label{sec:cav-tangent}

\begin{theorem}\label{th:cav-tangent}
There are absolute constants $C,c>0$ such that in the fair
Gaussian recursion,
\[
   -\log\rho_{h+1}\le C(h+2)^{17/2},\qquad
                   \ell_T\le C(T+1)^{19/2}.
\]
In particular, for all sufficiently large odd $d$,
\begin{equation}\label{eq:cav-tangent-threshold}
                 \varepsilon_c(d)
                  \le\exp\{-c(\log d)^{1+2/19}\}.
\end{equation}
\end{theorem}

We construct a point of the last Gaussian face with a prescribed
earlier history. Two different measures of size are relevant.
The vector representing the memory of this history must have
polynomial norm after Gaussian normalization. A vector realizing
the strict signs on the central hyperplane can have much larger
norm, because we can shrink it before translating the memory.
Its cost will involve the logarithm of its norm.

\subsection{Separation of preceding fields}

Use the notation $V_i=Z_i+R_i\tau$, so that
$\tau_{i+1}=\operatorname{sign}V_i$. Recall that
$p_{ij}=\Prob(\tau_i\ne\tau_j)$, $\Expct Z_i Z_j=1-2p_{ij}$,
and
\[
  RCR^{\mathsf T}\preceq C,\qquad
  \|(R_i-R_j)\tau\|_2\le C p_{ij}\sqrt{\log(2/p_{ij})}.
\]
These are the Gaussian projection and rare-event bounds of
Lemma~\ref{lem:cav-response-metrics}. We use an absolute
uniform upper bound $A=C_0 n^{1/4}\ge1$ on $|R_i x|$ for
$i\le n$ and all sign words $x$. Indeed
$\sum_{j\le n}q_j\le C\sqrt n$ by the energy bound, and
\eqref{eq:cav-cone-row} applies to the nonnegative rows of $R$.

For any standard normal $G$ in the Gaussian linear span and
$u>0$, $x\ge0$, we have
\begin{equation}\label{eq:cav-tangent-small}
 \Prob(|V_i|\le u,\ |G|\ge x)\le C u e^{-c x^2},\qquad
 \Prob(|V_i|\le u|G|)\le C u .
\end{equation}
To verify the first inequality condition on $\tau_0$ and all
Gaussian residuals orthogonal to $Z_i$. Every earlier Gaussian
coordinate is nondecreasing as $Z_i$ increases, since all
correlations are nonnegative. By positivity and triangularity
of $R$, the total field $V_i$ increases at least at unit speed,
so its interval has preimage of length at most $2u$. Write
$G=\gamma Z_i+G^\perp$, where $|\gamma|\le1$ and $G^\perp$
is independent of $Z_i$ with variance at most one. On
$|G^\perp|\ge x/2$ use the uniform density bound for $Z_i$
and the tail of $G^\perp$. On the complement use the normal
density restricted to $|Z_i|\ge x/2$. For the second inequality
sum the first bound on the ranges $k\le |G|<k+1$, $k\ge0$.

Consequently
\begin{equation}\label{eq:cav-tangent-forward}
                   p_{i+1,j+1}\le C\sqrt{p_{ij}}.
\end{equation}
In fact, writing $p=p_{ij}>0$, a sign disagreement requires
$|V_i|\le2|Z_i-Z_j|$, or $|V_i|\le\sqrt p$, or
$|(R_i-R_j)\tau|>\sqrt p/2$. The first two probabilities
are $O(\sqrt p)$ by \eqref{eq:cav-tangent-small} because the
Gaussian difference has variance $4p$. The last is
$O(p\log(2/p))=O(\sqrt p)$ by the rare-event bound. The
zero-distance case is immediate.

\subsection{Two source words agreeing away from a small cluster}

Fix $h\ge2$ and set $n=h+2$,
$\mathcal J=\{0\le i\le h:i\equiv h\pmod2\}$,
$m=|\mathcal J|$. Let $U=(\tau_i)_{i\in\mathcal J}$ with its
usual law $\mu$. We shall use the coordinate functions $u_i=U_i$
as unit vectors in the finite real Hilbert space $L^2(\mu)$.
The inner product and $L^1$ norm for functions on that space
are taken with respect to $\mu$. Put
\[
 p_i=p_{ih},\quad
 \epsilon=\epsilon_0 n^{-3},\quad
 N=\{i\in\mathcal J\setminus\{h\}:p_i\le\epsilon\},\quad
 D=\mathcal J\setminus(N\cup\{h\}),
\]
where $\epsilon_0>0$ is a sufficiently small absolute constant
chosen below. We claim that there is a function $f$ satisfying
\begin{equation}\label{eq:cav-tangent-pair}
 \langle f,u_h\rangle=1,\quad
 \langle f,u_i\rangle=0\ (i\in D),\quad
 \|f\|_1=1,\qquad \|f\|_2\le \exp(C n^{15/2}).
\end{equation}

We prove the claim by producing two words of mass at least
$\exp(-C n^{15/2})$ each having opposite signs at $h$ and
identical values on $D$. In this construction generate the
\emph{source} signs using the preceding Gaussian fields. For
$i\in D$, $i\ge1$, set $z_i=p_{i-1,h-1}$. By
\eqref{eq:cav-tangent-forward},
\[
           1/2\ge z_i\ge c\epsilon^2 .
\]
Represent the preceding Gaussian coordinates $Z_{i-1}$ by
unit vectors $w_i$ of Gram entries $\Expct\tau_{i-1}\tau_{j-1}$,
using the span of all such vectors with
$i\in\mathcal J$, $i\ge1$, including $h$.
These vectors can themselves be taken to be sign functions.
Set
\[
   v_i=\frac{w_i-(1-2z_i)w_h}{2\sqrt{z_i}},
   \qquad \|v_i\|^2=1-z_i .
\]
They are orthogonal to $w_h$. For distinct indices their inner
product is at least $-\sqrt{z_i z_j}$, by writing its numerator
after division by four as
$\Prob(w_i\ne w_h,w_j\ne w_h)-z_i z_j$ on this sign space.

First treat those $i\in D$ with $i\ge1$ and $z_i\le1/(4n)$.
For every probability vector $\pi$ on these indices,
\[
     \left\|\sum_i\pi_i v_i\right\|^2
       \ge\sum_i\pi_i^2-\left(\sum_i\pi_i\sqrt{z_i}\right)^2
       \ge 3/(4n).
\]
The minimum-norm point of their convex hull divided by its
squared norm has inner product at least one with each $v_i$,
by differentiating toward that vertex. Thus there is a vector
$y_0\perp w_h$ of norm at most $C A\sqrt n/\epsilon$
such that $\langle y_0,w_i\rangle\ge10 A$ on this group,
by $z_i\ge c\epsilon^2$. If the group is empty take $y_0=0$.

For the other indices $i\in D$, $i\ge1$, with $z_i>1/(4n)$,
let $a_i$ be the unit vector in the direction of the projection
of $w_i$ onto $w_h^\perp$. The projected length is
$2\sqrt{z_i(1-z_i)}\ge c/\sqrt n$. Choose signs $s_i$
maximizing
\[
                   \left\|y_0+L\sum_i s_i a_i\right\|^2,
                      \qquad L=C_1 A\sqrt n ,
\]
where $C_1$ is a sufficiently large absolute constant.
Writing the maximizing vector as $y$, comparison with a
single sign reversal gives $s_i\langle y,a_i\rangle\ge L$.
Thus $|\langle y,w_i\rangle|\ge10A$ on this group.

For the first group the preceding adjustment may affect its
margins. To retain them, choose the scale in the definition
of $y_0$ so that $\langle y_0,v_i\rangle\ge C_2 A/\epsilon$
on the first group. This was the same order of norm as before.
Since $\|y-y_0\|\le C_1 A n^{3/2}=o(A/\epsilon)$ and
$\|v_i\|\le1$, we still have
$\langle y,w_i\rangle\ge 8A$ in the first group for all
large $n$. Therefore $y\perp w_h$,
$\|y\|\le C A\sqrt n/\epsilon$, and all the required remote
coordinates have absolute projection at least $8A$.

Use balls of radius $1/2$ around $y+3Aw_h$ and $y-3Aw_h$ in
this Gaussian span. The earlier raw coordinates for $D$ keep
the same sign on both balls even after addition of any allowed
memory. The raw coordinate for $h$ forces opposite signs
on the two balls. If $\tau_0$ is needed for the source parity,
fix it at $+1$ on both balls, accounting also for $0\in D$
when present. The span has dimension at most $n$, hence both
balls have probability at least
\[
 \exp\{-C(n\log n+A^2 n/\epsilon^2)\}
                   \ge \exp(-C n^{15/2})
\]
by integrating the normal density on an inscribed cube.
The factor for the initial sign and division by at most $2^m$
possible source words can be absorbed in this bound.
Pick such words $U^+,U^-$ and set
\[
    f=\tfrac12\left(
       \frac{\ind_{\{U=U^+\}}}{\mu(U^+)}
       -\frac{\ind_{\{U=U^-\}}}{\mu(U^-)}\right).
\]
This proves \eqref{eq:cav-tangent-pair}.

\subsection{Correcting a typical field on the terminal hyperplane}

Now generate the target signs $\tau_{i+1}$, $i\in\mathcal J$,
with a standard Gaussian $g$ on the span $\mathcal H$ of the
$u_i$, using $Z_i=\langle g,u_i\rangle$. These have the required
joint law. The initial sign, when needed, is independent.
The random memory vector of values $F_i=R_i\tau$,
$i\in\mathcal J$, is represented on $\mathcal H$ by a vector
$v_F$ such that $\langle v_F,u_i\rangle=F_i$.
The projection inequality gives
\[
 \Expct\|v_F\|^2
   =\Expct[F^{\mathsf T} C_{\mathcal J,\mathcal J}^{-1}F]
   \le m .
\]
Recall that this covariance is positive definite at every
finite time. Write $z=g+v_F$, with
$\langle z,u_i\rangle=V_i$.

On the \emph{source} sign space let
$E=\bigcup_{i\in N}\{U_i\ne U_h\}$, so that
$\mu(E)\le n\epsilon$. Define the following random vector in
$L^2(\mu)$ using the target Gaussian $g$ as coefficients,
\[
    g_*=-g\ind_E+
      \frac{\langle g\ind_E,u_h\rangle}{\mu(E^c)}
                    u_h\ind_{E^c}.
\]
It is orthogonal to $u_h$, has norm at most $2\|g\|$, and
\[
       \langle g_*,u_i-u_h\rangle=-\langle g,u_i-u_h\rangle
                                    \quad(i\in N).
\]
For each $i\in D$, $\langle g_*,u_i\rangle$ is a centered
Gaussian with standard deviation at most $2\sqrt{\mu(E)}$.
Indeed it is the inner product of $g$ with the projection onto
$\mathcal H$ of a function supported on $E$ and bounded by two.
Using the second estimate of \eqref{eq:cav-tangent-small},
\[
  \Prob\big(|V_i|\le2|\langle g_*,u_i\rangle|
                      \text{ for some }i\in D\big)
        \le C n\sqrt{\mu(E)}\le C\sqrt{\epsilon_0}.
\]

We also need a small correction for the memory differences.
For each $i\in N$ use a vector $f_i$ satisfying
\[
 \begin{gathered}
 \langle f_i,u_h\rangle=0,\quad
 \langle f_i,u_i\rangle=2\sqrt{p_i},\quad
 \langle f_i,u_l\rangle\ge0\ (l\in\mathcal J),\\
 \|f_i\|_2\le2,\quad \|f_i\|_1\le 2\sqrt{p_i}.
 \end{gathered}
\]
To obtain it couple the laws of $U$ given $U_i=-1$ and
$U_i=+1$ in increasing order by association, as in the
drift-product lemma. Restrict to pairs whose lower endpoint
has $U_h=1$. Both $h$ coordinates are then one, and the
restricted mass is $p_i$ by spin reversal. Each marginal is
dominated by twice the free law. Subtract the density of the
lower marginal from that of the upper marginal and divide
by $\sqrt{p_i}$. The stated norms follow since the densities
of the restricted marginals have disjoint support, integrals
$p_i$, and are individually bounded by two.
The finite-horizon covariance is positive definite, so $p_i>0$.

Put
\[
    b_*=\sum_{i\in N}
           \left(\frac{|F_i-F_h|}{2\sqrt{p_i}}+n^{-2}\right)f_i .
\]
By the rare-event bound,
\[
 \Expct\|b_*\|_1
    \le C n\epsilon\sqrt{\log(2/\epsilon)}
                     +2n^{-1}\sqrt{\epsilon}=o(1/n).
\]
Also $\|b_*\|_2\le C n(1+\|v_F\|)$, since
$|F_i-F_h|\le 2\sqrt{p_i}\|v_F\|$.

We may now fix one realization of the target sign history and
its Gaussian input such that
\begin{align*}
 &V_h>1/10,\quad
   \min_{i\in\mathcal J}|V_i|\ge c_2/n,\quad
   \|g\|+\|v_F\|\le C_3\sqrt n,\\
 &|\langle g_*,u_i\rangle|<|V_i|/2\quad(i\in D),\qquad
                         \|b_*\|_1\le c_2/(4n).
\end{align*}
Indeed symmetry and the density bound $\phi(0)$ give probability
at least $0.45$ for the first event. A union bound with the same
density bound handles the minimum for small $c_2>0$. Use the
second moments for large $C_3$ and the estimates above for
sufficiently small fixed $\epsilon_0$ and large $n$. The union
of the discarded events then has probability strictly below
$0.45$. This choice does not impose a lower bound on
the probability of any single target history.
All $V_i$, $i\in N$, are positive since
$|V_i-V_h|\le2\sqrt{\epsilon}\|z\|=o(1)$.

Project the vector
\[
                   z-V_h f +g_*+b_*
\]
onto $\mathcal H$ and call the result $y_*$. It is orthogonal
to $u_h$ by construction. For $i\in D$ the term involving $f$
vanishes, so the sign of $\langle y_*,u_i\rangle$ is that of
$V_i$ with margin at least $c_2/(4n)$. For $i\in N$ the
Gaussian difference has been canceled, and
\begin{align*}
 \langle y_*,u_i\rangle
   &=V_h(1-\langle f,u_i\rangle)
                      +(F_i-F_h)+\langle b_*,u_i\rangle\\
   &\ge 2n^{-2}\sqrt{p_i}.
\end{align*}
Here $V_h>0$ and $\|f\|_1=1$ are essential to the first
term's sign. Each memory deficit is covered by its own
summand, and the others have nonnegative effects.
The norm bound in \eqref{eq:cav-tangent-pair} gives
$L_*:=1+\|y_*\|\le\exp(C n^{15/2})$.

\subsection{Volume of the face and the initial bias}

\begin{proof}[Proof of Theorem~\ref{th:cav-tangent}]
Consider the ball around $y_*/L_*$ of radius
$c_3 n^{-2}/L_*$ in $\mathcal H\cap u_h^\perp$ for a small
absolute $c_3>0$. It keeps all the required earlier signs,
since on this subspace the functional $u_i$ has norm
$\sqrt{1-(1-2p_i)^2}\le 2\sqrt{p_i}$ for $i\in N$, and
norm at most one for $i\in D$.
Keep the already chosen initial sign, if needed.
Translate the ball by $-v_F$. It now lies on the hyperplane
$\langle g+v_F,u_h\rangle=0$. Every Gaussian input on the
translated ball gives exactly the chosen earlier signs by
strict triangularity, hence has the specified memory $v_F$.

The direct derivative $\rho_{h+1}$ is twice the integral of
the Gaussian density over all such last faces, averaged over
the initial sign if used. Indeed the last additive field does
not affect earlier signs, and the normal $u_h$ has norm one.
Equivalently one may differentiate the finite sum of sign-cell
integrals on this last coordinate. The single ball contributes
a lower bound on $\rho_{h+1}$, including an initial sign factor
of at least $1/2$. Its original Gaussian coordinates have norm
at most $2+C_3\sqrt n$. Its $(m-1)$-dimensional volume is at
least $(c_3 n^{-2}/(L_*\sqrt m))^{m-1}$ by an inscribed cube.
Therefore
\[
       -\log\rho_{h+1}\le C n(\log n+\log L_*)\le C n^{17/2}.
\]
The finitely many smaller horizons have positive direct responses.
Summing gives $\ell_T\le C(T+1)^{19/2}$. With $b=d-1$, take
$T=\lfloor c_4(\log b)^{2/19}\rfloor$ for sufficiently small
fixed $c_4>0$. Then $\ell_T\le 10^{-4}\log b$, and
Theorem~\ref{th:cav-response-window} gives
$\varepsilon_c(d)\le b^{-T/2}$. This proves
\eqref{eq:cav-tangent-threshold}.
\end{proof}

\section{Separating only the opposite signs in a typical history}
\label{sec:colour-separation}
We now give a shorter quantitative argument. It does not need
a persistence estimate for the entire history or a lower bound
on every innovation variance. The main point is to charge for
separating coordinates only when the observed signs differ.
We also control how many such coordinates can be close to one vertex.

\begin{theorem}\label{th:colour}
With absolute positive constants the fair Gaussian recursion satisfies
\[
      -\log\rho_{h+1}\le C(h+2)^{11/2},\qquad
                  \ell_T\le C(T+1)^{13/2}.
\]
Consequently for every sufficiently large odd $d$,
\begin{equation}\label{eq:colour-bound}
        0\le \varepsilon_c(d)
               \le\exp\{-c(\log d)^{1+2/13}\}.
\end{equation}
\end{theorem}

Write $n=h+2$, $J=\{0\le i\le h:i\equiv h\bmod2\}$,
$m=|J|$, and $X_i=\tau_{i+1}=\operatorname{sign}V_i$ for
$i\in J$. The distance on $J$ is $p_{ij}=\Prob(\tau_i\ne\tau_j)$,
the mismatch probability \emph{before} the update. In particular
the raw Gaussian field differences have variance $4p_{ij}$.
The rare-event projection bound gives
\[
        \Expct[(F_i-F_j)^2]\le C p_{ij}^2\log(2/p_{ij}),
            \qquad F_i=R_i\tau .
\]
We use the uniform density bound for $V_i$ and
$p_{i+1,j+1}\le C\sqrt{p_{ij}}$ from
\eqref{eq:cav-tangent-small}--\eqref{eq:cav-tangent-forward}.
The deterministic bound $|F_i|\le A=C n^{1/4}$, $A\ge1$,
is the energy and row-sum bound from
Lemma~\ref{lem:cav-response-metrics}.

\subsection{Mixed neighborhoods}
For $r>0$ put $B(i,r)=\{j\in J:p_{ij}\le r\}$. A set is mixed
if it contains two different $X$ signs.
\begin{lemma}\label{lem:mixed-balls}
For every $K\ge2$,
\[
 \Prob\big(\exists i\in J:\ |B(i,r)|\ge K,\ B(i,r)\text{ mixed}\big)
                         \le C n\sqrt r\,K^{-3/5}.
\]
In particular, for any fixed $\delta>0$ there is $C_\delta$
such that, with probability at least $1-\delta$, simultaneously
for all $i\in J$,
\begin{equation}\label{eq:typical-separation}
            \sum_{j\in J:X_i\ne X_j}1/p_{ij}\le C_\delta n^2 .
\end{equation}
\end{lemma}

\begin{proof}
For any deterministic ball of radius $r$ with $l$ members
its probability of being mixed is at most
$C l^{1/3}\sqrt r$. It suffices to check $r\le1/2,l\ge2$.
Compare each member with the center $i$. With
$u=l^{1/3}\sqrt r$ the center has $|V_i|\le2u$ with
probability at most $C u$. A memory difference larger than
$u$ at any member costs at most
$C l r^2\log(2/r)/u^2\le C l^{1/3}\sqrt r$.
For a Gaussian difference we must also control the small
center field. On the complement of the previous events a
different sign requires
$|Z_j-Z_i|\ge |V_i|/2$. For
$2^a u\le |V_i|<2^{a+1}u$, $a\ge1$, the joint
bound \eqref{eq:cav-tangent-small} costs
$C 2^a u \exp(-c4^a l^{2/3})$ for each member.
Summing in $a$ and over $l$ members proves the estimate.
This argument does not assume independence of the memory and
the Gaussian differences.

Let $E(K,r)$ denote the event in the lemma. Deterministically
select a maximal disjoint family of radius-$r$ balls of size
at least $K$. There are at most $n/K$ of them. Every other
candidate ball intersects one of them and is contained in the
concentric ball of radius $3r$ there. If such an enlarged ball
is mixed and has more than $K^{6/5}$ members, the event
$E(K^{6/5},3r)$ holds. On smaller enlarged balls use the
preceding bound, obtaining
\[
  \Prob(E(K,r))\le C n\sqrt r\,K^{-3/5}
                         +\Prob(E(K^{6/5},3r)).
\]
Iterate until the size threshold exceeds $n$. The sum
$\sum_{a\ge0}3^{a/2}K^{-(3/5)(6/5)^a}$ is bounded by an
absolute constant times $K^{-3/5}$ since $K\ge2$.
This proves the first assertion.

Take $r_0=\zeta/n^2$ with $\zeta>0$ small. The event that any
opposite pair has distance at most $r_0$ costs at most
$C\sqrt\zeta$ by the lemma with $K=2$. At
$r_a=2^a r_0$, $a\ge1$, exclude $E(2\cdot 2^{9a/10},r_a)$.
These probabilities sum to $O(\sqrt\zeta)$ as
$(9/10)(3/5)>1/2$. On the good event the sum in
\eqref{eq:typical-separation} is at most
$\sum_{a\ge1}2\cdot2^{9a/10}/r_{a-1}\le C/r_0$
at every center. Choose $\zeta$ in terms of $\delta$.
\end{proof}

\subsection{Ordered differences of source words}
Work on the finite probability space of the source vector
$U=(\tau_i)_{i\in J}$ with law $\mu$. Its coordinate functions
$u_i=U_i$ have Gram matrix $C_{J,J}$. Write
$\mathcal H=\operatorname{span}\{u_i:i\in J\}$ in $L^2(\mu)$.
The following test separates a single coordinate from a
specified set while keeping every other change in the same direction.

\begin{lemma}\label{lem:one-colour-separation}
For $j\in J$ and $D\subset J\setminus\{j\}$ there is a vector
$f$ in $L^2(\mu)$ such that
\[
    \langle f,u_j\rangle=1,\quad
    \langle f,u_i\rangle=0\ (i\in D),\quad
    0\le\langle f,u_l\rangle\le1\ (l\in J),
\]
\[
    \log(1+\|f\|_2)\le
     C\left[n\log n + A^2
            \left(n+\sum_{i\in D}1/p_{ij}\right)^2\right].
\]
\end{lemma}

\begin{proof}
First suppose $j>0$. Generate the source signs with their own
preceding Gaussian fields $Z_{l-1}$, $l\in J$, $l>0$, represented
by unit vectors $w_l$. The inner products between these vectors
are nonnegative. For $i\in D$, $i>0$, the length of the projection of
$w_i$ on $w_j^\perp$ is
$2\sqrt{p_{i-1,j-1}(1-p_{i-1,j-1})}\ge c p_{ij}$ by the
forward estimate. Write $a_i$ for the unit projected direction.
Choose signs $s_i$ maximizing the squared norm of
$y=\sum_{i\in D,\ i>0} s_i(MA/p_{ij})a_i$ with $Mc\ge 10$.
Reversing one sign gives
$s_i\langle y,a_i\rangle\ge MA/p_{ij}$, hence
$|\langle y,w_i\rangle|\ge10A$ on those coordinates.
When the sum is empty put $y=0$.

Consider the two inputs $y+z\pm3A w_j$ with the
\emph{same} vector $z$ of norm less than $1/2$, and the
same initial sign when needed. The signs of $U_i$ on $D$
are identical in both experiments even after adding memory,
whereas $U_j$ is forced to the indicated sign. All the raw
coordinates in the plus experiment dominate their counterparts
in the minus experiment. Triangularity and nonnegative response
therefore order the two complete source words. To retain this
order when selecting words of sufficient probability, first
take $z$ uniform in the indicated ball. One joint pair of words
occurs on a set of at least $2^{-2m}$ of its volume. The two
translations of this same set each have standard Gaussian
probability at least
\[
     \exp\{-C(n\log n + A^2+\|y\|^2)\},
\]
by the pointwise density bound and an inscribed cube. This also
absorbs the cost of the initial sign. Each selected word
separately thus has at least this much $\mu$-mass.

When $j=0$ vary only the initial sign. Choose a vector $y$
in the preceding Gaussian span forcing all other raw fields
to have absolute value at least $10A$, by the same sign
maximization using the unprojected unit vectors with weights
$10A$. Its norm is at most $10An$. The radius-$1/2$ ball
about $y$ forces identical other signs in both experiments.
This includes the vacuous zero-dimensional case.

In either case take the half difference of the normalized
indicators of the selected plus and minus words. This proves
all assertions, by the ordering, the prescribed equalities,
and the triangle inequality for $\|y\|$.
\end{proof}

\subsection{A point in the last face}
\begin{proof}[Proof of Theorem~\ref{th:colour}]
As in Section~\ref{sec:cav-tangent}, a realized target
history has a memory representative $v_F\in\mathcal H$ with
$\Expct\|v_F\|^2\le m$. Fix a target realization with $X_h=1$,
$\|v_F\|\le4\sqrt n$, and \eqref{eq:typical-separation}
for $\delta=1/8$. Such a realization exists by symmetry
and Markov's inequality. Write
$J_\pm=\{i\in J:X_i=\pm1\}$. For $i\in J_+\setminus\{h\}$
take the one-sided vector $f_i$ of Section~\ref{sec:cav-tangent},
orthogonal to $u_h$, of norm at most two, with nonnegative
projections and $\langle f_i,u_i\rangle=2\sqrt{p_{ih}}$.
For each $j\in J_-$ take $g_j$ from
Lemma~\ref{lem:one-colour-separation} with $D=J_+$.
Project onto $\mathcal H$ the vector
\[
       y=\sum_{i\in J_+\setminus\{h\}} f_i
                              -(2n+2)\sum_{j\in J_-}g_j .
\]
It is orthogonal to $u_h$. On each earlier positive coordinate
the inner product is at least $2\sqrt{p_{ih}}$. On a negative
coordinate the positive sum contributes at most $2n$, and the
second sum contributes at most $-2n-2$. In particular there
is no requirement to separate two extremely close coordinates
that are both positive. The norm of the projection is at most
$L=1+\|y\|_2$ with
\[
            \log L\le C[n\log n + A^2 n^4]\le C n^{9/2}.
\]
Scale the projection by $1/L$ and take a ball of radius
$1/(2L)$ in $\mathcal H\cap u_h^\perp$ about it.
On that subspace the functional $u_i$ has norm
$\le 2\sqrt{p_{ih}}$, so the earlier signs remain strict.
Translate by $-v_F$ and keep the chosen initial sign if applicable.
As the previous signs then agree by chronological evaluation,
this is part of the last zero-field face. Its Gaussian integral
bounds the direct response from below just as in the final
paragraph of Section~\ref{sec:cav-tangent}. We obtain
\[
     -\log\rho_{h+1}
        \le C n(\log n+\log L)\le C n^{11/2}.
\]
Summing and applying Theorem~\ref{th:cav-response-window}
at a sufficiently small fixed multiple of $(\log b)^{2/13}$
proves the theorem.
\end{proof}

\section{Balancing a pivot against the remote history}
\label{sec:cav-balanced-pivots}

\begin{theorem}\label{th:cav-balanced-pivots}
The fair recursion satisfies
\[
        -\log\rho_{h+1}\le C(h+2)^5,\qquad
                   \ell_T\le C(T+1)^6 .
\]
In particular, for all sufficiently large odd $d$,
\[
    0\le \varepsilon_c(d)\le
                      \exp\{-c(\log d)^{7/6}\}.
\]
\end{theorem}

We keep the notation of Section~\ref{sec:colour-separation}. The
point of the refinement is that a large common memory can be subtracted
before forcing the last two signs of a pair of experiments. The
remaining memory contributed by a sufficiently close cluster of
source coordinates is uniformly bounded, even when that cluster has
many members.

\subsection{A refined mixed-ball estimate}
For the event $E(K,r)$ in Lemma~\ref{lem:mixed-balls}, for $K\ge2$,
$0<r\le1/2$, we have
\begin{equation}\label{eq:cav-balanced-ball}
 \Prob(E(K,r))\le C n\left[
 \frac{\sqrt{r\log(K+1)}}{K}
     + \frac{r^{2/3}\log^{1/3}(2/r)}{K^{2/3}}\right] .
\end{equation}
Indeed, for a ball with $l$ members use the proof of that lemma with
\[
 u=C_1\sqrt{r\log(l+1)}+
                  (l r^2\log(2/r))^{1/3}.
\]
The memory error bound $C l r^2\log(2/r)/u^2$ is at most $C u$,
and the dyadic Gaussian tail sum after the union over $l$ members
is also at most $C u$ by the choice of a large $C_1$.
For larger radii use the trivial bound one. Select the same maximal
family of disjoint balls as there. For each of at most $n/K$
enlarged balls with at most $4K$ members, apply the new estimate.
Larger mixed balls imply $E(4K,3r)$. Iterate this recursion.
The first term sums by $\sqrt3/4<1$, including a harmless factor
$O(\sqrt{1+a})$ after $a$ steps. The second sums by
$(3/4)^{2/3}<1$. One may stop when the radius first exceeds $1/2$,
using $1\le n/(4^aK)$ if the corresponding event is possible.
This proves~\eqref{eq:cav-balanced-ball}.

Set $r_a=\zeta 2^a/n^2$ for integers $a\ge0$, with a sufficiently
small fixed $\zeta>0$. With probability at least $7/8$ for large $n$
there is no mixed pair of distance at most $r_0$, and for every
$a\ge1$ with $2^a\le C_2 n^{5/4}$, every mixed ball of radius $r_a$
has at most $2\cdot 2^{13a/20}$ members. Here $C_2$ may be any
fixed constant, chosen after $\zeta$. Indeed the first terms of
\eqref{eq:cav-balanced-ball} sum to $O(\sqrt\zeta)$, and the second
terms sum to
\[
 O_{\zeta,C_2}\left(n^{-1/3}(\log n)^{1/3}
                          (n^{5/4})^{7/30}\right)=o(1).
\]
Call a target history with these properties good.

\subsection{A weighted construction in the preceding sign space}

Fix a good history and a negative index $j>0$, and put $D=J_+$.
Use unit sign functions $w_l=\tau_{l-1}$, $l\in J$, $l>0$, in their
own probability space, and write $z_l=p_{l-1,j-1}$, $p_l=p_{lj}$
for $l\ne j$. Thus $z_l\ge c p_l^2$. Of the indices $l\in D$ with
$l>0$ put in $S$ those with $p_l\le n^{-5/4}$, assigning
\[
 R_l^*=M 2^{33a/50}\qquad
                          (r_{a-1}<p_l\le r_a),
\]
where $M$ is an absolute constant to be fixed. The good-history
conditions with $C_2\ge 2/\zeta$ imply
\begin{equation}\label{eq:cav-balanced-cost}
 \begin{gathered}
 \sum_{l\in S}\frac1{R_l^*}\le C/M,\quad
 \sum_{l\in S}R_l^*\le C_M n^{393/400},\\
 \sum_{l\in S}\frac{(R_l^*)^2}{z_l}\le C_M n^4,\quad
 A\sum_{\substack{l\in D\setminus S\\l>0}}\frac1{\sqrt{z_l}}\le C n^2.
 \end{gathered}
\end{equation}
For the first three sums use $13/20<33/50$,
$(13/20+33/50)(3/4)=393/400$ and
$13/20+2(33/50)<2$, respectively. For the last sum use
$\sqrt{z_l}\ge c p_l$. The levels with
$n^{-5/4}<p_l\le n^{-3/4}$ contribute at most
$C n^{9/4}(n^{3/4})^{-7/20}\le C n^2$, and the remaining levels
contribute at most $C n^{1/4}n\,n^{3/4}=C n^2$.

Let $\eta>0$ be a sufficiently small absolute constant. We produce
a vector $y\perp w_j$ of norm $O_M(n^2)$ in the Gaussian span with
\begin{align*}
 \langle y,w_l\rangle&\ge 2R_l^* &&(l\in S),\\
 \langle y,w_l\rangle&\ge 10 A
       &&(l>0,\ l\ne j,\ \text{and either }l\in D\setminus S
                                             \text{ or } z_l\ge\eta).
\end{align*}
For the first line let
\[
 H=\max_{l\in S}\frac{R_l^*}{z_l}\ind_{\{w_l\ne w_j\}},
 \qquad b_*=\Expct H,\qquad y_0=(b_*-H)w_j,
\]
with empty maximum zero. Then $b_*\le\sum_{l\in S}R_l^*$,
$\|y_0\|_2^2\le\sum_{l\in S}(R_l^*)^2/z_l$,
$\langle y_0,w_j\rangle=0$, and
\[
 \langle y_0,w_l\rangle=
       2\Expct[H;\,w_l\ne w_j]-2 b_*z_l .
\]
For every $l>0$ distinct from $j$ the ordered coupling in
Section~\ref{sec:cav-tangent} furnishes a vector $f_l$ orthogonal
to $w_j$, of norm at most two, with nonnegative inner products on
all coordinates and $\langle f_l,w_l\rangle=2\sqrt{z_l}$.
Add $\sum_l b_*\sqrt{z_l} f_l$ to $y_0$, at cost $O(n b_*)$ in
norm. This cancels all the possible deficits. Then add
$5A f_l/\sqrt{z_l}$ for each index of the second line.
The cost on $D\setminus S$ is bounded in
\eqref{eq:cav-balanced-cost}; the cost on $z_l\ge\eta$ is
$O_\eta(n A)$. Projection onto the span preserves all tests.

\subsection{Moving the center and varying the scale}

Call the indices $l>0$ with $l\ne j$ and $z_l\ge\eta$ remote.
Call all other indices $l>0$, including $j$, local.
For local indices $l,k$, the forward bound gives
$p_{lk}\le p_{lj}+p_{kj}\le 2C\sqrt{\eta}$. Choose $\eta>0$
sufficiently small in terms of this absolute $C$ so that
$\Expct\tau_l\tau_k\ge1/2$ throughout the local set. Consequently
\[
      \sum_{k\ {\mathrm{local}}} R_{l-1,k}\le \sqrt2
\]
for every relevant $l$, by nonnegativity of the rows, nonnegative
correlations, and $RCR^{\mathsf T}\preceq C$.

Use preceding Gaussian inputs
\[
              s y+t w_j+\xi,\qquad 1\le s\le2,\qquad
         |t|\le 2 A,\qquad \|\xi\|<1/2 ,
\]
fixing the initial sign if applicable. All remote source signs are
$+1$ under these inputs. For each $l>0$ let $B_l$ be the contribution
to $F_{l-1}$ from the remote indices and the fixed initial sign.
This is deterministic, $|B_l|\le A$, and the remaining memory has
absolute value at most $\sqrt2$. Take
$t=-B_j\pm4$. For sufficiently large $n$ we can and do take
$A=C_0 n^{1/4}\ge4$, so both choices are allowed. The two
experiments force opposite source signs at $j$, and all indices
in $D\setminus S$ agree, including index zero if present.

For each $l\in S$ avoid the set of $s\in[1,2]$ for which
\[
   \left|s\langle y,w_l\rangle
                -B_j\langle w_j,w_l\rangle+B_l\right|\le 8 .
\]
Its length is at most $8/R_l^*$. By the first bound of
\eqref{eq:cav-balanced-cost}, one common $s$ avoids all of them
for sufficiently large fixed $M$. Therefore the source signs agree
also on $S$, uniformly for both choices of $t$ and all the allowed
offsets. With the same offset $\xi$ the raw fields in the plus
experiment dominate those in the minus experiment. Triangularity
and positivity of the memory order the full source signs.

The selection of a joint pair of words and conversion to a vector
$g_j$ in Lemma~\ref{lem:one-colour-separation} now give
\[
 \log(1+\|g_j\|_2)\le C(n\log n+n^4)\le C' n^4 .
\]
That lemma already gives this bound for $j=0$. All its sign and
equality conclusions hold unchanged.

\begin{proof}[Proof of Theorem~\ref{th:cav-balanced-pivots}]
Use a good target history with $X_h=1$ and
$\|v_F\|\le4\sqrt n$, which exists by the same probability bounds
as in Theorem~\ref{th:colour}. The new $g_j$ replace the expensive
vectors of its final construction. Thus $\log L\le C n^4$, and
the volume of its translated ball gives
$-\log\rho_{h+1}\le C n^5$. Sum this inequality and apply
Theorem~\ref{th:cav-response-window} at a sufficiently small fixed
multiple of $(\log b)^{1/6}$.
\end{proof}

\section{A finite-degree Gaussian comparison on the longer window}
\label{sec:cav-finite-surrogate}

For the fair free tree let $X_i=\sigma_o(i)$ and
$p^b_{il}=\Prob(X_i\ne X_l)$, with $C^b_{il}=1-2p^b_{il}$.
Keep the actual finite-degree functions
$F_i^b(w)=\sqrt b\,\Expct Y_i(w)$ of the prescribed parent
word. For a word $w=(w_0,\ldots,w_{j-1})$ use the face weight
\begin{equation}\label{eq:cav-finite-face}
 \begin{gathered}
 D^b_j(w)=\phi(F^b_{j-1}(w))\,
 \Prob\left\{w_{i+1}(Z_i+F_i^b(w))>0\ (0\le i<j-1)
           \,\middle|\, Z_{j-1}=-F^b_{j-1}(w)\right\},
       \\ Z\sim\mathcal{N}(0,C^b_{<j,<j}).
 \end{gathered}
\end{equation}
As in Section~\ref{sec:product}, the initial sign probability
and the factor two from the sign jump have already been combined.
Write $\rho_j^b=\sum_w D_j^b(w)$.

\begin{theorem}\label{th:cav-finite-surrogate}
There is an absolute $c_0>0$ such that, for all sufficiently large
even $b$ and $T=\lfloor c_0(\log b)^{1/5}\rfloor$, simultaneously
\[
   \min_{0\le i<l\le T}p^b_{il}\ge b^{-1/1000},\qquad
   b^{-1/20000}\le \max_w D_j^b(w)
          \le \rho_j^b\le \sqrt{2/\pi}\qquad (1\le j\le T).
\]
\end{theorem}

The inputs in \eqref{eq:cav-finite-face} are computed from the
actual fair tree. We do not propagate an approximation to a fixed
infinite sequence over this longer interval. At each step we need
a comparison of the fair tree with the Gaussian law made from
its own preceding data. The comparison errors are therefore
additive within one step. The pair separation needed for the
next step loses only the square root of the preceding separation.

\subsection{The single-step data and an approximate memory vector}

Fix $h$ with $h+1\le T$, put $n=h+2$, and assume
\[
   m_h:=\min_{0\le i<l\le h}p^b_{il}\ge b^{-1/1000},
              \qquad m_0=1/2 .
\]
Harris association ensures $p^b_{il}\le1/2$, and each finite $C^b$
is positive definite by the sphere assignment in
Section~\ref{sec:cav-response-window}. Use the comparison law
\[\begin{gathered}
 \widehat\tau_0\ \text{fair and independent of }Z,\\
 V_i=Z_i+F_i^b(\widehat\tau),\quad
 \widehat\tau_{i+1}=\operatorname{sign}V_i,\quad
 Z\sim\mathcal{N}(0,C^b_{\le h,\le h}),\quad 0\le i\le h .
\end{gathered}\]
Write $\widehat R_{ik}$ for the derivative of
$\Expct\widehat\tau_i$ in the additive input at $k$, with the
finite data fixed. The entries are nonnegative by monotonicity of
the prescribed-drive half-tree, and vanish when $k\ge i$ or $k,i$
have the same parity. The two parity histories are independent,
both for the tree and for this comparison law. Indeed the free
tree uses disjoint parity classes of initial labels, and each
$F_i^b$ depends only on drive bits of parity opposite to $i$.
The Gaussian blocks are independent because the cross-parity
covariances vanish. The one-dimensional conditioning argument of
Section~\ref{sec:product} gives
$\widehat R_{j,j-1}=\rho_j^b\le\sqrt{2/\pi}$ for $j\le h+1$.

The single-face estimates \eqref{eq:path-compare} and
\eqref{eq:response-compare}, with $m=b^{-1/1000}$, imply
\begin{align}
 d_{\mathrm{TV}}\big(\mathcal L(X_{\le h+1}),
                   \mathcal L(\widehat\tau_{\le h+1})\big)
           &\le b^{-0.12}, \notag\\
 \sup_{i\le h,\;w}|F_i^b(w)-\widehat R_i w|
           &\le b^{-0.12}.
                \label{eq:cav-finite-data}
\end{align}
Indeed their errors, including the sum over words for total
variation, are bounded by
$C2^{T+1}(T+1)^7b^{1/1000-1/8}=o(b^{-0.12})$.
Those local proofs use only the displayed preceding separation,
the bounded extreme-drive perturbation, and elementary time
bounds $T\le\sqrt b/24$ and $T^4/b=o(1)$.
The constant $c_0$ can be taken below one. These comparisons
involve no replacement of the actual $C^b,F^b$ by limiting data.

In this paragraph restrict matrices to indices $0,\ldots,h$ and
write $C=C^b_{\le h,\le h}$,
$\widehat C=\Expct\widehat\tau_{\le h}\widehat\tau_{\le h}^{\mathsf T}$.
By the Gaussian score identity and projection,
\[
 \Expct \widehat\tau_{\le h} Z^{\mathsf T}=\widehat R C,\qquad
 \widehat R C\widehat R^{\mathsf T}\preceq\widehat C
                   \preceq C+2 n b^{-0.12}I.
\]
At first every row sum of $\widehat R$ is at most $3T+1$ by
\eqref{eq:cav-finite-data} and the extreme-drive bound.
Consequently
\begin{equation}\label{eq:cav-finite-projection}
 \Expct[(\widehat R\widehat\tau)
              (\widehat R\widehat\tau)^{\mathsf T}]
 =\widehat R\widehat C\widehat R^{\mathsf T}
              \preceq C+b^{-0.10}I .
\end{equation}
For a sharper row bound, partition the free sign lists using
$\sum_{i\le h-2}(p^b_{i,i+2})^2\le13$ from
Section~\ref{sec:cavity-upper}. As in
Lemma~\ref{lem:cav-response-metrics}, there are $O(\sqrt n)$
blocks of correlations at least $1/2$ within each, and
$\widehat R_i C\widehat R_i^{\mathsf T}\le1$. This gives
$\sum_l\widehat R_{il}\le C_1n^{1/4}$, and hence
$|F_i^b(w)|\le A=C_2 n^{1/4}$ for a fixed sufficiently large $C_2$.

Let $J=\{0\le i\le h:i\equiv h\bmod2\}$. In the source probability
space use the actual free signs $u_i=X_i$ for $i\in J$,
and $\mathcal H=\operatorname{span}\{u_i:i\in J\}$.
Enlarge this space orthogonally by unit vectors $e_i$, $i\in J$,
and use $\widetilde u_i=u_i+b^{-0.05}e_i$.
The minimum norm vector $\widetilde v$ representing
$(\widehat R_i\widehat\tau)_{i\in J}$ on these enlarged vectors
has $\Expct\|\widetilde v\|^2\le |J|$ by
\eqref{eq:cav-finite-projection}, taking the trace against the
inverse enlarged Gram matrix. Its projection $v$ on $\mathcal H$
therefore satisfies, outside an event of probability at most $1/16$,
\begin{equation}\label{eq:cav-finite-memory}
 \|v\|\le4\sqrt n,\qquad
 \max_{i\in J}|\langle v,u_i\rangle-F_i^b(\widehat\tau)|
 \le4\sqrt n\, b^{-0.05}+b^{-0.12}\le b^{-0.045}.
\end{equation}
This approximation avoids any lower bound on the smallest
eigenvalue of $C$.

\subsection{Obtaining the signed tangent vector from the actual tree}

For $i,l\le h$, $i\ne l$, put $p=p^b_{il}$.
The rare-event projection argument applied to
$\widehat\tau_i-\widehat\tau_l$ gives
\[
 \|\widehat R_i-\widehat R_l\|_C
           \le C_3 p\sqrt{\log(2/p)}.
\]
Indeed the comparison mismatch is at most $p+b^{-0.12}\le2p$,
and the projection is onto the Gaussian space of covariance $C$.
The entry errors in $\widehat C$, the row sums and
\eqref{eq:cav-finite-data} then give
\begin{equation}\label{eq:cav-finite-rare}
  \Expct|F_i^b(\widehat\tau)-F_l^b(\widehat\tau)|^2
                         \le C_4p^2\log(2/p).
\end{equation}
Here the additional squared-norm error is $O(n^{1/2}b^{-0.12})$,
which is $o(p^2)$. The joint small-interval estimate
\eqref{eq:cav-tangent-small} holds for these $V_i$ because
it only uses nonnegative correlations and coordinatewise
monotonicity of the memory functions. Repeating the proof of
\eqref{eq:cav-tangent-forward} and then using total variation gives
\begin{equation}\label{eq:cav-finite-forward}
     p^b_{i+1,l+1}\le C_5\sqrt{p^b_{il}}\qquad(i,l\le h).
\end{equation}

Apply the mixed-ball construction of
Section~\ref{sec:cav-balanced-pivots} to the deterministic metric
$p^b_{il}$ on $J$ and random target colors
$X_i^*=\widehat\tau_{i+1}$. Its proof needs only the joint
small-interval estimate, \eqref{eq:cav-finite-rare}, and
$\Expct(Z_i-Z_l)^2=4p^b_{il}$.
For large $n$ we can fix a good target history with $X_h^*=1$
and \eqref{eq:cav-finite-memory}, by symmetry and the quoted
probabilities. The ordered one-sided vectors for the coordinates
$u_i$ exist directly by Harris association and spin reversal of
the fair free tree.

We verify explicitly why the balanced pivots are also available
in this same source space. Use the preceding sign vectors
$w_l=X_{l-1}$ of the actual tree, $l\in J$, $l>0$.
All the distance bounds of the construction hold by
\eqref{eq:cav-finite-forward}. Its ordered vectors on the preceding
space exist by the same association. Thus for each negative index
$j>0$ its vector $y$ with the two sets of prescribed margins has
norm at most $C n^2$. Generate the two source experiments first
under the Gaussian comparison, with inputs
$s y+t w_j+\xi$ in the preceding span and a fixed initial sign
if needed. The forced remote signs, including the bound $10A$
on their raw margins, use only $|F_{l-1}^b|\le A$.
For their deterministic contributions $B_l$ use the linear rows
$\widehat R_{l-1}$ and these fixed signs as well as the fixed
initial sign. The local part of each such row is at most $\sqrt2$
by $\widehat R_{l-1}C\widehat R_{l-1}^{\mathsf T}\le1$ and the
local pair correlations. The discrepancy from the actual
$F_{l-1}^b$ is at most $b^{-0.12}$. It follows that
$t=-B_j\pm4$ and the same exclusion of intervals using the
constant $8$ work unchanged, since
$4+1/2+\sqrt2+b^{-0.12}<8$ and
$1/2+\sqrt2+b^{-0.12}<4$. The monotonicity of $F^b$ orders
the two words. For $j=0$ the unprojected construction of
Lemma~\ref{lem:one-colour-separation} works directly under the
Gaussian comparison. In either case it gives two ordered
comparison words of individual mass at least $\exp(-C n^4)$
on $J$. Their signs differ at $j$ and agree on every positive
target coordinate.

Each selected word has at least half that mass under the
\emph{actual} free sign law on $J$. Indeed
$\exp(-C n^4)=b^{-o(1)}$ uniformly on this time window,
so \eqref{eq:cav-finite-data} suffices. Their normalized
indicators on this latter probability space give the required
vectors $g_j$ with $\log(1+\|g_j\|)\le C n^4$.
This last transfer is needed because the comparisons alone
do not assert an exact self-consistent Gaussian recursion.

We may now use the final vector construction of
Theorem~\ref{th:colour}. The positive ordered corrections,
minus $(2n+2)$ times the sum of the negative pivots $g_j$,
are projected onto $\mathcal H$ and divided by one plus
their original norm. We obtain a vector $y_*$ and a number
$\alpha=\exp(-C_6 n^4)\le1$ satisfying
\begin{equation}\label{eq:cav-finite-tangent}
  \langle y_*,u_h\rangle=0,\quad\|y_*\|\le1,\quad
  X_i^*\langle y_*,u_i\rangle\ge 2\alpha\sqrt{p^b_{ih}}
                                     \quad(i\in J,\ i<h).
\end{equation}
Here and below the absolute constants do not depend on $c_0\le1$.

\subsection{A thickened last face and the induction}

Set
\[
 v_* = v+\big(F_h^b(\widehat\tau)-\langle v,u_h\rangle\big)u_h .
\]
It represents the last memory exactly, and the earlier memory
errors are at most $2b^{-0.045}$. Consider Gaussian inputs on
$\mathcal H$ of the form
\[
       y_*+a-v_*+t u_h,\qquad a\perp u_h,\quad
       \|a\|\le\alpha/4,\qquad |t|\le\alpha\sqrt{m_h}/4 .
\]
Keep the initial sign used in the target history if needed.
All earlier tests in this parity hold strictly. Indeed the
tangential errors are at most
$2\sqrt{p^b_{ih}}\|a\|$, the normal displacement costs at most
$\alpha\sqrt{m_h}/4$, and
$2b^{-0.045}=o(\alpha\sqrt{m_h})$ uniformly.
Use \eqref{eq:cav-finite-tangent} and evaluate the tests in
chronological order. Their exact prescribed memories then apply.
The last total field is exactly $t$.

All points in this cylinder have norm $O(\sqrt n)$.
At $t=0$ the integral of the standard Gaussian density over
the base is at least $\exp(-C_7 n^5)$, by the inscribed cube
in dimension $|J|-1$. For a full word in
\eqref{eq:cav-finite-face}, if the remaining parity is needed,
choose one history there of probability at least $2^{-n}$.
That block is independent of the displayed one, including under
conditioning on its last raw coordinate. Choosing the initial
sign when needed costs at most another factor two. Hence
\begin{equation}\label{eq:cav-finite-step}
 \begin{aligned}
  \max_w D^b_{h+1}(w)&\ge\exp(-C_8 n^5),\\
  \min_{0\le i\le h}p^b_{i,h+1}
          &\ge \sqrt{m_h}\exp(-C_8 n^5)-b^{-0.12}.
 \end{aligned}
\end{equation}
For the second bound integrate separately over $t>0$ and $t<0$.
Each half cylinder has Gaussian probability at least
$\sqrt{m_h}\exp(-C_8 n^5)$ after the same fixed sign costs.
For any earlier sign of this parity one of the halves disagrees
with it. Opposite-parity signs have disagreement $1/2$.
Finally transfer by \eqref{eq:cav-finite-data}.
The finitely many $n$ below the good-history construction are
covered by increasing $C_8$, using the fixed-time comparisons
and positivity of the limiting faces and pair probabilities.

\begin{proof}[Proof of Theorem~\ref{th:cav-finite-surrogate}]
Choose $c_0>0$ small enough that
$\exp[-C_8(T+2)^5]\ge b^{-1/20000}$ for all sufficiently large $b$.
At each step the second bound in \eqref{eq:cav-finite-step}
then gives at least
$b^{-1/2000-1/20000}-b^{-0.12}\ge b^{-1/1000}$.
Starting at $m_0=1/2$, this proves the required separation by
induction, as well as the individual face bound.
The upper bound on the sum of the faces was proved at the
start of the section.
\end{proof}

\section{Amplification by replacing whole response maps}
\label{sec:step-amplification}

A global second-order change of the initial product law can be too
expensive when many individually effective steps have a small
product of responses. We give a local argument. In particular its
hypotheses do not bound the product from below by a fixed power of
$b$.

For a prescribed parent word $x$ and initial mean $u$, let
$\mu_j(x;u)$ be the mean at time $j$ in the half-tree. Put
\[
  \Delta_j(x;u)=\mu_j(x;u)-\mu_j(x;0),\qquad
  M_j(u)=\max_x\Delta_j(x;u),\qquad
  L_j(u)=\min_x\Delta_j(x;u).
\]
Here only the first $j$ symbols of $x$ matter. Define the fair
finite-degree face weights $D_j^b(w)$ by \eqref{eq:cav-finite-face}
and put $\rho_j^b=\sum_w D_j^b(w)$, $P_t^b=\prod_{j=1}^t\rho_j^b$,
where $w$ has length $j$. For clarity these are Gaussian integrals
using the actual fair $C^b$ and offsets $F^b$. They can differ from
the limiting process quantities in Section~\ref{sec:product}.

\begin{theorem}\label{th:step-amplification}
Suppose $1\le t=o(\log b)$, every distinct pair of fair free
votes through $t-1$ has probabilities of agreement and disagreement
at least $b^{-1/1000}$, and $\rho_j^b\ge b^{-1/1000}$ for all
$1\le j\le t$. Then, uniformly in such a range,
\begin{align}
  u_t &=(1+o(1))\frac{2(B_t(0)-z_d)}{b^{t/2}P_t^b},
                           \label{eq:finite-product}\\
  u_t &\le b^{-0.49t}\quad\text{for all sufficiently large $b$}.
                           \label{eq:finite-simple}
\end{align}
In particular Theorem~\ref{th:cav-finite-surrogate} gives an
absolute $c>0$ such that
\begin{equation}\label{eq:local-final}
       \varepsilon_c(d)\le \exp\{-c(\log d)^{6/5}\}
\end{equation}
for all sufficiently large odd $d$. No estimate from below on
$\varepsilon_c(d)$ is used.
\end{theorem}

\begin{proof}
\emph{The local comparison.}

Fix $j\le t$ and $0<u\le1$ with
$\max_{0\le i<j} M_i(u)\le\lambda=b^{-1/2-1/100}$.
In particular $u\le\lambda$, since $M_0=u$. At each ordinary
child choose the entire random causal map with the biased law
with probability $v$ and its fair law otherwise, independently
across children. The same choice is used for every possible input
to that child. All estimates below are uniform in $v\in[0,1]$.
Take $b-1$ such children and impose the common word $w$ on them.
Let $V_i$ be the sum of their votes. For any choices
$\eta_i\in\{-2,0,2\}$ and $s\in\{-1,1\}$, write
\[
 H_j(w;\eta,s)=\tfrac12\Prob\big\{
    w_{i+1}(V_i+\eta_i)>0\ (0\le i<j-1),\ V_{j-1}=s\big\}.
\]
The factor $1/2$ supplies a fair initial sign. We claim
\begin{equation}\label{eq:step-local}
 \left|\sqrt b\,H_j(w;\eta,s)-D_j^b(w)\right|\le b^{-0.008}
\end{equation}
for large $b$.

Indeed the means before summing are
$a_i/\sqrt b$ with $a_i=F_i^b(w)+v\sqrt b\,\Delta_i(w;u)$.
Thus $|a_i-F_i^b(w)|\le b^{-0.01}$ and $|a_i|\le3t+1$.
By monotone coupling the biased and fair child signs under $w$
differ at coordinate $i$ with probability $\Delta_i(w;u)/2$.
The extreme-drive comparison of Section~\ref{sec:cavity-upper}
now gives an entrywise difference $O((t+1)^2/\sqrt b)$ of the
centered child covariance from $K=C^b_{<j,<j}$.
With $l=j-1$, the atom at $s$ times $\sqrt b$ is
$2\phi(a_l)+O((t+1)^4/\sqrt b)$, as in
Section~\ref{sec:product}. Conditional on this atom the other
normalized sums are a sum of independent vectors, with group sizes
$(b-1\pm s)/2$. Their means are
\[
 \frac{b-1}{b}(a_i-\gamma_i a_l)+\gamma_i s/\sqrt b,\qquad
 \gamma_i=\frac{\Cov(Y_i,Y_l)}
                     {\Var(Y_l)},
\]
where $Y$ has the one-child mixture law. Regression on a binary
variable is affine. The covariance averaged with the true group
probabilities is the Schur complement of the child covariance.
Changing the group weights costs $O((t+1)/\sqrt b)$ entrywise.
Thus the target Gaussian conditional covariance
$K_{-l,-l}-K_{-l,l}K_{l,-l}$ has error $O((t+1)^2/\sqrt b)$
and the threshold error against the fair offsets is at most
$2b^{-0.01}+O((t+1)^3/\sqrt b)$. Its marginal variances are
at least $b^{-1/1000}/12$. Applying \eqref{eq:smooth-bound}
with one zero summand, and changing the scalar density to
$\phi(F_l^b(w))$, gives \eqref{eq:step-local}. The case of the
empty conditional rectangle uses just the scalar atom estimate.

\medskip\noindent\emph{A single changed child.}

Keep the initial sign of the central vertex fair, fix its parent
word $x$, and vary $v$ from zero to one. The derivative of the
central mean at time $j$ is $b$ times the expected difference
obtained by changing just one designated child from the fair
law to the biased law. This follows by multilinearity in the
$b$ map laws and symmetry. Couple this one change using the
same underlying uniforms. The two maps are ordered simultaneously
at all inputs. The central trajectories are ordered by causality
and monotonicity.

First count the case in which the two central histories agree
through $j-1$ and differ at $j$. Propose their common word $w$.
Force it into the designated child, obtaining two words, and
into the other $b-1$ children. The designated signs at $j-1$
must differ, of probability $\Delta_{j-1}(w;u)/2$. For the
earlier central gates it is enough to check both updates against
the same proposed sign. When $w_{i+1}=+$ use the smaller designated
vote and when $w_{i+1}=-$ use the larger one. Together with the
external input this specifies an $\eta_i$ as above. The final gate
requires $s=-x_{j-1}$. These tests are necessary and sufficient
by chronological verification. Conditional on the designated
words the probability of the tests, including the initial sign,
is exactly $H_j(w;\eta,s)$. Distinct accepted common words are
disjoint. The jump of size two cancels the factor $1/2$ in
the probability of differing designated signs.

If the central histories first differ at an earlier time $i+1<j$,
the same common-prefix argument through $i$ requires the designated
votes at $i$ to differ and the sum of the others to be $-x_i$.
The atom costs at most $C/\sqrt b$ by the scalar estimate, even
if all earlier tests are discarded. Sum over the common prefixes.
The time-$j$ difference from this case is nonnegative and at most
twice the event probability. Finally, after integrating in $v$,
change the initial central sign to the biased law. This last change
adds between zero and $u$ to the mean. Consequently, writing
$M_i=M_i(u)$ and interpreting an empty maximum as zero, we have
\begin{multline}
 \left|\frac{\Delta_j(x;u)}{\sqrt b}
      -\sum_w D_j^b(w)\Delta_{j-1}(w;u)\right|
 \\
 \le 2^j b^{-0.008} M_{j-1}
       +C2^j\max_{0\le i\le j-2} M_i+u/\sqrt b .
                              \label{eq:local-increment}
\end{multline}
There is no conditioning of an unforced child's labels on the
verified central history in this expression.

\medskip\noindent\emph{Iteration up to the first small change.}

Assume $0<u$ and $M_i\le\lambda$ for all $i<t$. Inductively,
for $1\le j\le t$,
\begin{equation}\label{eq:step-growth}
 \begin{gathered}
 L_j\ge b^{0.49}M_{j-1},\qquad
 L_j\ge(1-b^{-0.005}) M_j,\\
 \Delta_j(x;u)=\sqrt b\,\rho_j^b M_{j-1}
                       (1+O(b^{-0.005})).
 \end{gathered}
\end{equation}
Indeed $M_0=L_0=u$. At step $j$ the main sum in
\eqref{eq:local-increment} lies between $\rho_j^b L_{j-1}$
and $\rho_j^b M_{j-1}$, independently of $x$. The earlier
maximum is at most $b^{-0.49}M_{j-1}$ by induction. Since
$2^t=b^{o(1)}$, the relative error against the common sum is
$O(b^{-0.007+o(1)})$ using the lower bound on $\rho_j^b$.
This proves all three assertions, with the second obtained
by comparing two drives to that same sum. Taking products gives
\[
       \Delta_t(x;u)=u\,b^{t/2}P_t^b(1+O(tb^{-0.005})).
\]

By monotonicity and continuity choose the first $u>0$ with
$\max_{i<t}M_i(u)=\lambda$. Such a value exists by $M_0=u$.
The maximum is attained at $t-1$ by \eqref{eq:step-growth}.
Thus $\Delta_t(x;u)\ge b^{0.49}\lambda=b^{-0.02}$ even at
the constant negative drive. At this drive the change needed
to reach $B_t(u_t)=z_d$ is $2(B_t(0)-z_d)$, positive and at most
$3t/\sqrt b+1-2z_d=O((t+1)/\sqrt b)$ by the fair extreme-drive
comparison. Therefore $u_t$ is below the first chosen value.
The product formula applies at $u_t$ itself and gives
\eqref{eq:finite-product}. The lower bound on each $\rho_j^b$
gives \eqref{eq:finite-simple}. Taking
$t=\lfloor c_0(\log b)^{1/5}\rfloor$ from
Theorem~\ref{th:cav-finite-surrogate} and applying
Theorem~\ref{th:horizon} gives \eqref{eq:local-final}.
\end{proof}

\section{A positive margin at every adapted Gaussian gate}
\label{sec:cav-margin-window}

A change of the target sign history allows a further increase of
the time window. We give the argument in the finite-degree comparison.

\begin{theorem}\label{th:cav-margin-window}
The assertions of Theorem~\ref{th:cav-finite-surrogate} hold with
\[
  T=\left\lfloor c_0\left(
            \frac{\log b\,\log\log b}{(\log\log\log b)^2}
                                      \right)^{1/5}\right\rfloor
\]
for a sufficiently small absolute $c_0>0$.
Consequently, for some absolute $c>0$ and all sufficiently large
odd $d$,
\begin{equation}\label{eq:cav-margin-window}
 \varepsilon_c(d)\le
 \exp\left[-c(\log d)^{6/5}
       \left(\frac{\log\log d}{(\log\log\log d)^2}\right)^{1/5}\right].
\end{equation}
\end{theorem}

\subsection{Creating a margin by ordered iteration}

Use the notation of Section~\ref{sec:cav-finite-surrogate}.
All local comparisons through \eqref{eq:cav-finite-forward}
still apply under its inductive premise $m_h\ge b^{-1/1000}$
on this longer window. Indeed the local errors have the same form
$O(2^{T+1}(T+1)^7b^{1/1000-1/8})=o(b^{-0.12})$ and
$T^4=o(\log b)$. The extreme-drive estimates and the other
elementary time restrictions are unchanged.

For $i\in J$ write $u_i=X_i$ on the actual source sign space
and $C_{il}=\langle u_i,u_l\rangle$. Generate a standard Gaussian
$g$ in their span and keep the independent initial sign if it enters
these updates. A word $s=(s_i)_{i\in J}$ prescribes the signs
$\widehat\tau_{i+1}=s_i$. Thus $F_i^b(s)$ in this subsection
means the finite memory evaluated at those earlier signs, with the
fixed initial sign included if needed. Let
\[
   a=\gamma\sqrt{\log n}/n,\qquad
   s_i=\operatorname{sign}\left(
     \langle g,u_i\rangle+a\sum_{l\in J\setminus\{i\}}C_{il}s_l
                                      +F_i^b(s)\right).
\]
Choose the least solution, by iterating the right side from the
all-minus word. This succeeds since $C_{il}\ge0$ and the memory
is nondecreasing. Ties in this auxiliary rule can be decided plus.
The least solution is nondecreasing in all raw inputs.
For $g'=g+a\sum_l s_l u_l$ set
\[
     V_i^*=\langle g',u_i\rangle+F_i^b(s).
\]
Then $s_i V_i^*\ge a$, so the original causal comparison driven by
$g'$ gives exactly $s$. Conditional on the initial sign, the map
$g\mapsto g'$ is a translation on each selected word and these
images are disjoint, since the causal trajectory recovers the word.

There is an absolute $B$ such that, except with probability
$o(1)$, $\max_i|\langle g,u_i\rangle|\le B\sqrt{\log n}$.
Let $\mathcal D$ be this event, so $\Prob(\mathcal D)=1-o(1)$.
On $\mathcal D$ the increase of squared norm divided by two
is at most
\[
     n a B\sqrt{\log n}+(n a)^2/2 \le \eta\log n,
                   \qquad \eta=1/100 ,
\]
by choosing the fixed positive $\gamma$ sufficiently small.
Consequently for any nonnegative test of the output and initial
sign its expectation restricted to $\mathcal D$ under this
construction is at most $n^\eta$ times its original comparison
expectation. This uses the disjoint translations and the pointwise
Gaussian densities. In particular
\begin{align}
  \Expct[\ind_{\mathcal D}|F_i^b(s)-F_l^b(s)|^2]
    &\le C n^\eta p^2\log(2/p),\qquad p=p^b_{il}>0,
                         \label{eq:cav-margin-memory}\\
  \Expct[\ind_{\mathcal D}\|\widetilde v(s)\|^2]
    &\le n^{1+\eta}.
                         \label{eq:cav-margin-v}
\end{align}
Here the enlarged Gram vector uses the linear rows as in
\eqref{eq:cav-finite-memory}.

The raw Gaussian interval bound does not lose the factor $n^\eta$.
Indeed along direction $u_i$ all raw coordinates and hence $s$
are nondecreasing. The function $V_i^*$ increases at least at
unit speed, so for every standard normal $G$ in the linear span
of $g$,
\begin{equation}\label{eq:cav-margin-small}
   \Prob(|V_i^*|\le w,\ |G|\ge x)\le C w e^{-c x^2}
\end{equation}
by the argument of \eqref{eq:cav-tangent-small}. Also
\begin{equation}\label{eq:cav-margin-spill}
  |\langle g'-g,u_i-u_l\rangle|\le 2n a\,p^b_{il}.
\end{equation}
For this last estimate each individual covariance difference is
bounded by twice the free mismatch probability.

\subsection{The closest opposite signs}

Set $L=c_1\log n/\log\log n$ with a sufficiently small fixed
$c_1>0$. We work throughout at sufficiently large $n$.
Except for an event of probability $o(1)$, on $\mathcal D$ no
opposite pair of the new signs has $p^b_{il}\le L/n^2$.
To prove this choose a deterministic spanning forest of the graph
whose edges are all such pairs of indices before coloring.
A mixed component has a mixed forest edge. On an edge of distance
$p\le L/n^2$, the probability on $\mathcal D$ of a memory difference
larger than $a/2$ is at most $C n^\eta p^2\log(2/p)/a^2$.
This sums to $o(1)$ over at most $n$ edges. Otherwise the displacement
error \eqref{eq:cav-margin-spill} is at most $a/2$, and a mixed
edge requires
\[
   |\langle g,u_i-u_l\rangle|\ge |V_i^*|\ge a .
\]
Indeed opposite signs give $|V_i^*-V_l^*|\ge |V_i^*|+a$.
Apply \eqref{eq:cav-margin-small} on dyadic ranges of $|V_i^*|$
starting at $a$, using the raw difference of variance $4p$.
The sum costs at most $C a \exp(-c a^2/p)$ per edge, since
$a^2/p\ge \gamma^2\log n/L\to\infty$.
Consequently the forest costs at most
$C\sqrt{\log n}\exp(-c\gamma^2\log n/L)=o(1)$ for small enough $c_1$.

We also need bounds on ball sizes. Write $E(K,r)$ for the mixed
ball event with respect to the new signs. For
$L/n^2\le r\le n^{-7/10}$ we have
\begin{equation}\label{eq:cav-margin-ball}
 \Prob(E(K,r)\cap\mathcal D)\le C n\left[
 \frac{\sqrt{r\log(K+1)}}{K}
     + \frac{n^{\eta/3} r^{2/3}\log^{1/3}(2/r)}{K^{2/3}}
                                      \right].
\end{equation}
For precision, in applying this estimate below it is enough to take
$K\ge\sqrt{n^2r}$ and $K\ge2$.
For a fixed ball with $l$ members the single-ball proof of
\eqref{eq:cav-balanced-ball} applies with
$u=C\sqrt{r\log(l+1)}+(n^\eta l r^2\log(2/r))^{1/3}$,
by \eqref{eq:cav-margin-memory} and \eqref{eq:cav-margin-small},
provided $2na r\le u/2$. This holds uniformly when
$r\le n^{-1/10}$ for large $n$. In the maximal-disjoint-ball
recursion with $(K,r)$ replaced by $(4K,3r)$, all needed enlarged
radii are $\le 3 r(n/K)^{\log_4 3}$ as long as $K\le n$ initially.
For $K\ge\sqrt{n^2r}$ this is at most
$3r^{1-(\log_4 3)/2}\le n^{-1/10}$ for large $n$.
Thus the same geometric sums prove
\eqref{eq:cav-margin-ball} for these $K$. In the case
$2\le K<\sqrt{n^2r}$ the right side is already at least one
after enlarging the constant.

For $R=n^2r$ define
\[
   K(R)=
   \begin{cases}
     C_3 \sqrt{R\log(2R)}(R/L)^{1/20},
                       & L\le R\le n^{1/2},\\
     C_3 R^{13/20},    & n^{1/2}<R\le C_4 n^{13/10}.
   \end{cases}
\]
On a subevent of $\mathcal D$ of probability at least $7/8$,
every mixed ball at every radius in this range has at most
$C K(R)$ members, and there is no opposite pair of distance
at most $L/n^2$. The upper endpoint allows any fixed $C_4$,
which only changes fixed constants. Indeed apply
\eqref{eq:cav-margin-ball} on the dyadic grid $R=L2^j$ with
one extra final level. The same proof works for a fixed multiple
of the radius cutoff. For the first range the first terms sum
to $O(C_3^{-1}\sqrt{\log(2C_3)}\sum_{j\ge0}2^{-j/20})$ and
the second are bounded at each level by
$C n^{-1/3+\eta/3} n^{1/6}(\log n)^{1/3}$.
For the second range the Gaussian terms are summably small, and
the second terms are at most
$C n^{-1/3+\eta/3+(13/10)(7/30)}(\log n)^{1/3}=o(1/\log n)$.
Take $C_3$ sufficiently large. To cover the first range use a
separate last endpoint there if it falls between grid points,
so a comparison across the jump in the displayed bound is
unnecessary.

By \eqref{eq:cav-margin-v} we can fix such a history also
satisfying $\|\widetilde v(s)\|\le4 n^{(1+\eta)/2}$ and $s_h=1$.
For the last sign use symmetry: outside null ties every solution
for $g$ becomes a solution of opposite signs under global spin
reversal and $-g$. The least solution need not be symmetric,
so we justify this choice without assuming its symmetry.
If the selected terminal sign is negative, negate the selected
history and its initial sign, and negate its representing vector.
All the distance bounds, mixed-ball bounds and memory approximation
hold with the same constants. Only the existence of the selected
history with these properties is used henceforth.

\subsection{A small affine adjustment at the opposite coordinates}

We refine the source-pair construction of
Section~\ref{sec:cav-finite-surrogate}. For a negative coordinate
$j>0$ let $D$ be the positive coordinates, and as before put
$w_l=X_{l-1}$, $z_l=p^b_{l-1,j-1}$ for $l>0$, $l\ne j$.
Thus $p^b_{lj}\le C_5\sqrt{z_l}$. Declare $j$ and the indices
with $\sqrt{z_l}\le x=n^{-8/5}$ close. If some close index
belongs to $D$, let $\mathcal F$ contain every index $l>0$
outside the close set. Otherwise take only those outside indices
that belong to $D$. In what follows index zero is fixed separately.
For $r\ge x$ every index of $\mathcal F$ with $\sqrt{z_l}\le r$
belongs to a mixed ball of radius $C_5r$ about $j$ whenever
this collection is nonempty. This uses the close opposite index
in the first case. It follows that its cardinality is at most
$C(n^2r)^{13/20}$ for $x\le r\le n^{-7/10}$ by the preceding
ball bounds, including the first range of $K$. The fixed upper
factor in those bounds can be chosen to absorb $C_5$.

There is a vector $y_0\perp w_j$ of norm $O(n^{159/80})$
with $\langle y_0,w_l\rangle\ge 20A$ for all $l\in\mathcal F$.
Here $A=C_2 n^{1/4}$ as before. To verify this, use the weighted
maximum construction of Section~\ref{sec:cav-balanced-pivots}
on $x<\sqrt{z_l}\le n^{-5/4}$ in $\mathcal F$ with
weights $10A$. Its initial squared norm is at most
\[
    C n^{9/2}\sum_{\substack{R\ {\mathrm{dyadic}}\\R\ge n^{2/5}}}
                  R^{-27/20}
                     =O(n^{99/25}).
\]
Here and below dyadic sums may start within a fixed factor of
the indicated endpoint. The expected maximum in that construction
is at most $C n^{1/4}(n^{3/4})^{13/20}=C n^{59/80}$,
so canceling all deficits with the one-sided vectors costs
$O(n^{139/80})$ in norm. On the remaining $\mathcal F$ use
the one-sided vectors directly. Up to $\sqrt{z_l}=n^{-7/10}$
their cost is at most
$C n^{9/4}(n^{3/4})^{-7/20}=C n^{159/80}$;
beyond that cutoff it is at most $C n^{1/4+1+7/10}$.
These estimates prove the assertion.

If no close coordinate belongs to $D$, the inputs $y_0\pm3Aw_j$
with the usual common offset give the required pair immediately.
Otherwise the entire close set has at most
$C\sqrt{n^{2/5}\log n}(n^{2/5}/L)^{1/20}=o(A)$ members.
All other positive-time coordinates will be forced plus, and the
initial sign is fixed. Let $B_l$ be the resulting contribution
of these outside coordinates and the initial sign to the
linear memory row $\widehat R_{l-1}$. As before the unknown
contribution of the close set is bounded by $\sqrt2$, and
the memory approximation costs $b^{-0.12}$.

For $l\in D$ in the close set, put
\[\begin{gathered}
  d_l=2\sqrt{z_l(1-z_l)},\quad
  a_l=(w_l-\langle w_l,w_j\rangle w_j)/d_l,\\
  b_l=(\langle y_0,w_l\rangle-B_j\langle w_j,w_l\rangle+B_l)/d_l,
  \qquad t_l=10/d_l .
\end{gathered}\]
Choose signs $\epsilon_l\in\{-1,+1\}$ maximizing
\[
   \Big\|\sum_l\epsilon_l t_l a_l\Big\|^2+
                        2\sum_l\epsilon_l t_l b_l ,
                    \qquad y_1=\sum_l\epsilon_l t_l a_l .
\]
A single sign reversal gives
$\epsilon_l(\langle y_1,a_l\rangle+b_l)\ge t_l$.
Thus the indicated close coordinates have margins at least ten
in absolute value at $y_0+y_1-B_j w_j$ after adding $B_l$.
Also $\|a_l\|_1=d_l$, by the two possible values of $w_l w_j$,
so $|\langle y_1,w_k\rangle|\le\|y_1\|_1=o(A)$ at every
outside coordinate. The outside signs therefore are indeed
forced plus in both experiments with inputs
$y_0+y_1+(-B_j\pm4)w_j+\xi$, $\|\xi\|<1/2$.
The two inputs force opposite signs at $j$, retain identical
signs on $D$, and order all source coordinates with their
common offset, as required.

The cost of the new adjustment is bounded by
\[
 \|y_1\|\le C\sum_{l\in D\ {\mathrm{close}}}\frac1{p^b_{lj}}
   \le C n^2\sum_{\substack{R=L2^a\\a\ge0}}
                 \frac{\sqrt{R\log(2R)}(R/L)^{1/20}}{R}
   \le C n^2\sqrt{\frac{\log(2L)}{L}} .
\]
The finite sum used here lies inside the first range of $K$,
and its extension in this display merely sums an explicit
positive majorant. Index $j=0$ still uses the earlier elementary
bound $O(An)$ on the norm of the raw shift.

\begin{proof}[Proof of Theorem~\ref{th:cav-margin-window}]
The source-pair balls, word transfer to the true tree and
ordered terminal construction of Section~\ref{sec:cav-finite-surrogate}
now apply with
\[
        M=C n^4\frac{\log(2L)}{L}
      \le C' n^4\frac{(\log\log n)^2}{\log n}
\]
in place of $C n^4$ in the logarithms of the pivot norms.
The transfer works because $M=o(\log b)$.
The projected memory vector of the chosen target has norm
$O(n^{(1+\eta)/2})$ and representation error
$O(n^{(1+\eta)/2}b^{-0.05}+b^{-0.12})\le b^{-0.045}$.
The same thickened cylinder with $\alpha=\exp(-M)$ therefore
works, and the extra squared norm in its Gaussian density
is $O(n^{1+\eta})$, absorbed by $C n M$. This proves
\eqref{eq:cav-finite-step} with $C n^5(\log\log n)^2/\log n$
in place of $C_8 n^5$ for large $n$.
This function of $n$ is eventually increasing.
For bounded $n$ use the same fixed-time argument.
Choosing $c_0$ small enough on the asserted window makes the
resulting face bound at least $b^{-1/20000}$ uniformly, since
$\log T\sim(\log\log b)/5$ and
$\log\log T\sim\log\log\log b$. This closes exactly the same
pair-separation induction. Theorem~\ref{th:step-amplification}
gives \eqref{eq:cav-margin-window}.
\end{proof}

\section{Extending the comparison by replacing one Gaussian residual}
\label{sec:ext}
We now prove the one-step estimates announced in Section~\ref{sec:route}. We keep the finite-degree data of Section~\ref{sec:cav-finite-surrogate} and suppress their superscript $b$.

\begin{theorem}\label{th:final-rate}
For some absolute constant $c>0$ and all sufficiently large odd $d$,
\begin{equation}\label{eq:ext-1}
 \varepsilon_c(d)\le
 \exp\{-c(\log d)^{6/5}(\log\log d)^{3/5}\}.
\end{equation}
\end{theorem}

The proof bounds jointly the events of a small field and a large standardized increment. The gain from a large applied field must be retained even in the tail of the increment distribution. We add a small positive displacement, select a separate margin for each earlier time and group the constraints by the size of their fields.

\subsection{Inputs to the induction}
We use the local estimates of Section~\ref{sec:cav-finite-surrogate} and the construction in Section~\ref{sec:cav-margin-window}. The window below is longer than the one in the statement of Theorem~\ref{th:cav-finite-surrogate}. Only its single-step estimates are used to start the new induction.
Take
\[
 T=\lfloor c_0(\log b\,(\log\log b)^3)^{1/5}\rfloor.
\]
In particular \(T=o(\log b)\), \(T^4=o(\log b)\). Fix \(h+1\le T\), put \(n=h+2\) and let \(J\) consist of the indices of the same parity as \(h\) through \(h\). The fair free-tree signs \(u_i=X_i\) are viewed as vectors in their real \(L^2\) space. Write \(p_{ij}=\Prob(X_i\ne X_j)\), \(C_{ij}=1-2p_{ij}=\langle u_i,u_j\rangle\ge0\). Use the inductive hypothesis
\[
 m_h=\min_{0\le i<j\le h}p_{ij}\ge b^{-1/1000},\qquad m_0=1/2 .
\]
The following statements apply under this hypothesis.

\begin{itemize}
\item For a standard Gaussian \(g\) in the span of the \(u_i\), \(i\in J\), the causal comparison uses \(s_i^0=\operatorname{sign}(\langle g,u_i\rangle+F_i(s^0))\). Here \(s_i^0\) is the sign at time \(i+1\), and \(F_i\) is the finite half-tree mean multiplied by \(\sqrt b\) under the prescribed earlier signs, including an independent initial sign when required. It is causal and nondecreasing. Reversal symmetry makes \(s_h^0\) fair. The other parity is independent. The total variation error of the full comparison through \(h+1\) is at most \(b^{-0.12}\).
\item The memory has \(\Expct |F_i(s^0)|^2\le2\) and \(\Expct|F_i(s^0)-F_j(s^0)|^2\le C p_{ij}^2\log(2/p_{ij})\). Its regularized linear representative \(\widetilde v(s^0)\) has mean squared norm at most \(n\). For any chosen history \(s\) with \(\|\widetilde v(s)\|\le4 n^{(1+\eta)/2}\), \(\eta=1/100\), projection into the original span represents every \(F_i(s)\) to error at most \(b^{-0.045}\). These are the projection, rare-event and approximate memory statements of the finite comparison. They use its linear response matrix, not an assumption that the finite memory is exactly linear.
\item The forward inequality is \(p_{i+1,j+1}\le C\sqrt{p_{ij}}\). The one-step errors above are \(O(2^{T+1}(T+1)^7 b^{1/1000-1/8})=o(b^{-0.12})\), so their proofs apply on this window. Only the fixed-time comparisons are needed for bounded \(h\).

\end{itemize}
\paragraph{Uniformity on the longer window.}
The induction uses the conditional estimates of Sections S9.1--S9.2 through \eqref{eq:cav-finite-forward}, not the conclusion of Theorem~\ref{th:cav-finite-surrogate} beyond its range. Indeed $T^4/\log b=O((\log\log b)^{12/5}/(\log b)^{1/5})=o(1)$ and
\[
 \frac{2^{T+1}(T+1)^7 b^{1/1000-1/8}}{b^{-0.12}}
 =b^{-0.004+o(1)}.
\]
At step $h$ the only separation input is $m_h$, involving no vote at time $h+1$. Section S12.5 obtains the next separation before $h$ is advanced. Section S10 is applied only after completing these steps.

We give the selection argument for all sufficiently large \(n\). To avoid conflict with the degree parameter, the applied displacements are denoted by \(\beta_i\).

\subsection{A variable margin with a small positive floor}

Put
\[
 D=\log n,\quad H=D^{1/4},\quad
 \lambda=\gamma D^{3/4}/n,\quad L=c_1D^{3/2}.
\]
First choose the absolute \(\gamma>0\) sufficiently small, and later take \(c_1>0\) sufficiently small. Define a nonincreasing function on the real line by
\[
 a(x)=\begin{cases}
 \lambda\sqrt{1+\log(H/\max(1,x))},& x<H,\\
 0,&x\ge H .
 \end{cases}
\]
Minimize \(\frac12\|v\|^2+\sum_{i\in J}\int_{\langle v,u_i\rangle}^\infty a(x)\diff x\) on the span. Convexity, coercivity and the subgradient condition give a minimizer
\[
 v=\sum_i a_i u_i,\qquad \beta_i=\langle v,u_i\rangle\ge0,\qquad
 a_i=a(\beta_i)\ \ (\beta_i\ne H),\qquad 0\le a_i\le\lambda\ \ (\beta_i=H).
\]
Since \(x\sqrt{1+\log(H/\max(1,x))}\le C H\) on \([0,H]\),
\[
 \|v\|^2=\sum_i a_i \beta_i\le C n\lambda H=C\gamma D,\qquad
 \sum_i a_i\le n\lambda\sqrt{1+\log H}=o(D).
\]
For a second deterministic vector let \(v_*\) be the minimum-norm point in the convex hull of the \(u_i\). Nonnegative correlations imply \(\|v_*\|^2\ge1/n\), and the derivative toward each vertex gives \(\langle v_*,u_i\rangle\ge\|v_*\|^2\). Thus
\begin{equation}\label{eq:ext-2}
 f=n^{-0.53}v_*/\|v_*\|^2,\qquad
 \langle f,u_i\rangle\ge n^{-0.53},\qquad \|f\|\le n^{-0.03}.
\end{equation}
The purpose of this small floor is to allow one entire normalized Gaussian increment to be replaced at negligible cost.

Choose \(t\) independently and uniformly in \([1,2]\). Iterate simultaneously from the all-negative word
\[
 s_i^{(r+1)}=\operatorname{sign}\left(\langle g+f,u_i\rangle+
 t \beta_i+a_i+2\sum_{l\ne i:\ s_l^{(r)}=+1}a_l C_{il}+F_i(s^{(r)})\right)
\]
with ties assigned plus. This monotone iteration on a finite lattice stabilizes at a word \(s\). It is nondecreasing in the raw fields and in \(t\). Put
\[
 g'=g+f+t v+2\sum_{l:s_l=+1}a_l u_l,\qquad
 V_i=\langle g',u_i\rangle+F_i(s).
\]
Then \(s_iV_i\ge a_i\), and \(s\) is the causal history at \(g'\) outside null ties. At fixed \(t\) and initial sign the translations indexed by \(s\) have disjoint images, since the image recovers \(s\). For the comparison with $s^0$, freeze this fixed word and set
\[
 \Delta_i=\langle f,u_i\rangle+t\beta_i+a_i+
 2\sum_{l\ne i:\,s_l=+1}a_l C_{il}\ge0.
\]
The fixed-point equation is $s_i=\operatorname{sign}(\langle g,u_i\rangle+F_i(s)+\Delta_i)$. Use the same initial sign in both histories. If $s_{<i}\ge s^0_{<i}$, causality and monotonicity give $F_i(s)\ge F_i(s^0)$, hence $s_i\ge s_i^0$. Chronological induction uses only the sign of $\Delta_i$, even when its value depends on later coordinates. Thus $\Prob(s_h=+1)\ge1/2$.

By nonnegative correlations \(\|g'-g\|\le\|f\|+4\|v\|\). On
\[
 \mathcal D=\{|\langle g,f\rangle|+4\sum_i a_i|\langle g,u_i\rangle|
                  \le \eta D/2\}
\]
the increase of squared norm divided by two is at most \(\eta D\) for small enough \(\gamma\) and all large \(n\). The exceptional probability is \(o(1)\) by the expectation bound. Changing variables at fixed \(t\) and then integrating shows that, for all nonnegative tests of the word and initial sign, restriction to \(\mathcal D\) costs at most \(n^\eta\) against the original law. In particular
\begin{equation}\label{eq:ext-3}
 \begin{aligned}
 \Expct[\ind_{\mathcal D}|F_i(s)-F_j(s)|^2]&\le C n^\eta p_{ij}^2\log(2/p_{ij}),\\
 \Expct[\ind_{\mathcal D}\|\widetilde v(s)\|^2]&\le n^{1+\eta}.
 \end{aligned}
\end{equation}
The sign representation and \eqref{eq:ext-2} give
\begin{equation}\label{eq:ext-4}
 |\beta_i-\beta_j|\le 2p_{ij}\sum_l a_l,\qquad
 |\langle g'-g,u_i-u_j\rangle|\le 2n^{-0.03}\sqrt{p_{ij}}+8p_{ij}\sum_l a_l .
\end{equation}
The last bound is \(o(\sqrt{p_{ij}})\) for \(p_{ij}\le n^{-1/10}\).

\subsection{The joint estimate}

For \(l\ne i\) set \(G=\langle g,u_i-u_l\rangle/(2\sqrt{p_{il}})\). For \(p_{il}\le n^{-1.10}\), \(0<w\le1/8\), \(x\ge0\), we claim
\begin{equation}\label{eq:ext-5}
 \Prob\{|V_i|\le w,\ |G|\ge x\}
 \le \frac{Cw}{(1+\beta_i)^3}e^{-c x^2}+C e^{-c n^{0.02}} .
\end{equation}
The same estimate without the Gaussian tail event holds for every \(i\), even if no such \(l\) exists. For \(\beta_i<1\) one can use the ordinary estimate \(Cw e^{-cx^2}\) at any distance. Indeed along \(u_i\) all raw fields are nondecreasing and \(V_i\) increases at least at unit speed. Condition on the orthogonal residuals. The interval preimage has length at most \(2w\). Either the component of \(G\) orthogonal to the \(u_i\) coordinate has absolute value at least \(x/2\), or the \(u_i\) coordinate itself has absolute value at least \(x/2\). The corresponding Gaussian tail and restricted density bounds give the claim.

For \(\beta_i\ge1\) let \(e=(u_i-u_l)/(2\sqrt{p_{il}})\), and replace \(G\) by an independent standard normal \(G'\) to form \(\bar g=g+(G'-G)e\). This is a fresh standard Gaussian independent of \(G\), with the same independent initial sign. Since all \(u_j\) are signs, \(|\langle e,u_j\rangle|\le\sqrt{p_{il}}\) for every \(j\). On \(\max(|G|,|G'|)\le n^{0.01}\) the change in every input is at most \(2n^{0.01-0.55}< n^{-0.53}\) for large \(n\). Consequently \eqref{eq:ext-2} implies \(g+f\) dominates \(\bar g\) at every raw input. The fixed word dominates the original causal word \(\bar s^0\) driven by \(\bar g\), uniformly for all \(t\). Thus the event in \eqref{eq:ext-5} requires
\[
 \langle\bar g,u_i\rangle+F_i(\bar s^0)\le -\beta_i+w\le-7 \beta_i/8 .
\]
Call the last event $A$, and write $E=\{\max(|G|,|G'|)\le n^{0.01}\}$. The original second moment gives $\Prob(A)\le C/\beta_i^2$. Conditional on $g,G'$ and the initial sign, $t$ is uniform on $[1,2]$. For $t_2>t_1$, monotonicity of the fixed word implies $V_i(t_2)-V_i(t_1)\ge\beta_i(t_2-t_1)$, including across jumps. Thus the admissible interval has length at most $2w/\beta_i$. Integrating first in $t$ gives
\[
\begin{aligned}
 \Prob(|V_i|\le w,\ |G|\ge x,E)
 &\le (2w/\beta_i)\Prob(A,\ |G|\ge x,E)\\
 &\le (2w/\beta_i)\Prob(A)\Prob(|G|\ge x)\\
 &\le Cw\,\beta_i^{-3}e^{-x^2/2}.
\end{aligned}
\]
In the second line we dropped $E$ before using independence: $A$ depends only on $\bar g$ and the initial sign, which are jointly independent of $G$. Adding $\Prob(E^c)\le4e^{-n^{0.02}/2}$ proves \eqref{eq:ext-5} since $\beta_i\ge1$. Omitting the replacement and using \(g\) itself proves the one-field version. No independence of a memory and a raw difference was asserted.

\subsection{Mixed balls and the costly positive members}

We spell out both the packing and the subsequent first-activation estimate. The geometric step below eventually needs
\begin{equation}\label{eq:ext-6}
 \begin{split}
 &\text{no opposite signs at }p_{ij}\le L/n^2,\\
 &\#\{i:p_{ij}\le R/n^2,\ s_i=+1\}\le C(R/L)^{3/5}
 \quad(s_j=-1,\ R=L2^q\le n^{1/50}).
 \end{split}
\end{equation}
Only these radii need the new estimates. At all radii \(L\le R\le C_4 n^{13/10}\) we also retain the full mixed-ball bounds from the earlier margin construction. Namely, for \(r=R/n^2\), with arbitrarily small exceptional probability on \(\mathcal D\), every ball containing both signs has size at most a fixed multiple of
\begin{equation}\label{eq:ext-7}
 K(R)=
 \begin{cases}
 \sqrt{R\log(2R)}(R/L)^{1/20},&R\le n^{1/2},\\
 R^{13/20},&R>n^{1/2}.
 \end{cases}
\end{equation}
Here and below the fixed multiple \(C_4\) can be made as large as needed. To check that the old proof applies, the ordinary bound \(Cw e^{-c x^2}\) just proved is valid at all distances for all \(\beta_i\), by the directional argument. Equations \eqref{eq:ext-3} and \eqref{eq:ext-4} give the same memory estimate and negligible spill on enlarged radii up to \(n^{-1/10}\). The old maximal-disjoint-ball recursion therefore bounds the probability of a mixed ball of size \(\ge K\) by
\[
 Cn\left(\frac{\sqrt{r\log(K+1)}}K+
 \frac{n^{\eta/3}r^{2/3}\log^{1/3}(2/r)}{K^{2/3}}\right)
\]
for \(K\ge\max(2,\sqrt{n^2r})\) and the radii in \eqref{eq:ext-7}. Summing on the dyadic grid gives \eqref{eq:ext-7} as in the earlier argument. Its constants are independent of \(c_1\) for fixed \(c_1\) and sufficiently large \(n\).

\paragraph{Displacement classes.}
Divide the deterministic centers into classes. Class \(0\) has \(\beta_j\ge H/2\). Class \(k\) for \(1\le k<K_0=\lfloor\log_2 H\rfloor\) has \(2^{-k-1}H\le \beta_j<2^{-k}H\). The remaining centers are class \(K_0\). In class \(k\), \((1+\beta_j)^{-3}\le C2^{3k}/H^3\). In a ball of original radius \(r=R/n^2\), \(R=L2^q\le n^{1/50}\), the same bound holds at every member by \eqref{eq:ext-4}. For $1\le k\le K_0$, \eqref{eq:ext-4} and $\sum_l a_l=o(\log n)$ give uniformly
\[
 |\beta_i-\beta_j|\le 2n^{-2+1/50}\sum_l a_l=o(1),\qquad
 \beta_i\le 2^{-k}H+o(1)\le H/2+o(1)<H .
\]
Thus the ambiguous subgradient at $H$ never occurs here. Since $2^{-k}H\ge1$, we have $\max(1,\beta_i)\le 2^{-k}H+o(1)$, even in the last class where $1\le 2^{-K_0}H<2$. Hence $\log(H/\max(1,\beta_i))\ge k\log 2-o(1)$ and $a_i\ge c\lambda\sqrt{1+k}$. Here and in the proof of \eqref{eq:ext-6} \(k\) denotes a field class only.

For a deterministic ball centered at class \(k\), with \(l\ge2\) members and radius \(r'\le n^{-1.10}\), use \(w=C_2\sqrt{r'\log(l+1)}\) with large fixed \(C_2\). On \(\mathcal D\) its probability of mixing is bounded by
\begin{equation}\label{eq:ext-8}
 C\,\frac{2^{3k}}{H^3}\sqrt{r'\log(l+1)}
 + C n^\eta l r'\log n + C l e^{-c n^{0.02}} .
\end{equation}
Only radii \(r'\ge L/n^2\) are needed. First exclude the center field within \(2w\) by the one-field estimate. Memory differences exceeding \(w/2\) are charged by \eqref{eq:ext-3}, and \eqref{eq:ext-4} bounds the spill by \(w/2\). A member of opposite sign now needs a raw difference of at least half the center field in magnitude. For center magnitudes between \(2w\) and \(1/16\) sum \eqref{eq:ext-5} over dyadic ranges with upper endpoints \(\le 1/8\). The cost is bounded by \(C l w (2^{3k}/H^3)e^{-c w^2/r'}+O(l\log n\, e^{-c n^{0.02}})\). The factor \(\log n\) is absorbed by decreasing \(c\). Larger center magnitudes cost only Gaussian tails. This proves \eqref{eq:ext-8}.

For a fixed class, radius \(r=R/n^2\) as in \eqref{eq:ext-6}, and integer \(K\ge2\), choose a maximal disjoint family among deterministic balls of this class having size at least \(K\). There are at most \(n/K\) of them. Any eligible mixed ball is contained in a mixed ball with the same class of center at three times the radius about a selected center. Use \eqref{eq:ext-8} for enlargements having at most \(4K\) members. Otherwise recurse with \(3r,4K\) in the same class. At depth \(a\), \(4^a K\le n\) is necessary, hence all enlarged radii satisfy \(3r(n/K)^{\log_4 3}\le n^{-1.10}\) for large \(n\). Summing the geometric Gaussian terms and at most \(O(\log n)\) memory terms gives a failure bound
\begin{equation}\label{eq:ext-9}
 C\sqrt{c_1}\,2^{3k+q/2}\,\frac{\sqrt{\log(K+1)}}{K}
 +O(n^{-0.08}).
\end{equation}
Indeed the memory cost per level is at most \(C n^{1+\eta}n^{-1.10}\log n\), and \(\sqrt L/H^3=\sqrt{c_1}\). The constants are independent of \(k,q\).

Take \(K_{kq}=\lceil 2\cdot 2^{4k+3q/5}\rceil\). The first terms of \eqref{eq:ext-9} sum to \(O(\sqrt{c_1})\), by convergence of the series with terms \(2^{-k-q/10}\sqrt{1+k+q}\). The errors sum to \(o(1)\). On the good event no class-0 mixed ball at \(q=0\) exists, and all class-0 counts in \eqref{eq:ext-6} already hold. For every other class, any mixed ball to be tested has size below \(K_{kq}\).

\paragraph{First activation.}
For \(k\ge1\), at a negative center \(j\) with \(m>0\) positive members, choose any member \(i\) activated in the earliest iteration at which one of them becomes positive. In the preceding iterate all these members were negative, including any others activated simultaneously with \(i\). Monotonicity of all other terms in the iteration gives
\[
 V_i\ \ge\ 2\sum_{\substack{l\in B(j,r)\\s_l=+1}}a_l C_{il}-a_i
 \ \ge\ c\lambda\sqrt{1+k}\,m,\qquad V_j\le -a_j .
\]
For the second inequality the self term contributes \(a_i\) and each other coefficient has \(C_{il}\ge 1-4r\). Apply \eqref{eq:ext-3} to all deterministic pairs in balls of the allowed size to exclude memory differences above \(c'\lambda\) for sufficiently small \(c'>0\). There are at most \(nK_{kq}\) pairs for each \(k,q\). The resulting cost at each level is \(O(n^{1+\eta} K_{kq}r^2\log n/\lambda^2)=o(1/\log^2 n)\), since \(R\le n^{1/50}\), \(2^{4k}\le H^4=\log n\). By \eqref{eq:ext-4} the spill is also \(o(\lambda)\) on these levels, because \(n^{-0.03}\sqrt R=o(1)\). Thus the raw difference is at least \(V_i\) in absolute value.

\paragraph{Summing the exclusions.}
To exclude any mixture at \(q=0\) or a count \(m\ge 2^{3q/5}\) at any \(q\), start the dyadic ranges at \(w_*=c\lambda\sqrt{1+k}\,2^{3q/5}\). The ratio \(w_*^2/r\ge c'\gamma^2(1+k)2^{q/5}/c_1\) is uniformly large for small \(c_1\). Summing \eqref{eq:ext-5} with center \(i\) over field magnitudes as before, then over the deterministic pairs, costs at most
\[
 C n K_{kq}(2^{3k}/H^3)\, w_*
 \exp\{-c'\gamma^2(1+k)2^{q/5}/c_1\}
 +O(n^4 e^{-c n^{0.02}}).
\]
Since \(n\lambda/H^3=\gamma\), the double series can be made arbitrarily small by taking \(c_1\) small after fixing \(\gamma\). This proves \eqref{eq:ext-6}, with room to intersect \eqref{eq:ext-7}, \(s_h=+1\) and \(\|\widetilde v(s)\|\le4 n^{(1+\eta)/2}\). The last exclusion costs at most \(1/16\) on \(\mathcal D\) by \eqref{eq:ext-3}. All packing families and pair lists used in the probability bounds were deterministic.

\subsection{Transfer and induction}

Here we specify the final substitution into the earlier affine construction to make its dependence on scales explicit. For a negative center \(j>0\), work in the preceding Gaussian span of \(w_l=X_{l-1}\), \(l>0\) in \(J\), and set \(z_l=p_{l-1,j-1}\). The close set consists of \(j\) and \(\sqrt{z_l}\le n^{-8/5}\). If there is a positive close member, the forward bound and \eqref{eq:ext-7} give \(o(n^{1/4})\) members in this set. The outside forcing vector has norm \(O(n^{159/80})\) by the earlier margin construction, which uses \eqref{eq:ext-7} alone. If there is no positive close member the outside construction suffices. For a positive close member \(l\), the affine sign-maximization vector costs at most \(C/\sqrt{z_l}\le C'/p_{lj}\) in norm, and its \(L^1\) contribution in the sign space is at most a constant. Thus the outside signs remain forced. By \eqref{eq:ext-6}, then \eqref{eq:ext-7}, the total additional norm is at most
\[
 Cn^2\left(
 \sum_{\substack{R=L2^q\\ L<R\le n^{1/50}}}
 \frac{(R/L)^{3/5}}{R}
 +\sum_{\substack{R=L2^q\\ n^{1/50}<R\le C'n^{2/5}}}
 R^{-7/20}\right)\le C''n^2/L .
\]
The second series is \(O(n^{-7/1000})=o(1/L)\). All other shifts, including the case \(j=0\), are \(o(n^2/L)\). The older construction fixes the outside signs, subtracts their contribution to the center memory, and uses two ordered inputs with center offsets \(\pm4\) and common perturbation of norm \(<1/2\). The local part of each response row has weight at most \(\sqrt2\), and the finite memory approximation error is \(\le b^{-0.12}\). The affine margins of ten therefore suffice without changing any threshold.

The resulting ordered source words differ at \(j\) and agree at all positive coordinates. Both have probability at least \(e^{-M}\) for \(M=Cn^4/L^2\), including the \(O(n\log n)\) ball and word costs. Since \(M=o(\log b)\) uniformly for growing \(n\le T+1\), both words transfer to the true free-tree sign space with at least half that mass. Taking half the difference of their normalized indicators gives a vector with projections in \([0,1]\), equal to one at \(j\) and zero at all positive coordinates. As in the finite comparison, sum the positive one-sided vectors orthogonal to \(u_h\), subtract \(2n+2\) times the sum of these negative vectors, project and normalize. This gives a unit-ball tangent vector with correct signed margins at least \(2e^{-C M}\sqrt{p_{ih}}\) for all \(i<h\) in \(J\).

Translate the tangent ball of radius \(e^{-CM}/4\) by the negative memory representative corrected exactly in direction \(u_h\). Thicken in that direction to either side by \(e^{-CM}\sqrt{m_h}/4\). The error \(2b^{-0.045}=o(e^{-CM}\sqrt{m_h})\) is negligible, so chronological verification gives the same history before the final gate. The base Gaussian density integral costs \(O(nM+n\log n+n^{1+\eta})\) in the negative logarithm, including a choice of the independent parity word. On the two sides each earlier sign disagrees with one of the last outputs. Therefore, in the notation of the finite comparison, for \(n\) large,
\[
 \begin{aligned}
 \max_w D^b_{h+1}(w)&\ge e^{-C n^5/(\log n)^3},\\
 \min_{i\le h}p_{i,h+1}
 &\ge\sqrt{m_h}\, e^{-C n^5/(\log n)^3}-b^{-0.12}.
 \end{aligned}
\]
The power function in the exponent is eventually increasing, with value at \(T+1\) at most \((\log b)/20000\) including the constant if \(c_0\) is sufficiently small. Fixed bounded horizons use the earlier fixed-time comparison. The second bound closes the induction since \(b^{-1/2000-1/20000}-b^{-0.12}\ge b^{-1/1000}\). The first gives the required response at every step. Applying the whole-response-map amplification theorem yields \(u_T\le b^{-0.49 T}\). The constant-negative-parent extinction test gives the claimed large-degree bound since $0.49T\log b$ is bounded below by a positive constant times $(\log d)^{6/5}(\log\log d)^{3/5}$. This is a finite-time implication on the infinite tree for each \(d\). Any transfer to finite graphs still takes graph size to infinity at fixed \(d\) first.\hfill$\square$

\section*{AI methodology}
\pdfbookmark[1]{AI methodology}{ai-methodology}
Generative AI tools assisted with the mathematical exploration, development and checking of the proofs, implementation of the finite tests, and preparation of the manuscript. In particular, OpenAI Codex assisted with the exposition of the threshold transfer in Sections 1--3 and Appendix A, the comparison with prior work, the checks of the certificate tables in Appendix D, and editing and typesetting throughout. Section 4 describes the scope of the computational checks. The text combines human writing and AI-generated material. The author has personally checked and understood parts of the work.
\clearpage
\pdfbookmark[1]{References}{references}

\clearpage
\phantomsection
\label{part:tree}
\pdfbookmark[0]{Auxiliary tree and graph estimates}{treepart}
\section*{Auxiliary tree and graph estimates}
The following arguments from~\cite{A} establish the inputs for the threshold transfer. The prefix T distinguishes this part from the main appendices. The results used above are A.1--A.4 and B.3 in the numbering of~\cite{A}.
\newcommand{\E}{\mathbb{E}}
\newcommand{\T}{\mathbb{T}_d}
\newcommand{\convp}{\xrightarrow{\Prob}}
\newcommand{\bigO}{O}
\newcommand{\tv}{\mathrm{TV}}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\card}{\lvert}{\rvert}
\newcommand{\HH}{\mathsf{H}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\law}{\mathcal{L}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\Neg}{\mathbf{-}}
\newcommand{\work}{\mathcal{W}}
\newcommand{\capw}{\mathcal{C}}
\newcommand{\BC}{\mathcal{B}}

\section*{Setting}
Fix $d=2k+1\ge5$, $b=d-1$, $r=k+1$. Finite graphs are uniform simple regular graphs of even order $n$. Spins are iid with plus probability $p$ and update by synchronous majority. In the double cover one copy observes even times and the other odd times.
Let $\T$ be the infinite $d$-regular tree rooted at $o$. In one phase observe one bipartition class at even times and the other at odd times. Write $Y_v$ for the limiting vote in this phase. Each role stabilizes almost surely by the energy argument in Appendix~\ref{sec:treefacts}. Call a vertex \emph{tight} if exactly $r$ neighbors agree with its terminal vote. Losing one supporting neighbor then deprives it of its majority.
For a root in role $s=\Even,\Odd$ (observed at even or odd times), put $W_s(p)=\Prob_p(Y_o=-\mid s)$. We say the signs \emph{coexist} when $0<W_s(p)<1$ for both roles. Let $C_o^i$ be the component of $o$ induced by tight vertices of sign $i$, empty if $o$ is absent. Define the susceptibilities and regular parameters by
\[
 \begin{aligned}
 \chi^i(p)&=\frac12\sum_{s\in\{\Even,\Odd\}}\E_p\bigl[\card{C_o^i}\mid s\bigr],\\
 \mathcal R&=\{p:\text{coexistence holds and }\chi^+(p)+\chi^-(p)<\infty\}.
 \end{aligned}
\]
\clearpage
For fixed $R$, sample the root uniformly from the realized graph with its votes. Let $\widehat\mu_{n,R}$ be the resulting empirical law of its radius-$R$ ball, each vertex marked by its entire history starting at time zero. Compare it with the tree law $\mu_R(p)$ on the same space of rooted marked balls up to isomorphism. This space includes balls containing cycles. We use $\norm{\mu-\nu}_{\tv}=\sup_A\abs{\mu(A)-\nu(A)}$, where $A$ ranges over measurable sets of marked balls.
\setcounter{section}{0}
\renewcommand{\thesection}{T-\Alph{section}}
\renewcommand{\theHsection}{tree.\arabic{section}}

\section{Tree dynamics, stability and rare tight paths}\label{sec:treefacts}
Let $p$ be the plus probability, $d=2k+1\ge5$, $b=2k$ and $r=k+1$. We work with the uniform simple labeled regular graph and independent initial votes. The only randomness after initialization is that already present in this choice. For the period-two principle of Goles and Olivos \cite{GO}, we give the energy calculation in our normalization. On a finite graph as above with adjacency matrix $A$ put $H_t=\sigma(t+1)^\top A\sigma(t)$. Symmetry gives
\[
 H_{t+1}-H_t=(\sigma(t+2)-\sigma(t))^\top A\sigma(t+1)
 \ge 2\card{\{v:\sigma_v(t+2)\ne\sigma_v(t)\}}.
\]
Indeed every change contributes twice the absolute field. Since $n\le H_t\le dn$, the least $t$ with $\sigma(t+2)=\sigma(t)$ is at most $n(d-1)/2$. On the infinite tree the per-site version follows by reversing each incident edge in expectation, as in \cite{BC}. In particular each parity stabilizes almost surely at every vertex. This argument controls the number of changes and does not by itself control the last change time.

In one bipartite phase of the tree, observe $\Even$ at even times and $\Odd$ at odd times. These are the roles $s=\Even,\Odd$ of the root when we select the phase containing its even or odd observations, respectively. Only the initial spins of $\Even$ are used. The other phase uses disjoint initial spins. Write $Y$ for the terminal assignment in one phase, $W_s(p)=\Prob_p(Y_o=-\mid s)$ for the two roles $s=\Even,\Odd$. The terminal assignment satisfies majority. Thus if one role gives a sign positive probability then so does the other, by counting neighboring votes. Say there is coexistence if both signs have positive probability. Define
\[
 p_c=\sup\{p\ge1/2: W_{\Even}(p)>0\}.
\]
All $W_s$ are nonincreasing. At $1/2$ they equal $1/2$.

\begin{lemma}[Sparsity and local concentration]\label{lem:sparse}
For each sufficiently small fixed $\eta>0$ there is $c>0$ such that, with high probability, every vertex set of size at most $cn$ in the graph or its double cover spans at most $1+\eta$ edges per vertex. At any one fixed positive density below $c$ the failure probability is exponentially small. Bounded fixed-radius empirical averages concentrate exponentially at fixed tolerance. On the tree any sufficiently sparse equivariant set of positive density determined by iid spins and roles has conditional mean internal degree at most $5/2$.
\end{lemma}
\begin{proof}
In the uniform pairing of $dn$ labeled ports, for every fixed $\eta>0$ sufficiently small, the chance that some $m\le c n$ vertices span at least $j=\lfloor(1+\eta)m\rfloor+1$ edges is at most
\[
 \binom nm \frac{(dm)^{2j}}{2^j j!}\left(\frac2{dn}\right)^j
 \le [C_d(m/n)^\eta]^m
\]
for small $c=c(d,\eta)$, by choosing disjoint pairs (impossible choices cost zero). The sum tends to zero by splitting at $\sqrt n$, and is exponentially small when $m$ is restricted to a fixed positive-density interval inside $(0,cn]$. The bipartite double cover has copies $\Even,\Odd$ and lifts each edge twice between opposite roles. For any set $D$ there, let $S_i$ be the original vertices represented at least $i$ times. Then
$e(D)\le e(S_1)+e(S_2)$ and $\card{D}=\card{S_1}+\card{S_2}$. Thus the same sparsity holds. At one prescribed size $\lfloor\alpha n\rfloor$, $0<\alpha<c$, the failure probability is exponentially small too: apply the base estimate with $\eta/2$ on projections of size at least $\gamma n$ and use $d\gamma n/2$ otherwise, taking $0<\gamma<\min\{\alpha/2,\eta\alpha/d\}$ and reducing $c$ first to work for $\eta/2$. Indeed $\card{S_1}\ge\lfloor\alpha n\rfloor/2>\gamma n$ for large $n$. Only $S_2$ can be small, and then
\[
 e(D)\le(1+\eta/2)\card{S_1}+d\gamma n/2
       \le (1+\eta)\card{D},
\]
since $d\gamma n<\eta\lfloor\alpha n\rfloor$ eventually.

Fixed-radius bounded local statistics of the graph and iid decorations, averaged over vertices, differ from their tree expectations by more than any fixed tolerance with probability $\exp(-\Omega(n))$ or less. A fixed ball has collision probability $\bigO(1/n)$ by direct exposure. Expose a random port permutation paired consecutively and then the decorations; the Doob martingale has increments bounded by $C/n$ by coupling two choices by a transposition, or changing one decoration. Apply Azuma's inequality. This applies to double-cover tests using spins shared between copies: a fixed projected ball is a tree with high probability. Throughout, conditioning the pairing on simplicity costs a bounded factor by \cite[Theorem 1.1]{Janson}, since $\sum d_i^2=nd^2=\bigO(nd)$. Every simple graph has $(d!)^n$ lifts.

It follows that on the tree any sufficiently sparse equivariant vertex set determined by iid spins and roles has average internal degree at most $5/2$ (average over the two root roles). Indeed approximate its indicator in probability by thresholded conditional means on balls. Use the preceding double-cover statements on each approximation with density below $c/4$ and $\eta=1/4$, then pass to the limit in the density and expected internal degree sum using bounded degree.

\end{proof}
\begin{proposition}[A finite-time extinction criterion]\label{prop:ext}
For the free iid process on $\T$, there is a constant $\zeta_d>0$ such that a negative probability below $\zeta_d$ at any one time implies extinction of minus in that phase. Moreover $p_c<1$ and $W_{\Even}(p_c),W_{\Odd}(p_c)>0$.
\end{proposition}
\begin{proof}
If the free negative probability at any one time is small enough, take the negative vertices at that time on the active side as seeds. Repeatedly add all vertices having at least $r$ neighbors already present. For the role-averaged densities $a_i$ we have $a_{i+1}\le (1+d/r)a_i$, and while small, $r(a_i-a_0)\le5a_i/4$ by charging each new vertex its earlier edges and reversing edges in expectation. A sufficiently small $a_0$ keeps every iterate small by induction. All later negatives in this phase belong to the closure. The terminal negative set, if of positive density, would have minimum degree $r>5/2$, impossible. Conversely convergence to plus gives this smallness at some finite time. A strict finite-time test is open in $p$, so $1/2\le p_c<1$ and $W_s(p_c)>0$. Reflection gives coexistence exactly on $[1-p_c,p_c]$.

\end{proof}
\paragraph{Control of arbitrary drives.}
The following proof of driven control is self-contained. The work argument in \cite{Prior} extends to nonfair $p$ as follows. Cut one edge and impose any spin sequence on its exterior end. For a phase let $F_x$ count changes between successive observations through any fixed horizon. Put
\[
 B_{xy}=\sum_{\substack{t\ge 2\\t\text{ in the phase at }x}}
 \tfrac12(\sigma_x(t)-\sigma_x(t-2))\sigma_y(t-1)
\]
up to that horizon. Then $\abs{B_{xy}}\le F_x$, $\abs{B_{xy}+B_{yx}}\le1$ by telescoping and $\sum_y B_{xy}\ge F_x$ at a majority vertex. Let $C_{xy}(s)$ be the supremum of $B_{xy}$ over horizons and imposed drives at $x$ agreeing through $s$ with the free trajectory, with $s=-1$ unrestricted. These are measurable by finite prefixes.

\begin{proposition}[Uniform control of drives]\label{prop:drive}
Almost surely every oriented edge has finite unrestricted capacity. In a half-tree, all strict descendants stabilize on each parity for every drive, and a finite random input prefix determines the eventual response rule at the root. In particular a constant imposed parent gives stabilization at the root as well. With two driven ends of a path the same stabilization holds at all interior sites and their side neighbors.
\end{proposition}
\begin{proof}
Once the free edge and two generations below $y$ are settled, all continuations at $x$ give one of three fixed rules at $y$. It stays constant, copies the preceding drive, or changes once at the first opposing input and latches there. Indeed, compare with the constant reference tail. A first change requires a tight vertex agreeing with its parent (tight means exactly $r$ supporting neighbors). Its $k$ opposite children stay opposite by monotonicity. If a supporting child is tight it switches next and the pair supports the new sign forever. Otherwise no supporting child can change first, so the children stay balanced. This also proves $C_{xy}(s)<\infty$ for large random $s$: copying charges negative work for each later drive change, and a bounded number of output changes suffices in the other cases.

Call an edge active at $s$ if $C_{xy}(s)=\infty$. Since
$\sum_{z\sim y,z\ne x}B_{yz}\ge F_y+B_{xy}-1$, and any one summand is at most $F_y$, an active edge has two forward active successors at $s+1$, hence at $s$. On the set of their heads, retain all internal active arrows. A head has outdegree $a\ge2$ and $a\ge3$ if it has any bidirectional neighbor. With $j$ such neighbors, $2a-j\ge3$. Edge reversal shows that the induced average degree is at least three whenever the head set has positive density. Its density tends to zero, contradicting sparsity unless at some fixed $s$ it is zero. Fix such a deterministic $s_*$ for both roles. By countability there is almost surely no active edge anywhere at $s_*$. To see why this also handles unrestricted inputs, agreement at $x$ through $j$ forces agreement at $y$ through $j+1$ by causality, including $j=-1$ since the initial bits are fixed. Thus each forward work term is bounded above by $C_{yz}(j+1)$. If at most one such capacity were infinite, bounding that term by $F_y$ and the others by their finite capacities would bound $B_{xy}$ uniformly. Hence an active edge at $-1$ would generate a forward path of $s_*+1$ steps ending at an active edge at $s_*$. This is impossible. No coexistence or full support of the initial law is needed.

On a finite connected tree region with at most two exterior drives at distinct vertices, sum the work bounds. All vertices other than those directly driven have total changes bounded by the number of internal edges plus $\sum_{(u,v)}C_{uv}(-1)$ over boundary edges from the region into ordinary exterior half-trees, excluding imposed inputs. Indeed each imposed input contributes at most $F_u$, canceled by the term for its distinct endpoint on the left. The bound holds simultaneously for every drive. A directly driven vertex can be included at added cost one plus its driver's change count. In a half-tree this proves stabilization of all strict descendants for all drives at once. For each infinite drive, if both root and drive settle the three-rule proof applies. If only the root settles, infinitely many opposing votes force at least $r$ settled supporting children. If the root changes infinitely often, each settled child must itself have $r$ supporting children, leaving the root in copying mode. These conclusions hold on a prefix neighborhood since the settled children with a strict independent majority resist any first departure. Compactness of the binary input space gives one finite random prefix length after which the rule chosen by that prefix holds for every continuation.

\end{proof}
\paragraph{Susceptibility.}
In coexistence, either sign can be forced forever in a half-tree independently of every drive with strictly positive probability. A free tail constant in that sign has positive probability for sufficiently late starting time. Intersect with the finitely many earlier votes by Harris association. A favorable constant parent can only improve the probability, so prescribe $r$ such child histories and the root initial vote if applicable. By the same construction any specified eventually constant word has positive forcing probability: impose the tail independently at depth $h$ past its last change and prescribe initial votes at depths $i<h$ equal to the desired root vote at time $i$ whenever that is an initial site. Induction realizes the shifted word at each depth since $b$ children outvote the parent.

For sign $a$ let $\chi^a$ be the expected size, averaged over roles, of the root component of tight vertices of sign $a$ (zero when absent). Set $\mathcal R=\{p:\text{coexistence and }\chi^++\chi^-<\infty\}$.
\begin{lemma}[Decay of tight paths]\label{lem:regular}
Almost every coexistence parameter belongs to $\mathcal R$. At each $p\in\mathcal R$, for each sign the probability that some two eventually constant drives ending in that sign make an $\ell$-vertex path entirely terminal tight in that sign is at most $C(\theta/b)^\ell$ with $\theta<1$. The path has $d-2$ ordinary independent side branches per vertex, and its internal votes must follow the true updates.
\end{lemma}
\begin{proof}
Let $I_x$ be the probability that switching the initial spin at $x$ changes the root terminal vote in a given phase, for an initial site in that phase. Differentiation of the finite-time product formula for the monotone root indicator gives the sum of influences. Its integral over any subinterval of $(0,1)$ is at most one. Retain any finite collection, pass along the parity to infinity (both conditioned initial votes have positive probability), then exhaust the tree. Thus $\sum I_x<\infty$ almost everywhere.

If $x\ne o$ lies in the tight component of the root, imposing opposite constant signals at $x$ gives distinct limiting root votes. In fact the adverse signal propagates along the tight path in the limit by monotonicity and the majority equation, while the favorable one preserves the sign. The separated root-side experiment depends only on that side. In the independent half-tree at $x$, force two children to copy $x$ via $k$ constant children of either sign at each, and the remaining $2k-2$ children half constant in each sign. This forces $x$ to repeat its initial vote regardless of the inward neighbor, simultaneously for both settings. Here $x$ is an initial site in the phase. The two copying children first read it at time one and return its previous sign at every later odd time. The $k-1$ other children of that sign bring the total to $k+1$ even against an adverse inward vote. The cost is bounded below independently of the path length and of the separated experiment. Hence $I_x$ dominates a positive constant times the probability of tight connection. The omitted distance parity costs at most $d$ times the preceding layer. This proves the first assertion.

Write $A_\ell$ for the stated path event, and take the minus case. Call an internal edge early if both words are minus from a fixed $R$ onwards. Mark a path site if some side root can be negative at some $t\ge R$, then end positive despite the site being negative from $t+1$ onwards. The uniform rules give independent marks of probability at most $u_R\to0$. Indeed, once the rule applies, a constant response cannot make this switch, copying receives only minus thereafter, and a latched response would need a plus input to switch from minus to plus. Each non-early edge needs a mark at an endpoint: take the later last plus time $t$ of the pair. The earlier endpoint votes minus at $t+1$ while missing a terminal supporter, so some terminal plus neighbor must have voted minus at $t$: the vertex has exactly $r$ terminal supporters. Both path neighbors (including an end drive when applicable) are terminal minus on $A_\ell$. The compensating neighbor must therefore be a side root.

For two early edges at positions $i\le j$, the middle $h=j-i$ sites have external drives among finitely many words. Their existence test has probability at most $C_R$ times the probability of the actual free tight path of $h$ sites. Indeed force a successful pair of exterior words on independent outside halves, with uniform positive probability, choosing the pair after seeing just the middle randomness. Write $a_h$ for this upper bound times $b^h$, with $a_0=1$. It is summable by the susceptibility assumption and the number of sites per layer. For the first and last early edges, the remaining $s=\ell-2-h$ edges need at least $s/2$ marks on the $s+2$ outside sites independently of the middle. Their total weighted cost is bounded by $4b^2(s+1)(2b\sqrt{u_R})^s$. With no early edge use the marks alone. Taking $R$ large proves $\sum_\ell b^\ell\Prob(A_\ell)<\infty$. Split into disjoint fixed-length blocks with $b^\ell\Prob(A_\ell)<1$ for both roles. Their existence tests are independent, giving geometric decay.
\end{proof}

\section{Stabilization under finite susceptibility}
\label{sec:global-arrest}

Write $d=2k+1\ge5$, $b=2k$, $r=k+1$. Let $p$ denote the initial plus probability. Suppose both colors occur in the tree terminal law at $p$. We use the following two inputs at $p$.
\begin{itemize}
\item On a path of $\ell$ vertices with ordinary independent side trees and two arbitrary external drives, the strictly interior vertices and their direct side neighbors stabilize phase by phase, simultaneously for all drives. A half-tree with one drive has the uniform eventual three-rule response (constant, copying, or a single latched change).
\item For each sign, the probability that some two eventually constant drives ending in this sign realize a terminal path entirely of tight vertices of that sign is at most $C(\theta/b)^\ell$ with $\theta<1$. Here tight means having exactly $r$ neighbors of the same sign, with the drives counting as neighbors.
\end{itemize}
These inputs follow from Proposition~\ref{prop:drive} and Lemma~\ref{lem:regular} when both tight susceptibilities are finite. No numerical value of the susceptibilities is needed. Define
\[
 \mathcal T=\min\{t\ge0:\sigma(t+2)=\sigma(t)\}.
\]
Equality is equality of configurations. It forces all later equalities by determinism.

\begin{theorem}\label{thm:global-arrest}
Under these hypotheses there are $a,A,\nu>0$ and an open interval $I$ about $p$ such that, for every initial plus probability $p_n\in I$ on the same uniform simple $d$-regular graph throughout the dynamics,
\[
 \Prob\{a\log n\le\mathcal T\le A\log n\}\ \ge\ 1-\bigO(n^{-\nu}).
\]
The constants are uniform in $p_n$. On the tree the last change time and the size of either terminal tight component at the root have uniformly exponential tails throughout $I$. On the finite double cover every terminal monochromatic tight component has size $\bigO(\log n)$ with polynomially high probability. The upper bound requires only the two displayed tree inputs, and the lower bound at $p_n=p$ requires only coexistence.
\end{theorem}

\subsection{Two local tests}

Use the bipartite double cover of the original graph. The copies $\Even$ carry the even observations, and $\Odd$ carry the odd observations. Start from the actual initial votes on $\Even$ and update the two sides alternately. This exactly reproduces the synchronous trajectory. Fix an even $S$. Assign to each copy its snapshot vote at $S$ or $S+1$ according to its side. Sequentially erase any copy with fewer than $r$ remaining neighbors of the same snapshot color, until no erasure is possible. The remaining copies keep their snapshot votes forever at their own observation times, by induction.

For each erasure draw arrows to \emph{all} previously erased neighbors of the same snapshot color. For a copy $x$ denote by $D(x)$ all copies reachable by arrows, including $x$ itself. We will test proposed sets of arrows by examining fixed-radius neighborhoods of the original graph.

A leaf test treats one incident edge as an arbitrary drive. It asks whether the snapshot at this vertex has fewer than $r$ agreeing neighbors even though the drive agrees at its snapshot. On a tree its probability, allowing either role and every drive, tends to zero as $S$ tends to infinity. An $\Odd$ vertex cannot be deficient because its vote at $S+1$ is the majority of precisely the neighboring snapshot votes at $S$. At $\Even$ the deficiency would force a change at $S+2$ despite a supporting parent at $S+1$, impossible under any of the three late response rules. The common random time for all drives is essential here.

A block test on a path of $\ell$ vertices allows either phase and completely arbitrary drives at its two missing ports until the snapshot. Erase the two end vertices for free. Freeze all off-path neighbors at their snapshot votes, continuing to count their votes, and ask whether all strictly interior vertices can be erased in some order by the same degree rule. Write $P_\ell(S)$ for the probability of this existence event with independent tree side branches and initial spins. Then
\begin{equation}\label{eq:global-block}
 \limsup_{\substack{S\to\infty\\S\text{ even}}}P_\ell(S)
       \le C'(\ell+1)(\theta/b)^\ell .
\end{equation}

Indeed, on a sample with witnesses at arbitrarily late snapshots, extract drives converging on every fixed prefix, keeping one phase. The limiting run has stabilized at all strictly interior sites and their direct side neighbors past some finite time. Take a witness agreeing with this run beyond that time by at least four steps. Starting after this common prefix, order the interior sites by the first actual departure from their reference spin through the snapshot. Place those with no such departure afterwards in their erasure order. Give the end sites earlier fictitious times. Actual ties between nonadjacent sites can be broken arbitrarily.

Every interior site with both neighbors interior has an earlier neighbor. If it has just one, it was tight in the reference run and agreed with that earlier neighbor there. For an actual departure this follows because the side neighbors have read only the reference inputs up to the relevant vote. For an erasure of a site with no actual departure its frozen side votes are still the reference votes because through the snapshot the side branches have received exactly the reference inputs. Every later path neighbor still counts and has its reference color. Thus at most one supporting vote has been lost if only one neighbor is earlier. These arguments also exclude an interior local minimum, with the sites adjacent to the fictitious ends covered by convention.

The order increases to one peak and then decreases. Remove the peak and trim the first and last site of each of the two arms. The remaining segments are tight and monochromatic in the reference run, including agreement with both nearest path-direction neighbors, whose words are eventually constant. This costs at most seven vertices including the end sites. For a fixed peak and arm signs the two tight-path tests read disjoint initial spins, because the endpoint words enter existentially. Summing over the peak and signs and applying the reverse Fatou inequality proves \eqref{eq:global-block}, increasing the constant for short paths.

Choose $\ell$ so large that for some $0<a_0<1/2$,
\[
 b(2a_0)^{1/\ell}=\rho<1,\qquad
 \limsup_S P_\ell(S)<a_0.
\]
After $\ell,a_0$ are fixed, choose the desired leaf probability bound $u>0$ arbitrarily small, then choose $S$ large enough for both strict bounds $a_0,u$. These tests depend on finitely many initial spins even with the existential quantifiers. Thus the bounds hold throughout an open interval about $p$ after decreasing its width if needed.

\subsection{Connected witnesses and projection}

A target $K$ is a tree on erased copies. A single vertex is allowed. We also allow a modified erasure procedure with some free erasures of leaves of $K$, possibly after the ordinary procedure. Other erasures still use the same degree rule. Let $j$ be the number of leaves of $K$, counting an isolated vertex as one. Write $\kappa>0$ for a small constant to be fixed. We use only witnesses with $j\le 2+\kappa m$, where $m$ is defined below. Let $W$ consist of $K$, the union of $D(x)$ for $x\in K$, and the edges of $K$ and of all arrows from vertices in this union. Write $H$ for its projection to the original graph, retaining only the used edges and collapsing multiplicities. It is connected and simple. Put
\[
 m=\card{V(H)},\qquad q=\card{\{\text{leaves of }H\}},\qquad g=\card{E(H)}-m+1 .
\]
For $m\ge2$, all but at most $j$ leaves of $H$ must pass the leaf test. Indeed a leaf that contains a target vertex can only be the projection of the single target or of a target leaf, since incident edges at any one copy have distinct projections. Every other leaf is reached by an incoming arrow. At this reached copy the unique projected edge cannot be used back as an outgoing arrow. It has no outgoing arrows, so was deficient already in the snapshot and its incoming neighbor agreed there.

Partition the degree-two vertices of $H$ into maximal chains, marking one arbitrary vertex as exceptional for a pure cycle. There are at most $C_d(q+g+1)$ chains and vertices outside them in total, by summing $\deg_H-2$. In each chain take consecutive disjoint blocks of $\ell$ vertices, discarding the remainder. Make these choices deterministically from $H$. The number $N$ of blocks is at least $m/\ell-C_d(q+g+1)$. Apart from blocks meeting a projected free erasure, all but at most one block per chain pass the block test. To see this, the full lift over that chain consists of two disjoint copies of the path. Every component of the restriction of $W$ to these copies must touch an end of the chain, since $W$ is connected and there is a vertex outside. Thus the projected covering intervals are prefixes or suffixes. They cover the chain, so all but at most one block have a continuous lift in $W$. At an interior site of such a lift, every earlier erased agreeing neighbor lies on that very lift: every arrow is included and there are only two projected incident edges. Erasing the block ends first and replaying the interior order therefore works even with all side votes frozen. This argument avoids any independence assumption for the two copies of one vertex. In particular, the choice of lift may depend on the votes. The test on the base block already takes the union over both roles and all boundary inputs, so the counting bound below never multiplies the probabilities of tests on the two lifts.

\subsection{A counting bound with arbitrarily small weight per leaf}

Work in the pairing model and count only witnesses from simple realizations. For every fixed $B<\infty$ and $2\le m\le B\log^2 n$, the probability that some witness has projection of order $m$ and cycle rank $g$ is bounded by
\begin{equation}\label{eq:global-count}
 C n\,\rho_1^m(Cm^2/n)^g,\qquad 0<\rho_1<1 .
\end{equation}
All constants are uniform in the chosen interval of biases.

\paragraph{Exposing the branches.}
First fix a port embedding of $H$ and condition on its pairings. Expose the off-$H$ branches of the tested vertices through depth $S+2$. Mark a collision whenever an exposed partner belongs to any already discovered vertex, including the vertices of $H$. Stop growing a branch at collisions. Up to a constant $C_S$ depending on $S,d$, there are at most $C_S m$ exposures, each with conditional collision probability at most $C_S m/n$. Each collision spoils at most two tests, those of the growing vertex's original branch and the hit vertex's branch or base. If a still unexposed port is paired by such a hit it is already counted as spoiled. All unspoiled tests read disjoint spins, since they use their own block vertices or leaf and the attached side branches, with all remaining inputs arbitrary. For a fixed $K_0>1$ the collision count $X$ satisfies
\[
 \E[K_0^X]\le(1+(K_0-1)C_S m/n)^{C_S m}\le 2
\]
for all sufficiently large $n$ in the stated range.

\paragraph{Weighting failures.}
After this exposure the numbers of failed clean block and leaf tests, say $U,V$, must be at most $C_d(q+g+1)+2+\kappa m$ and $2+\kappa m$, respectively, if the embedding is a witness. For a clean block let $I$ indicate a pass. Conditional on the exposed pairing,
\[
 \E[a_0^{1-I}]=\Prob(I=1)+a_0\Prob(I=0)\le 2a_0 .
\]
The leaf analogue uses $u$. By independence of the remaining spin tests, the conditional expectation of $a_0^U u^V$ is at most
\[
 (2a_0)^N (2u)^q(a_0u)^{-2X}.
\]
Write $U_*,V_*$ for the two allowed maxima. Since $0<a_0,u<1$, a witness forces $a_0^Uu^V\ge a_0^{U_*}u^{V_*}$. Consequently, by Markov's inequality and the collision bound, the probability required after the embedding is fixed is at most
\[
 \begin{aligned}
 &2a_0^{-C_d(q+g+1)-2}u^{-2}(2a_0)^N(2u)^q(a_0u)^{-\kappa m}\\
 &\qquad{}\le C_0 C_1^{g+1}(\rho/b)^m\eta^q(a_0u)^{-\kappa m}.
 \end{aligned}
\]
Here $\eta>0$ can be prescribed as small as desired: the exponential constants multiplying $q$ apart from $(2u)^q$ depend only on $\ell,a_0,d$, all fixed before $u$. The factor $u^{-2}$ is absorbed into $C_0$.

For an abstract connected shape with $e=m-1+g$ edges the expected number of port embeddings is at most
\[
 n^m d^m b^{2e-m}(dn-2e)^{-e}
 \ \le\ C n^{1-g} C_d^g b^m.
\]
Indeed every vertex of degree $j\ge1$ has at most $d b^{j-1}$ injections of its incidences into the ports. We overcount shapes using a rooted ordered spanning tree and $g$ added pairs of vertices. There are at most $m^{2g}$ choices of the pairs. If the ordered tree has $L$ vertices of outdegree zero then $L\le q+2g$. For $0<\eta<1$, the sum of $\eta^L$ over the ordered trees of order $m$ is at most
\[
 [z^{m-1}]\big(\eta+z+z^2+\cdots\big)^m
 \ \le\ (1+3\sqrt\eta)^m
\]
for $\sqrt\eta\le1/2$, by encoding the preorder outdegrees and evaluating at $z=\sqrt\eta$. Using $\eta^q\le\eta^{-2g}\eta^L$ and choosing first $\eta$ sufficiently small, then $u$, and finally $\kappa$ so that $\rho_1=\rho(1+3\sqrt\eta)(a_0u)^{-\kappa}<1$ proves \eqref{eq:global-count}. Conditioning on simplicity costs a bounded factor.

\subsection{From small witnesses to global stabilization}

We first recall a deterministic thinning argument. In a finite tree of maximum degree $d$ choose a maximal set of vertices at pairwise tree distance at least $D$, for a fixed large integer $D$. Include a specified root if desired. Take $K$ to be the minimal subtree connecting the chosen vertices. With $B_D=1+d\sum_{i=0}^{D-1}b^i$, its order is at least the original order divided by $B_D$, by maximality. Its leaves belong to the chosen set. For at least two chosen vertices, the balls in $K$ of radius $\lfloor(D-1)/2\rfloor$ about its leaves are disjoint, each containing at least $D/2$ vertices. Thus $j\le 2+2\card{V(K)}/D\le 2+4m/D$, where projection loses at most a factor two. Fix $D$ with $4/D\le\kappa$.

Let $M=\lceil C_2\log n\rceil$, taking $C_2$ sufficiently large. All local parameters are fixed before $n$. Uniformly for $m\le100d B_D M^2$, the ratio $Cm^2/n=\bigO((\log n)^4/n)$ is eventually below $1/2$, so summing over cycle ranks $g\ge0$ costs at most a factor of two. Summing \eqref{eq:global-count}, with probability $1-\bigO(n^{-2})$ there is no witness with $M\le m\le100d B_D M^2$. Work on this event. Every ordinary $D(x)$ has projection of order less than $M$, since the first erasure violating this would give a single-target witness of projected order at most $1+dM$.

If an ordinary erased component has at least $2 B_D M$ copies, choose a tree on exactly this many of them, then thin it as above. Its witness has projected order at least $\card{V(K)}/2\ge M$ and at most $2B_D M^2$, impossible. For any one erased component $C$, all neighbors outside it are permanently fixed after the snapshot. The sum of the products of the latest spins on all edges incident to $C$, each edge counted once, is bounded by $d\card{C}$ in absolute value. The calculation uses the latest pair of parity layers, initially $S,S+1$. No two simultaneously updated copies are adjacent. Each change at a copy of $C$ increases this sum by at least two, since only one side is updated at a time. Two consecutive times with no change in $C$ force no changes there ever again. Hence all changes end by $S+3+4dB_D M$, proving the upper bound.

A second use of thinning controls a connected set of terminal tight vertices of a single color. If it has size at least $2B_D M$, select and thin a tree of that order. After ordinary erasures, erase any remaining leaves of $K$ for free. Every remaining target site keeps its terminal color until erased in this additional procedure, in the sense that its snapshot and terminal votes coincide. Each remaining neighbor has this same agreement between its own snapshot and terminal votes. Thus as soon as a target neighbor is erased, an unerased target site has lost at least one of its exactly $r$ terminal supports, and is eligible for erasure. Erase only sites of $K$ in this additional procedure. All of $K$ can be erased. Its witness uses only $K$ and ordinary dependency sets of its neighbors or its own sites. Therefore
\[
 M\le m\le 2B_D M(1+(d+1)M),
\]
again impossible. Here free erasures only serve to construct a witness. They do not modify the dynamics.

\subsection{Exponential volume tails on the infinite tree}

On the infinite tree ordinary erasures proceed in parallel rounds, and dependency arrows go only to strictly earlier rounds. All erased sites have finite dependency sets. The intersection of the surviving sets has minimum same-color degree at least $r$ by local finiteness, so its vertices keep their snapshot signs. Free erasures of a finite target's leaves and subsequent erasures within that target can be performed after all the ordinary rounds, with each resulting dependency set still finite.

For witnesses containing a fixed root, the probability of any order $m\ge2$ is at most $C\rho_1^m$. Indeed the projection is unnecessary, $g=0$, and each ordered shape rooted at the prescribed vertex has at most $d b^{m-2}$ embeddings. The same test and counting bounds apply without collisions. A connected set of $h$ erased vertices containing the root gives, by thinning a tree of order $h$ starting from that root, a witness with $m\ge h/B_D$. The same argument works for a monochromatic terminal tight component, by the free-leaf procedure above. Summing the geometric tail gives $Ce^{-ch}$ for both events. The component energy argument then yields
\[
 \sup_{p'\in I}\Prob_{p'}\{\exists s\ge t:\sigma_o(s)\ne\sigma_o(s-2)\}
 \le C \mathrm{e}^{-ct}\qquad (t\ge 2).
\]
Take a union over the two roles for this last assertion.

\subsection{A matching late change}\label{app:single}

We give the lower bound uniformly in an interval. The following observation gives uniform forced constant-vote probabilities in a neighborhood of $p$. Apply the collision-free counting argument to the ordinary single-root dependency tree. At $p$, by choosing $u$ sufficiently small the probability of erasure is arbitrarily small: every rooted dependency tree of size at least two has at least one tested leaf, with no exception except possibly the root. In the counting proof use $q-1$ tested leaves, retaining a factor $u^{1/2}$ from one of them, and absorb the others by the same choice of $\eta$ (the one exceptional root and one reserved leaf cost only a constant depending on $\ell,a_0,d,\eta$). Size one requires a free snapshot deficiency whose probability tends to zero by stabilization. These bounds hold in a neighborhood by the same finite-test continuity. Whenever a choice narrows the interval, use the intersection for all assertions of Theorem~\ref{thm:global-arrest}. In particular both colors have positive, uniformly bounded below probabilities of persisting forever on each phase after the snapshot: their snapshot probabilities have a positive lower bound by coexistence and continuity at fixed $S$.

Each earlier vote has both probabilities bounded below on a sufficiently small interval by finite-time continuity. By positive association for the independent initial spins, the probability of a given constant phase vote from time zero onwards is uniformly positive. Indeed, requiring the chosen color at all phase times after the snapshot is one monotone event, and the finitely many earlier events have the same monotonicity. These probability statements use the true dynamics, independently of which erasures were chosen. A favorable constant drive on a half-tree can only improve this probability. Arrange $r$ children to stay constant under their favorable drive and specify the initial vote at their parent if necessary. By induction the parent now stays at the chosen sign for \emph{every} drive. This forcing event has probability at least a fixed $c>0$ for each sign and role. At $p$ alone this argument follows directly from coexistence by taking the tail event after a sufficiently late time, without any susceptibility assumption.

In a tree ball choose a path $v_1,\ldots,v_L$ with $v_1$ in role $\Odd$, alternating roles. Force the outside neighbor at the first end to be constantly plus and at the other end constantly minus. At each path site force $k$ side branches constantly plus and $k-1$ constantly minus. Prescribe every initial $\Even$ vote on the path to be minus. The update along this path is the Boolean OR of the two path-direction votes, so $v_L$ first gives plus at time $L$. This is a change for $L\ge2$. The independent requirements have probability at least $c_1^L$ for some $0<c_1<1$. They need hold only through time $L$, so the bound is valid on a tree ball of radius $2L+2$ centered at $v_1$, by truncating the infinite-tree events to their finite drive tests.

For $L=\lfloor c_2\log n\rfloor$ with $c_2>0$ sufficiently small, the expected fraction of centers whose radius-$(2L+2)$ ball is not a tree is $\bigO_d(b^{4L+4}/n)$ by sequential exposure. With polynomially high probability at least half are tree centers. Greedy packing gives at least $c_d n b^{-4L-4}$ disjoint balls. Conditional on the graph, spin tests on these balls are independent. Taking $c_2$ small enough ensures $n b^{-4L}c_1^L\ge n^{1/2}$. Thus with the asserted probability there is a change at time $L$, which implies $\mathcal T>L-2$. This proves Theorem~\ref{thm:global-arrest}.

The same path ending at the root of the infinite tree shows that, at every coexistence parameter, for $t\ge2$,
\[
  q_t=\Prob\{\exists j\ge t:\sigma_o(j)\ne\sigma_o(j-2)\}\ge c_1^t.
\]
Choose the phase with the root active at time $t$ and the first path vertex active at odd times. At a single coexistence parameter the constant-vote forcing argument in Section~\ref{sec:treefacts} suffices. Thus in $\mathcal R$ one has $-\log q_t=\Theta(t)$; this does not assert existence of a limiting rate.

\subsection{A polynomial rate for the law of complete histories}

\begin{corollary}\label{cor:global-tv}
In the same interval, fix a radius $R$. Mark each site in the rooted radius-$R$ neighborhood by its complete infinite spin history. Write $\widehat\mu$ for the empirical law of these marked neighborhoods on the finite simple graph and $\mu(p_n)$ for the corresponding infinite-tree law. For some $\gamma>0$, uniformly in $p_n\in I$,
\[
 \Prob\bigl(\norm{\widehat\mu-\mu(p_n)}_{\tv}>n^{-\gamma}\bigr)=\bigO(n^{-\gamma}).
\]
\end{corollary}

\begin{proof}
Let $t=\lfloor c_3\log n\rfloor$ for a sufficiently small fixed $c_3>0$. A fixed copy has probability $\bigO(\mathrm{e}^{-c t}+n^{-2})$ of belonging to an ordinary erased component of size greater than $t$. In fact, on the high probability event of the global bound, every ordinary dependency set projects to fewer than $M$ vertices. Thin a tree of order $t$ containing the copy while including that copy in the packing. Its witness has $t/(2B_D)\le m\le tM$. In \eqref{eq:global-count} one can prescribe a particular original vertex to be in the projection at cost of a factor $m/n$, by symmetry in the embedding count. Summation proves the claim. By component energy, replacing complete histories by their two-periodic extensions after $t,t+1$ therefore makes an expected error at most $C_R(\mathrm{e}^{-c' t}+n^{-2})$ in empirical total variation, using a component cutoff proportional to $t$ and summing over possible sites in the ball. The tree has the same exponential truncation bound.

There are at most $C_R 2^{B_R(t+2)}$ truncated marked neighborhood types, with $B_R$ the ball-size bound. For each type, the mean squared difference between its empirical frequency and the tree probability is $\bigO_R(b^{2t}/n)$: expose one or two uniform root balls of radius $t+R+1$, with collision or intersection probability of that order. Conditional on disjoint tree balls, spins give independent tree samples. This argument is valid conditioned on simplicity because conditioning costs a bounded factor in the collision estimate and does not affect the independent spins. For a non-tree type the tree probability is zero and occurrence already requires a collision. By Cauchy--Schwarz and summation, the expected truncated distance is at most $C_R 2^{B_R(t+2)} b^t/\sqrt n$. A sufficiently small $c_3$ makes all three expected errors polynomially small. Apply Markov's inequality.
\end{proof}

In particular the two tree phases at a root use disjoint initial spins. At a fair parameter satisfying the hypotheses, each terminal pair therefore has probability $1/4$. The empirical frequency of each pair differs from $1/4$ by a polynomially small amount with polynomially high probability whenever $\abs{p_n-1/2}\le n^{-\delta}$ for fixed $\delta>0$. Indeed, couple the initial spins through time $t$ at mismatch cost $\bigO_R(b^t n^{-\delta})$ and further decrease $c_3$. This gives a genuine period two as well as positive densities of sites eventually constant in each color.

\subsection{A deletion estimate on the tree}\label{app:deletion}
\begin{lemma}[Independent deletion]\label{lem:del}
At any $p\in\mathcal R$, for every $\eta>0$ there are an even $S$ and $0<\lambda<1$ such that the following holds in either phase. Retain vertices independently with probability $\lambda$ after taking the snapshot at $S,S+1$. Erase unretained vertices, then iteratively erase those with fewer than $r$ remaining neighbors of their snapshot sign. The probability of losing the root is below $\eta$ for either role. For either sign the probability of root survival with that sign differs from the corresponding terminal probability by at most $\eta$.
\end{lemma}
\begin{proof}
Apply the single-root argument of Section~\ref{app:single}. A deletion can terminate a dependency tree without a deficiency. Admit a deleted leaf as an additional success of the leaf test and a deletion anywhere in a tested block as an additional success of that block. Their probabilities increase by at most $1-\lambda$ and $\ell(1-\lambda)$ respectively, with independence on disjoint tested regions. The singleton bound increases by at most $1-\lambda$. First choose $\ell$, the leaf tolerance and $S$ for an error below $\eta/2$ with strict slack in the geometric estimates. Keeping these fixed, take $\lambda$ close enough to one to preserve those estimates with error below $\eta$. Every erased root has a finite deletion witness. The surviving set has minimum same-color degree $r$ by local finiteness, so survival forces agreement with the terminal sign. This proves the last assertion.
\end{proof}
\end{document}